\documentclass[11pt,twoside,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathrsfs}
\usepackage{txfonts}
\usepackage{indentfirst,color,enumitem}
\usepackage{microtype}
\usepackage[unicode,hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,
pdftitle={Local smoothing for Fourier integral operators with fractal time measures},
pdfauthor={Ziming Wang},pdfsubject={Harmonic analysis, preprint}}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\setlist[enumerate,2]{label=\textup{(\alph*)}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}

\newcommand{\cF}{\mathcal F}

\newcommand{\cT}{\mathcal T}
\newcommand{\cW}{\mathcal W}
\newcommand{\ve}{\varepsilon}
\newcommand{\HH}{\mathsf H}
\newcommand{\II}{\mathsf I}
\newcommand{\dd}{\,d}
\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\ang}[1]{\langle #1\rangle}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}

\newcommand{\epsloss}{\lesssim_{\ve}}
\begin{document}
\title{\bfseries\Large Local smoothing for Fourier integral operators\\
with fractal time measures}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{center}
\begin{minipage}{13cm}
\small\textbf{Abstract}\quad
We prove a local smoothing estimate for order zero Fourier integral
operators with a fixed-time graph and cinematic curvature. Let the
time measure be $\alpha$-Ahlfors--David regular, $0<\alpha\le1$.
In spatial dimension $n\ge2$, let $m$ be the larger curvature index
and set $K=(\lfloor n/2\rfloor+m)/2$. For $2\le p<\infty$ the sharp
gain over the fixed-time bound on a frequency annulus for this class
is $\min\{K(1/2-1/p),\alpha/p\}$ up to an arbitrarily small loss.
For Lebesgue time the transition agrees with the signature-dependent
threshold of Beltran, Hickman and Sogge \cite[Conjecture~28]{BHS}.
For each signature a single phase realizes both necessary powers.
A planar example shows that the upper mass bound alone does not suffice.
\end{minipage}
\end{center}
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Background and motivation}
How much does an average in time improve the fixed-time bound for
a Fourier integral operator if the time measure has dimension
$\alpha$? Two types of concentration give different answers.
A wave focused at a single time tests the mass of a ball of radius
equal to the wavelength. A family of rays compressed throughout
a unit interval tests the geometry of the phase even when the time
measure is sparse. We show that for a two-sided regular measure these
two tests determine the sharp power of the frequency.

For an order zero operator acting on $n$ spatial variables, the fixed-time
loss at $p\ge2$ is $(n-1)(1/2-1/p)$ under the usual graph assumption
\cite{SSS}. Mockenhaupt, Seeger and Sogge \cite{MSS} established a gain
upon integration in time for operators satisfying cinematic curvature.
Bourgain and Demeter's decoupling theorem for the cone \cite[Theorem~1.2]{BD}
and its variable coefficient counterpart due to Beltran, Hickman and Sogge
\cite{Wolff} give a way to quantify this gain. The latter authors obtained
the gain of every order below $1/p$ for general cinematic curvature
operators in the range $p\ge 2(n+1)/(n-1)$.
Gao, Liu, Miao and Xi \cite{GLMX} obtained the sharp range in spatial
dimension two. The corresponding Euclidean square function estimate
is due to Guth, Wang and Zhang \cite{GWZ}. For the Euclidean half-wave
in higher dimensions, the recent manuscript \cite{Eucl} gives a proof
using a conservation law. The distinction between a fixed Euclidean
phase and the class of phases considered here is essential in comparing
thresholds.

Beltran, Hickman and Sogge \cite[pp.~52 and~55, Conjectures~24 and~28]{BHS}
distinguish a range uniform over all signatures from a larger range
depending on the signature. In a fixed patch let $m$ and $b$ be the numbers
of the two signs among the nonzero principal curvatures, ordered so that
$m\ge b$. The signature parameter of \cite{BHS} on this patch is $m-b$.
The conjectured lower endpoint of the latter range is
$2+4/(\lfloor n/2\rfloor+m)$. The continuous-time problem and its
dependence on the choice of time slices were considered in \cite{Wang}.
Here we prescribe the time coordinate and impose the graph hypothesis
for that coordinate throughout. A change of space-time coordinates
that rotates time into a space variable need not preserve the measure
used in this paper.

For positive cone curvature, the wave packet density method in
\cite[Theorems~1.3 and~1.7]{GHLW} reaches the conjectured continuous-time
range in odd spatial dimensions. X. Wang \cite{XW} studied refinements
and limitations of this method in even dimensions. The arguments
in \cite{W4,W6} for closed manifolds use sampling at several scales
and estimates for packets meeting separated balls. The present work
continues the study of general signatures in \cite{Wang}. In particular
we retain the use of angular selection and the compression matrices.
Here time prefixes are kept in the rescaled problem. The conditional
resampling inequality in Section~\ref{sec:rays} and the two estimates
for children of a time interval in Section~\ref{sec:dec} are used to
deal with nonuniform branching. We use no local smoothing conclusion
of these manuscripts as a hypothesis.

The Euclidean fractal-time question of Beltran, Roos, Rutar and Seeger
\cite{BRRS}, also formulated in \cite[Problem~8.1]{RS}, concerns the
half-wave with a discrete set of observation times. Their exponent
involves the local covering numbers of the time set. They establish
the radial case and separate estimates with $L^2$ input. For an
$\alpha$-regular time set the conjectured diagonal exponent, in the
normalization of a probability measure, is
$$
\max\left\{0,(n-1)\left(\frac12-\frac1p\right)-\frac{\alpha}{p}\right\}.
$$
Indeed, at frequency $L$ each interval of radius $L^{-1}$ centered on the
support has mass comparable to $L^{-\alpha}$. To compare the two
formulations, take a maximal $L^{-1}$-separated family on the support.
A uniform discrete bound gives the integral bound by partitioning into
nearest-center cells, sampling each cell and splitting the samples into
boundedly many separated lists. Conversely let $W_t=e^{it|D_x|}$ on
the annulus and $|t-s|\le L^{-1}$. The fundamental theorem of calculus gives
$$
 |W_tf|\le |W_sf|+\int_{-1}^1
         |W_s(i|D_x|/L)W_{v/L}f|\dd v .
$$
The input multipliers with a smooth annular cutoff have uniformly
integrable kernels. Average the $p$th power over the support near
each separated $t$ and sum, using bounded overlap and the lower
mass bound. This gives the reverse comparison with weight $L^{-\alpha}$.
The Euclidean exponent need not describe the worst operator in a
variable coefficient class. The examples in Section~\ref{sec:sharp}
explain the additional term in the present problem.

Wheeler \cite{Wheeler} considered restricted dilates and formulated
smoothing questions for regular sets. Lee, Roncal, Zhang and Zhao
\cite{LRZZ} obtained sharp estimates in part of the off-diagonal
range and studied the loss at the diagonal transition for classes of
discrete time sets. For a different dispersion relation see Lee, Lee
and Roncal \cite{LLR}. In Appendix~\ref{sec:boundaries} we discuss
the difference between sampling an exact evolution and sampling a
function with Fourier support in a neighborhood of its characteristic
surface. In particular, the right side in the decoupling problem below
involves a square sum of spatial $L^p$ norms. The $L^2$ input theorem
in \cite[Theorem~1.5]{BRRS} has a different right side.

Two related questions help identify the estimates needed here.
For oscillatory integrals, Hickman and Iliopoulou \cite{HI} exhibit
the dependence of the sharp range on signature. For quadratic graphs
the effect of mixed curvature on decoupling is quantified in
\cite{BDmixed}. In our homogeneous model we group by
the smaller set of curvature directions at each time, so that a
positive cone estimate can be applied on spatial slices. For weighted
decoupling using a physical space weight in the setting of the
parabola, see Schippa \cite{Schippa}. Our weight is a sum over
incident packets and is transported along the variable phase.

Our projection estimates use Shmerkin's convolution inverse theorem
\cite[Theorem~1.2]{Shm}. The formulation in \cite[Theorem~3.4]{OS}
is particularly convenient here. Orponen and Shmerkin \cite{OS}
and Cohen, Shmerkin, Wang and Zakharov
\cite{CSWZ} study spread-out configurations and restricted projections.
At the projection step only an upper tree bound is used for the time
coordinate. We keep this bound separate from its conditional entropy
in the projection estimates of Section~\ref{sec:entropy}.

\subsection{Main results}
Let $n\ge2$. Write $z=(x,t)\in\R^n\times\R$ and consider
\begin{equation}\label{eq:operator}
 T_L f(z)=(2\pi)^{-n}\int_{\R^n}e^{i\phi(z,\xi)}
                         a_L(z,\xi)\wh f(\xi)\dd\xi,\quad L\ge2 .
\end{equation}
The functions $a_L(z,L\eta)$ have a common compact support in a coordinate
patch with $1/2\le|\eta|\le2$ and uniformly bounded derivatives of all
orders. The phase is real, smooth away from the zero section and
positively homogeneous of degree one in $\xi$. We first define
$T_L$ on Schwartz functions. For fixed $L$, integration by parts
in frequency gives rapid decay of the kernel in the input variable,
uniformly on the output patch. This also defines $T_L$ on $L^p$
for $1\le p<\infty$. On an open neighborhood of the normalized support
we assume the following.
\begin{enumerate}
\item The matrices $\partial_x\partial_\eta\phi(z,\eta)$ have their
least singular value bounded away from zero.
\item The cone parametrized by $\eta\mapsto\partial_z\phi(z,\eta)$ has
$n-1$ nonzero principal curvatures, uniformly bounded away from zero on
the normalized patch. The curvature counts are $(m,b)$ as above.
\end{enumerate}
Both hypotheses are local. A finite partition allows several patches,
with the largest loss among them in the conclusion.

Fix $0<\alpha\le1$. Let $\nu$ be a probability measure on a bounded
interval, with
\begin{equation}\label{eq:AD}
 c r^\alpha\le \nu([t-r,t+r])\le C r^\alpha
 \quad(t\in\supp\nu,\ 0<r\le1).
\end{equation}
We use the parameters
\begin{equation}\label{eq:parameters}
 d=n-1=m+b,\quad k=\lfloor n/2\rfloor,\quad j=d-k,\quad
 K=\frac{k+m}{2},\quad B=d-K=\frac{j+b}{2}.
\end{equation}
For $2\le p<\infty$ let $\Delta_p=1/2-1/p$.

\begin{theorem}\label{thm:main}
Suppose that the phase in \eqref{eq:operator} satisfies
\textup{(i)} and \textup{(ii)} and that $a_L$ obeys the support and symbol bounds above.
Let $\nu$ satisfy \eqref{eq:AD}. For every $\ve>0$, $2\le p<\infty$,
$L\ge2$ and $f\in L^p(\R^n)$ we have
\begin{equation}\label{eq:main}
 \|T_L f\|_{L^p(dx\,d\nu)}
 \lesssim_{\ve} L^{\max\{B\Delta_p,\,d\Delta_p-\alpha/p\}+\ve}
                  \|f\|_{L^p(\R^n)} .
\end{equation}
The constant is independent of $L$ and $f$. It may depend on the patch,
the uniform phase and amplitude bounds, $p$, $\alpha$ and the constants
in \eqref{eq:AD}.
\end{theorem}

The two affine functions of $1/p$ intersect at
\begin{equation}\label{eq:pc}
 p_*=2+\frac{2\alpha}{K}.
\end{equation}
In particular, for $n=4$ and $\alpha=1/2$ the two tests of the upper bound are
\begin{equation}\label{eq:four}
\begin{aligned}
 (m,b)=(2,1)&\colon\quad
 \|T_L f\|_{L^{5/2}(dx\,d\nu)}\lesssim_\ve L^{1/10+\ve}\|f\|_{5/2},\\
 (m,b)=(3,0)&\colon\quad
 \|T_L f\|_{L^{12/5}(dx\,d\nu)}\lesssim_\ve L^{1/24+\ve}\|f\|_{12/5}.
\end{aligned}
\end{equation}
For the first line $K=2$ and $B=1$. For the second $K=5/2$ and $B=1/2$.
At $\alpha=1$, the largest threshold over all signatures is
$2+2/k$, attained when $m=k$. These comparisons concern a single frequency
annulus. We do not infer a lossless estimate at the critical power.

\begin{theorem}\label{thm:lower}
For each $n\ge2$ and admissible $(m,b)$ there is a phase and an order zero family
as in \eqref{eq:operator} for which, for every $\nu$ as in \eqref{eq:AD}
supported in $[1,2]$, there are smooth compactly supported inputs $f_L$
with $\|f_L\|_p\sim_p1$ for $2\le p<\infty$, satisfying for $L\ge2$
$$
 \|T_Lf_L\|_{L^p(dx\,d\nu)}
 \gtrsim_p L^{\max\{B\Delta_p,\,d\Delta_p-\alpha/p\}}.
$$
The phase and the two pieces of each input may be chosen independently of $p$.
The constants in the lower bound may depend on the regularity constants of $\nu$.
\end{theorem}

There is a limitation even for the planar translation invariant model.
\begin{theorem}\label{thm:frostman}
Let $n=2$, $0<\alpha<1$, and $p=2+2\alpha$. There exist a probability
$\mu$ on $[1,2]$ with $\mu(I)\lesssim |I|^\alpha$ for every interval,
a fixed phase and a family as in \eqref{eq:operator}, and a sequence
$L\to\infty$ for which
$$
 \|T_L\|_{L^p(dx)\to L^p(dx\,d\mu)}
       \ge L^{(1-\alpha)\Delta_p/4-o(1)} .
$$
\end{theorem}
Here \eqref{eq:main} under the two-sided condition would have only
an arbitrarily small loss. We prove Theorem~\ref{thm:frostman}
directly in Section~\ref{sec:weak-measure}. Its proof and the
lower bound in Theorem~\ref{thm:lower} are independent of
Theorem~\ref{thm:main}.

The proof separates two questions about time. For a prescribed
tree of observation times we need an angular square sum estimate.
For a point on a ray we need a lower bound for the information it
carries about the ray. The first estimate is proved for the exact
quadratic evolution before passing to a variable phase. In this
passage the lower mass bound allows us to choose a reference time
in a ball of known mass.

For the second question consider an angular cell of width $D^{-s}$
and a time interval of length $D^{-i}$. Changing the angle within
the cell changes a displacement over this interval by $O(D^{-i-s})$.
At depth $i+s$ we can therefore resample the point and the ray label
independently conditional on a common observation. We bound the
resulting information loss by the deficit in an extremal problem
at that depth. Integrating the ensuing projection inequality up to
a time of positive conditional branching controls even the intervals
where the time variable does not branch.

\subsection{Organization}
Section~\ref{sec:entropy} proves the discrete projection estimates.
Section~\ref{sec:rays} uses them to derive the ray inequality.
We establish decoupling on a time tree in Section~\ref{sec:dec}
and prove the critical estimate for $n\ge3$ in Section~\ref{sec:operator}.
Section~\ref{sec:plane} treats the plane by minimizing the growth
rate of the number of observation times among extremizing sequences.
Section~\ref{sec:sharp} completes the proof of Theorem~\ref{thm:main}
and proves Theorem~\ref{thm:lower}. Appendix~\ref{sec:boundaries}
examines the hypotheses in the decoupling estimates and proves
Theorem~\ref{thm:frostman}.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $A\lesssim B$ means $A\le CB$ with $C$ independent of the fine scales,
and $A\sim B$ means $A\lesssim B\lesssim A$. A subscript allows the indicated
additional dependence. We write $a_+=\max(a,0)$.
\item $\wh\theta=(\theta,1)$ for $\theta\in\R^d$. In frequency coordinates
$\eta=\eta_n\wh\theta$ with $\eta_n$ in a fixed compact subinterval of
$(0,\infty)$. We use $\wh f(\xi)=\int e^{-ix\cdot\xi}f(x)\dd x$ and
$\cF_h f(\eta)=(2\pi h)^{-n/2}\wh f(\eta/h)$.
\item $[X]_r$ denotes the half-open grid cell of side $r$ containing $X$.
When a depth is used instead of a side length, $X_v$ denotes the prefix
of length $\lfloor v\log_2D\rfloor$ on the binary grid of final mesh $D^{-1}$.
The base $D$ will be specified in each application.
\item A time tree of exponent $\alpha$ has at most $C2^{\alpha l}$ occupied
descendants $l$ levels below any dyadic interval. The same $C$ works at
every depth. Packing disjoint balls centered on the support in
\eqref{eq:AD} gives this property, with a constant depending only on the
regularity bounds. Subtrees and dyadic restrictions rescaled to unit length
inherit the bound.
When a tree is used in an extremal problem its constant is fixed
before the scale tends to infinity. We take aligned dyadic descendants
for recursive calls. In a nonrecursive estimate, an interval at any
comparable location and length is covered by a bounded number of
original intervals at that scale. This gives the same covering bound
up to a fixed factor.
\item Unless indicated otherwise the normalized frequency data are
in $L^2$ and supported on a fixed compact part of the angular and
radial chart. Our angular windows of width $u$ have centers of
bounded multiplicity in each ball of radius $u$. They are supported
in fixed dilates of the caps and have uniform bounds for every fixed
derivative in $((\eta'-\theta\eta_n)/u,\eta_n)$. We use nested
protective cutoffs equal to one on the relevant supports. All
constants may depend on these bounds and on the dimension.
\end{itemize}

\section{Projections of point and velocity distributions}\label{sec:entropy}
\subsection{Finite distributions at increasing resolutions}\label{sec:regular}

Here and below, logarithms in counting arguments are to base two.
If $D=2^N$, write
$$
 H_D(X)=-\frac{1}{N}\sum_x p_x\log_2 p_x,\quad
 H_D(X\mid Y)=H_D(X,Y)-H_D(Y),\quad I_D(X;Y)=H_D(X)-H_D(X\mid Y).
$$
We omit the subscript in subsequential limits. Unnormalized entropies and
mutual informations are denoted by $\HH$ and $\II$. A bounded vector
without a subscript is read at final resolution. Half-open grids can
always be enlarged by a bounded number of neighbors. If each of two
codes determines the other up to $D^{o(1)}$ choices, conditioning on any
common variable gives the same limiting entropy. This follows by inserting
both codes in the entropy chain.

We give details of the selection convention used for limits of finite
distributions. The number of atoms of the original space is at most
$2^{C N}$. For a countable list of observations, include all finite
joint observations. For any fixed initial list of length $r$, first
discard atoms of probability less than $2^{-(C+2)N}$. Classify the
remaining atoms according to the dyadic sizes of the masses of the
$r$ fibers containing them. There are $O_{C,r}(N^r)$ classes.
In a class of probability $\tau$, remove any fiber whose remaining
mass is less than $\tau/(2r)$ times its original mass. Repeat until
no such fiber remains. A given fiber is deleted at most once, so
at most $\tau/2$ is lost. Choosing a largest class and increasing the
list sufficiently slowly gives a restriction of mass $2^{-o(N)}$.
On normalizing, every nonempty fiber of each listed observation $X$ has mass
$$
 D^{-H(X)+o(1)}
$$
uniformly, after passage to a subsequence. In particular, in each
nonempty fiber of $Y$ the number of possible $X$ is
$D^{H(X\mid Y)+o(1)}$, and their conditional probabilities are
$D^{-H(X\mid Y)+o(1)}$. We call a sequence with these properties
regularized. A further restriction of mass $D^{-o(1)}$ preserves
the limiting entropies of previously regularized observations, by the
upper bounds on their support sizes and individual masses. The new
fibers are regularized again when uniform conditional estimates are needed.

An arbitrary restriction can change the entropies of unprotected
observations. Accordingly, we impose the support, density or pointwise
bounds used in an application before making the restriction. For an
extremal value involving an entropy functional, the selection of the
class will be justified by averaging in Section~\ref{sec:extremum}.
A proportion at least $D^{-o(1)}$ will be called a subpower proportion.
In particular it need not tend to one.

The entropy of a prefix of a vector in $\R^a$, as a function of
relative depth, is nondecreasing and $a$-Lipschitz in the limit.
We take the limits first on rational depth lists. For a segment
$[v,v+l]$ we condition on its parent and measure the new entropies in
units $l\log_2D$. Each fixed $l$ is treated before $l$ tends to zero.
For example, at a differentiability point of $h(v)=H(X_v)$,
$$
 \frac{h(v+sl)-h(v)}l\longrightarrow s h'(v),\quad 0\le s\le1.
$$
More generally, if $|y-v|\le Cl$, then
$$
 \sup_{0\le s\le1}
 |h(y+sl)-h(y)-sl h'(v)|=o(l)
$$
whenever the endpoints lie in the domain. This follows by expanding
both terms at $v$ and applies to any partition interval containing $v$.
For each successive finite list we can choose $\log D$ so large that
$l\log D\to\infty$ and all prescribed errors in bits are $o(l\log D)$.
The conditional distributions in a parent are pushed forward by the
indicated changes of coordinates before any new selection is made.
If a list of new codes is equivalent at the relevant precisions to
regularized ones, their maximum probabilities and support sizes have
the exponents just given. They can therefore be regularized without
changing these exponents.

More explicitly, suppose that $A,B,C$ and all their indicated joint
observations are on the regularization list. In each surviving
$C$-cell, the probabilities of $(A,B)$ are ratios of the regularized
joint and marginal masses. This gives, uniformly in that cell,
$$
 \max_{a,b}\Prob(A=a,B=b\mid C)
       \le D^{-H(A,B\mid C)+o(1)},\quad
 \#\supp((A,B)\mid C)\le D^{H(A,B\mid C)+o(1)} .
$$
The two bounds persist for any equivalent code with subpower
multiplicity in both directions. In particular all marginal and
joint entropy exponents used to form a conditional mutual information
are preserved separately. If a new code uses a translation depending
on the parent, make the comparison with that parent fixed.
In a magnified interval of length $l$ the same proof uses errors
$o(l)$ in these exponents. Uniformity is needed only for the finite
list selected at this stage. For instance, for the $j$th local limit
one may specify the parent, the two endpoints and the first $j$
rational internal proportions, and require all their errors to be
at most $l/j$. Bounds on probabilities for a union of cells follow
by adding the pointwise bounds, without counting the number of possible
unions. This is how plane tests depending on a parent will be used.

For local limits at a real differentiability point we always take
rational endpoints within $o(l)$ of the desired ones, with rational
internal cuts. The entropy functions are compared before conditioning
on any individual cell. We then use the uniform fiber estimates at
the rational cuts. For example, at stage $j$ choose the endpoints
within $l/j$ and take the original scale large enough for all errors
on this finite list to be at most $l/j$. This convention also applies
to velocity parents and to several simultaneous cut positions.

\subsection{An inverse theorem and a one-dimensional consequence}

We record the consequence of Shmerkin's inverse theorem
\cite[Theorem~1.2]{Shm} that we need. See also
\cite[Theorem~3.4]{OS}. We use the counting $\ell^2$ norm.

\begin{theorem}[Convolution inverse theorem]\label{thm:inverse}
Given an integer $r\ge1$, $0<\zeta<1$ and $L_0\ge1$, there are an integer
$L\ge L_0$ and $\epsilon>0$ with the following property for all sufficiently
large $S$. Set $M=LS$. Let $\mu,\sigma$ be probabilities on
$2^{-M}\Z^r\cap[1/3,2/3]^r$ with
$$
 \|\mu*\sigma\|_2\ge2^{-\epsilon M}\|\mu\|_2.
$$
There are integers $N_0,\ldots,N_{S-1}\ge1$ with
$\prod_i N_i\le\#\supp\mu$ and a subset of $\supp\sigma$ of mass at
least $2^{-\zeta M}$. After a translation, this subset lies in the unit
cube, and each of its points lies in the central half of its dyadic
cube at every depth $iL$, $0\le i<S$. If $N_i<2^{(1-\zeta)rL}$,
then in each cube of depth $iL$ the translated subset lies within
$C_r2^{-(i+1)L}$ of an affine hyperplane which may depend on the cube.
\end{theorem}

For clarity, the centering can be arranged separately. Apply
\cite[Theorem~1.2]{Shm} at exponent two with tolerance $\zeta/2$,
using its unshifted conclusions. If $N_i$ is the branching number
in (A3) there, uniformity gives $\prod_iN_i=\#A\le\#\supp\mu$.
At rank $r$, (A4) gives $N_i\ge2^{(r-\zeta/2)L}$.
At smaller rank use (B4) and extend the affine plane to a
hyperplane. The retained mass in (B1) is at least $2^{-\zeta M/2}$.
With $\Delta=2^{-L}$, classify the points $y$
of the second set by the vectors $q_i=\lfloor4\{y/\Delta^i\}\rfloor$,
coordinate by coordinate. A largest class loses at most $4^{rS}$ in
mass. Translate this class by
$$
 v_S=\sum_{i=0}^{S-1}\Delta^i(3\one/8-q_i/4).
$$
For $L\ge3$, the partial sum $v_i$ is in $\Delta^i\Z^r$.
The relative coordinates at level $i$ move into $[3/8,5/8)$, with
a further displacement at most $3\Delta/(8(1-\Delta))<1/8$.
Thus the old parent is translated by $v_i$ and no two old parents are
merged. The tube bound is preserved by translation. Taking
$L_0\ge4r/\zeta$ accounts for the loss of mass.

\begin{lemma}\label{lem:scalar}
Let $R=2^m$. Let $B$ be a set of $R^{\beta+o(1)}$ points on the
$R^{-1}$ grid of a bounded interval. Assume that its tree has exponent
$\alpha$ with fixed constant, $0<\beta\le\alpha$. For the uniform
probability $\mu_B$ and a nonempty bounded $Z\subset R^{-1}\Z$, suppose that
$$
 \|\one_Z*\mu_B\|_2\ge R^{-o(1)}|Z|^{1/2}.
$$
Then $|Z|\ge R^{\beta/\alpha-o(1)}$.
\end{lemma}

\begin{proof}
A common fixed dyadic contraction and separate translations arrange the
support condition. Extend the grid by a bounded number of bits, depending
on $L$, to a depth $LS=m+O_L(1)$. Apply Theorem~\ref{thm:inverse} to
the uniform laws. The number of levels where $N_i\ge2^{(1-\zeta)L}$
is at most $\log_2|Z|/((1-\zeta)L)$. There are at most $C2^{\alpha L}$
children of the second set at each such step and at most $C'$ at
all other steps, since a hyperplane in the line is a point.
Translations preserve the covering bound up to a fixed factor.
Counting the retained mass gives
$$
 \beta-\zeta-\frac{\log_2 C'}{L_0}
 \le\frac{\liminf\log_R|Z|}{1-\zeta}
              \left(\alpha+\frac{\log_2 C}{L_0}\right).
$$
First increase $L_0$, then let $\zeta$ decrease to zero. The result
also holds for $Z$ of diameter $R^{o(1)}$ by the triangle inequality
over unit intervals and the $\ell^2$ contraction of probability
convolution. Indeed, some piece of relative size $R^{-o(1)}$ retains
the norm lower bound up to a subpower factor.
\end{proof}

\subsection{A dense graph estimate at an integer threshold}\label{sec:dense}

For a bounded set $S$ write $|S|_r$ for its covering number by grid
cells of side $r$. All asymptotic statements in the next lemma refer to
a sequence $R=2^m\to\infty$.

\begin{lemma}\label{lem:dense}
Let $A,B\subset\R^d$ and $\Theta\subset\R$ be bounded, $R^{-1}$-separated
sets of cardinalities $R^{p+o(1)},R^{\sigma+o(1)},R^{\beta+o(1)}$,
respectively. All bounds on the sets and all errors in the
hypotheses are uniform in the indicated points and parameters.
Suppose that $0<\beta\le\alpha\le1$ and, for $R^{-1}\le u\le1$,
\begin{equation}\label{eq:frost}
 |B\cap B(y,u)|\le R^{o(1)}u^\sigma |B|,\quad
 |\Theta\cap I_u|\le R^{o(1)}u^\beta|\Theta|
\end{equation}
for every ball and every interval of length $u$. The tree of $\Theta$
has exponent $\alpha$ with fixed constant. For each $\theta\in\Theta$ suppose
that there is $G_\theta\subset A\times B$ such that
\begin{equation}\label{eq:dense}
 |G_\theta|\ge R^{-o(1)}|A||B|,\quad
 |\{x+\theta b:(x,b)\in G_\theta\}|_{R^{-1}}\le R^{o(1)}|A|.
\end{equation}
If $1\le r\le d$ is an integer and $\sigma+\beta/\alpha>r$, then $p\ge r$.
\end{lemma}

\begin{proof}
Let $\sigma_0=\min(\sigma,r)$ and $\Delta=\sigma_0-r+\beta/\alpha$.
Suppose $p<r$. Fix $0<\eta<1/10$ so that $r(1-5\eta)>p$, and then choose
$\tau>0$ so small that $\tau+\tau/\alpha<\Delta/10$.
We work in blocks of $h$ binary digits. The relation between $h$ and
the step in Theorem~\ref{thm:inverse} will be specified below.

\smallskip
\noindent\textit{Tree selection.}
There is an orthogonal projection $\pi$ to $r$ coordinates after a
rotation such that the sum of squares of the masses of the $2^{-v}$ cells
of the projected uniform law on $B$ is at most $R^{o(1)}2^{-\sigma_0v}$
for every integer $0\le v\le m$.
Indeed, for a random projection the probability of projecting a difference
$w\ne0$ to length at most $u$ is $O_d(\min(1,(u/|w|)^r))$. When $r=d$
one uses the identity. Summing over dyadic distances using \eqref{eq:frost}
bounds the expected sum by
$$
 C R^{o(1)}\left(R^{-\sigma}
        +\sum_{j=0}^v2^{-\sigma j}2^{-r(v-j)}\right).
$$
Markov's inequality and a union bound cost only a polynomial in $m$.
The trees can be translated and contracted by fixed dyadic factors
for coding. Differences in the following argument are taken in the
original coordinates.

Let $m_0=\lfloor m/h\rfloor$. Split the occupied cells at depth $hm_0$
into classes such that within a class every surviving parent at level
$ih$ has between $2^{c_i-1}$ and $2^{c_i}$ children, with $c_i$
depending only on the class and the level. To do this, start at the bottom.
For each possible suffix of the branching sequence count the children
supporting that suffix and prepend the ceiling of the base two logarithm
of this count. A child may support several suffixes, but a terminal cell
receives just one sequence. There are at most $(rh+1)^{m_0}$ classes.
Do this for $\pi B$, retaining the original labels, and for $\Theta$.
Write $\lambda_h=2\log_2(rh+2)/h$. Discard classes of relative mass below
$2^{-2\lambda_h m}$. The loss is exponentially small for fixed $h$.
Averaging \eqref{eq:dense} over the remaining pairs of classes gives
$B_*,\Theta_*$ of relative sizes at least $2^{-2\lambda_hm}$ and
$$
 \sum_{\theta\in\Theta_*}|G_\theta\cap(A\times B_*)|
       \ge R^{-o(1)}|A||B_*||\Theta_*|.
$$
Only the density in this display is a subpower bound. The loss in the
sizes of the classes is retained in the prefix estimates.

Write $c_i,e_i$ for the respective branching exponents. For $v\le m_0$
we have
\begin{equation}\label{eq:trees}
\begin{aligned}
 \sum_{i<v}c_i &\ge \sigma_0vh-O(\lambda_h m)-o(m),&
 \sum_{i<m_0}c_i &\le \sigma_0m+m_0+o(m),\\
 \sum_{i<v}e_i &\ge \beta vh-O(\lambda_h m)-o(m),&
 e_i&\le\alpha h+O(1).
\end{aligned}
\end{equation}
For the first lower bound apply Cauchy--Schwarz to the projected masses
of the selected cells. For the upper bound the number of terminal cells is at
most $\min(|B|,2^{rhm_0})$. The other two bounds follow from the interval
bound in \eqref{eq:frost} and the tree condition.
For $v\ge\eta m/(2h)$ the fractions of indices $i<v$ with
$c_i\ge(r-1+\tau)h$ and with $e_i\ge\tau h$ are at least
$$
 \sigma_0-r+1-\tau-O(\lambda_h/\eta)-o(1),\quad
 \frac{\beta-\tau}{\alpha}-O_\alpha(\lambda_h/\eta+1/h)-o(1).
$$
Consequently at least $\Delta v/2$ indices satisfy
\begin{equation}\label{eq:overlap}
                c_i\ge(r-1+\tau)h,\quad e_{v-1-i}\ge\tau h
\end{equation}
once $h$ is large and then $m$ is sufficiently large.

\smallskip
\noindent\textit{Displacements with many edges.}
Delete vertices of $A$ of degree less than half the average degree
in the selected triples. The remaining $A_1$ has subpower proportion.
For any $A'\subset A_1$ of subpower proportion in $A$, take the uniform
law on the surviving triples $(x,b,\theta)$ with $x\in A'$.
Their number is at least $R^{-o(1)}|A||B_*||\Theta_*|$. Write
$U=[x+\theta b]_{R^{-1}}$ and let $Z_i$ encode $\pi b$ at depth $ih$.
Given $\theta,U,b$ there are $O_d(1)$ possibilities for $x$. Thus
$\HH(b\mid\theta,U)\ge\log_2|B_*|-o(m)$ by \eqref{eq:dense}.
Writing $m_Q=\#\{b\in B_*:Z_{m_0}=Q\}$, Jensen's inequality gives
$$
\begin{aligned}
 \HH(b\mid Z_{m_0})
 &\le\log_2\left(\frac{R^{o(1)}}{|B_*|}\sum_Q m_Q^2\right)\\
 &\le\log_2|B_*|-\sigma_0m+O(\lambda_h m)+o(m).
\end{aligned}
$$
Here the marginal probability of any $b$ is at most $R^{o(1)}/|B_*|$.
By the chain rule and \eqref{eq:trees}, the deficits
$c_i-\HH(Z_{i+1}\mid\theta,U,Z_i)$ are nonnegative and sum to
$O(\lambda_hm)+o(m)$. Among the indices in \eqref{eq:overlap} at least
$\Delta v/4$ therefore have conditional entropy at least
$(r-1+\tau/2)h$. The discarded indices may depend on $A'$.

Fix such an $i$. Sample $(\theta,U,Z_i)$ with its marginal law and
then draw two independent samples
$(x,b),(x',b')$ from the conditional law. For any fixed bounded number
of prescribed proper linear subspaces $V$ of $\R^r$, with probability
at least $\tau/3$ in this joint experiment one has
\begin{equation}\label{eq:disp}
 |\pi(b-b')|\lesssim2^{-ih},\quad
 \dist(\pi(b-b'),V)>2^{-ih-h}\quad\text{for all these }V.
\end{equation}
Indeed, after fixing the first copy, failure restricts the second to
at most $C2^{(r-1)h}$ child cells. If the success probability is $e$,
conditioning also on success or failure bounds the entropy by
$1+\log_2 C+(r-1)h+eh$ after averaging over the conditioning
values and the first copy. Independence within each fiber keeps
the averaged conditional entropy of the second copy unchanged.
This proves \eqref{eq:disp} for sufficiently
large $h$.

For a fiber $(\theta,U,Q)$ at level $i$ let $N_F$ count triples and
$M_Q$ count labels $b$ over $Q$. By \eqref{eq:dense},
$\sum_F M_Q\le R^{o(1)}|A||B_*||\Theta_*|$. Fibers with $N_F<\gamma M_Q$
have total relative mass at most $\tau/6$ for a suitable
$\gamma=R^{-o(1)}$. If $N_F^+$ counts successful ordered pairs, this yields
$$
  \sum_F N_F^+/M_Q\ge \gamma(\tau/6)\sum_F N_F .
$$
The total weight of ordered pairs $b,b'$ in a common cell, with
weight $1/M_Q$, is $|B_*|$. Hence a single pair satisfying
\eqref{eq:disp} allows at least $R^{-o(1)}|A||\Theta_*|$ different
$(x,\theta)$ with a partner in $A'$. The partner has bounded multiplicity
for fixed $b,b',x,\theta$. We may pass to a further subset of $A'$ of
subpower proportion, each of whose points admits at least
$R^{-o(1)}|\Theta_*|$ choices of $\theta$ leading back to $A'$.

\smallskip
\noindent\textit{Covering the inverse theorem scales.}
Take $h=\lfloor L/(100(r+1))\rfloor$, where $L$ will be the step of
Theorem~\ref{thm:inverse}. For each $s\in L\Z\cap[\eta m,m-2L]$
take $v=\lfloor s/h\rfloor+3$. There are at least $c m/h$ good indices
satisfying \eqref{eq:overlap} for this $v$, where $c>0$ depends only on
$\eta,\Delta$. Each good index satisfies the conditional entropy bound for
the current $A'$, in addition to \eqref{eq:overlap}. We say that
any such index covers $s$.
For any collection of remaining target scales, averaging over $i$ gives
one index covering at least a fraction $c$ of the collection, decreasing
$c$ by a fixed factor if necessary. Choose its displacement as above
and restrict the starting points. Recompute the good indices for that
subset. In every application of \eqref{eq:disp}, starting with
the first, exclude the zero subspace and the spans of all subsets
of at most $r-1$ previously selected projected displacements.
Choose $M_1$ with $(1-c)^{M_1}<\eta/r$ and repeat this
covering procedure $r$ times, each time starting with all targets and
the current set of vertices. The number of prescribed subspaces can be
bounded in advance by $(1+rM_1)^r+1$.

We obtain $M\le rM_1$ displacements $w_j=b_j-b_j'$ with associated
indices $i_j$. Except for a fraction $\eta$ of the targets, each is
covered by at least $r$ choices. Any $r$ normalized vectors
$2^{i_jh}\pi w_j$ have determinant of modulus at least $2^{-rh}$
by Gram--Schmidt. Their lengths are bounded. Thus for any unit normal
at least one of the $r$ has normal component of modulus $\gtrsim 2^{-rh}$.
Following the selected edges in reverse order of selection gives
$$
 \#\{(x,\theta_1,\ldots,\theta_M)\in A\times\Theta_*^M:
       x+\textstyle\sum_j\theta_j w_j\in A(O_M(R^{-1}))\}
       \ge R^{-o(1)}|A||\Theta_*|^M ,
$$
where $A(u)$ denotes the $u$-neighborhood. At each step fix one partner
for each allowed parameter. The choices counted in this inequality are
distinct tuples of parameters and starting points.

\smallskip
\noindent\textit{The last counting argument.}
Rotate and round $A$ and the individual increments to the $R^{-1}$ grid.
The new set $A_0$ has bounded multiplicity under rounding. If $\lambda$
is the law of the sum of the rounded increments for independent uniform
parameters in $\Theta_*$, Cauchy--Schwarz gives
$\|\one_{A_0}*\lambda\|_2\ge R^{-o(1)}|A_0|^{1/2}$.
Let $F(x)=\|\one_{A_0}(x,\cdot)\|_{\ell^2(\R^{d-r})}$ and let
$\lambda_0$ be the marginal on the first $r$ coordinates.
The triangle inequality on each slice gives
$$
 \|F*\lambda_0\|_2\ge\|\one_{A_0}*\lambda\|_2
             \ge R^{-o(1)}\|F\|_2 .
$$
Contract by a fixed dyadic factor, translate the two supports separately
and extend the grid to $m'=m+O_L(1)$ bits, a multiple of $L$.
Apply Theorem~\ref{thm:inverse} to $F/\|F\|_1$ and $\lambda_0$.
Denote the final law of the increment by $\widetilde\lambda$,
including the dyadic contraction, the preliminary translation and
the translation furnished by the theorem. Write $Y$ for the translated
retained set. Thus $\widetilde\lambda(Y)\ge2^{-\zeta m'}$.
The support bound for the first factor is $\#\supp F\le |A_0|$.
At a step $s$ with
$N_{s/L}<2^{r(1-\zeta)L}$ each parent of $Y$ has a hyperplane as in the
theorem.

At depth $s$ record, for each $\theta_j$, the first
$$
 b_j(s)=\max\{0,\lfloor s/h\rfloor+2-i_j\}
$$
blocks of $h$ bits, truncated at $m_0$. There is no upper truncation
for our targets or their next steps. In the same state the generated
values differ by at most $C_M(2^{-s-h}+2^{-m})$. By centering, the
values meeting $Y$ lie in one parent. At a step covered by at least $r$ choices and of small
branching choose one of the covering vectors whose normal component
has size at least $c2^{-i_jh-rh}$. Fix the next states of all other
parameters. Their remaining uncertainty is $O_M(2^{-s-L})$, so
$\theta_j$ must lie in an interval of length at most
$$
            C_M2^{-s-L+i_jh+rh}\le 2^{-(b_j(s)+1)h}.
$$
By \eqref{eq:overlap}, $e_{b_j(s)}\ge\tau h$. The number of possible
children at this block decreases by a factor at most $C2^{-\tau h}$.
If $J$ covered steps have small branching, iteration over the states gives
$$
 2^{-\zeta m'}\le\widetilde\lambda(Y)
       \le 2^{M(m_0+O(h))}(C2^{-\tau h})^J .
$$
For details, let $b_j=b_j(s)$ and $b'_j=b_j(s+L)$. Before
the restriction imposed by $Y$, a state has at most
$2^{\sum_j\sum_{b_j\le k<b'_j}e_k}$ next states. For the chosen
index $j$, $0\le b_j=v-1-i_j<b'_j$. Once all other next states
are prescribed, the interval bound permits $O(1)$ choices in place
of the bound $2^{e_{b_j}}$ in the first new block of this parameter.
Thus the upper bound is multiplied by at most $C2^{-\tau h}$.
All states outside the target range can be counted with the original
upper bounds. The block sums telescope, and the number of terminal
labels per last cell is at most $O(2^h)$ by separation. Divide by
$|\Theta_*|^M\ge 2^{M\sum_{k<m_0}(e_k-1)}$ to obtain the display.
The prefactor accounts for rounding the branching numbers and the
last incomplete block. The choice of the vector depends only on the
old state and the target, so no factor for the number of states is needed.
In particular $J/(m/L)\lesssim_r(\zeta+M/h)/\tau+o(1)$.
Choose $\eta,\tau,c,M_1$ first, then $\zeta<\eta$ sufficiently small,
then $L_0$ sufficiently large. With $L$ supplied by the inverse theorem,
let $m$ tend to infinity. At least $(1-3\eta-o(1))m/L$ steps have large
branching. Thus $p\ge r(1-3\eta)(1-\zeta)>p$, a contradiction.
\end{proof}

\subsection{Two linear projection estimates}\label{sec:linear}

Consider a sequence of points $Y=(y,T)\in\R^n\times\R$
and velocities $V\in\R^n$, all in fixed bounded sets. Suppose
\begin{equation}\label{eq:point}
 H(Y_u)=hu,\quad I(Y;V)=0,\quad H(V_u)\ge cu\quad(0\le u\le1).
\end{equation}
We require the following bounds at each fixed rational depth,
with the error uniform over all cells:
\begin{equation}\label{eq:flat-point}
 \#\supp(Y_u)\le D^{hu+o(1)},\quad
 \sup_P\Prob(Y_u=P)\le D^{-hu+o(1)},\quad
 \sup_J\Prob(V_u=J)\le D^{-cu+o(1)} .
\end{equation}
They follow from \eqref{eq:point} for regularized joint tables.
Assume the time tree bound of exponent $\alpha$. For a fixed velocity
$v$ write $U(v)=y-Tv$ and set $U=U(V)$. In this subsection $p,z$ denote
the two projection entropies. Write
$$
 p=H(U\mid V),\quad \beta=H(T\mid U,V)=h-p .
$$
The last equality holds since $U,T,V$ recover $Y$ to bounded multiplicity.
All independent choices made below are auxiliary counting experiments.
The actual law in \eqref{eq:point} need only have vanishing normalized
mutual information.

\begin{lemma}\label{lem:linear}
The following two statements hold.
\begin{enumerate}
\item Let $y=(x,Z)$ and $V=(Q,0)$, where $Q\in\R^{n-1}$. Suppose that
at all rational depths $0\le u<u'\le1$ we have
$$
 \sup_{P,J}\Prob(Y_u=P,Z_{u'}=J)
             \le D^{-hu-\zeta(u'-u)+o(1)} .
$$
On regularized tables this is equivalent to
$H(Z_{u'}\mid Y_u)\ge\zeta(u'-u)$. Suppose also that
$\beta\ge\beta_0>0$. For every integer $1\le r\le n-1$ one has
\begin{equation}\label{eq:flat}
        p\ge\zeta+\max\{c,r\one_{\{c+\beta_0/\alpha>r\}}\}.
\end{equation}
\item Suppose that $V$ takes values on a smooth hypersurface
with all principal curvatures bounded away from zero. We allow
the surface to vary with the scale, in a bounded number of charts
on which the parametrization and the Gauss map in the parameters
are bi-Lipschitz with uniform constants and have uniform $C^2$ bounds.
Assume $c>\lfloor(n-1)/2\rfloor$. Denote a unit normal by $N(v)$ and set
$Z=N(V)\cdot U$. Then
\begin{equation}\label{eq:normal}
                     p+\alpha H(Z\mid V)\ge h .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We explain why one may optimize over regularized laws even if the
initial projection cells themselves have not been regularized. This
point is also used for the parameter version in Section~\ref{sec:spread}.
Take a nonnegative linear combination $F$ of $p$ and $z=H(Z\mid V)$
as the first objective to be minimized. It suffices to find a
regularized sequence satisfying the same hypotheses on the point,
velocity and time tree, with first objective at most the initial one.
Here and below the lower bound on $\beta$ in (i) is recovered by
minimizing $p$.

In (ii) first assign each velocity to a chart, keeping the chart
index in the partition below. It costs $O(1)$ bits. Choose one
representative on the support in each occupied final cell of $Y$
and of $V$, separately in each velocity chart. All earlier prefixes
and their Lipschitz images then change by bounded multiplicities.
For the plane tests of Section~\ref{sec:spread}, keep the parameter
on its original tree and take a representative
in the same terminal parameter cell. There are polynomially many
atoms. Apply the procedure of Section~\ref{sec:regular}, keeping
\emph{all} the retained classes, using threshold
$\tau D^{-\epsilon_D}/r$ on a list of length $r$, where
$\epsilon_D\downarrow0$ slowly. The removed mass in a class is at
most $\tau D^{-\epsilon_D}$. Choose the list to grow slowly enough
that the number of classes is $D^{o(1)}$, and combine negligible
classes and all deleted atoms into one exceptional part of mass
$o(1)$. The other classes have probability at least $D^{-o(1)}$.
Let $C$ denote the resulting partition. In normalized units,
$$
\begin{aligned}
 \sum_b\Prob(C=b)I_D(Y;V\mid C=b)&\le I_D(Y;V)+H_D(C)=o(1),\\
 \sum_b\Prob(C=b)F_D(b)&\le F_D ,
\end{aligned}
$$
where $F_D(b)$ is computed under the conditional law, the second
line following from conditioning in each projection entropy.
Markov's inequality discards a further $o(1)$ mass so that the
remaining conditional mutual informations are uniformly $o(1)$.
Some remaining class has $F_D(b)\le F_D+o(1)$ since the objectives
are nonnegative and bounded. Its probability is $D^{-o(1)}$.
All the pointwise upper bounds persist, support sizes only decrease
and the time tree constant is unchanged. In particular the two point
bounds in \eqref{eq:flat-point} force the same $h$ after selection.
The same reasoning preserves a uniform upper bound for any family
of events such as \eqref{eq:avoid}. Choosing such a class at each
resolution and passing to limits proves the reduction.

For the minimization fix $h,c$, the time tree constant and the
geometric bounds. Take the point box large enough to contain the
unit cube arising from a magnification. The preceding selection
allows us to work in a single chart. We may subdivide it a bounded
number of times so that projection to the tangent plane at any of
its points is uniformly bi-Lipschitz on it.
In (i) fix also the interval bounds for $Z$.
In (i) minimize $p$ and then $z$ over regularized laws.
In (ii) minimize $p+\alpha z$ and then $p$. The condition
$\beta\ge\beta_0$ is not imposed in this minimization, so the first
minimum in (i) has $\beta$ at least as large as the original value.
All extrema here are taken over limits. To attain an infimum, take a
sequence of limits tending to it and select from its $j$th sequence
a sufficiently fine sample realizing the first $j$ conditions and
entropies with error at most $1/j$. Compactness of bounded entropy
coordinates and a diagonal subsequence suffice. Use a second such
diagonal inside the class attaining the first minimum.

Condition on a point cell $Y_u$ and magnify the next $l$ units of depth.
Use the first $l$ units of the velocity. The time tree in the rescaled
parent is a descendant tree with unchanged constant. For the grid
take the lower corner as origin, so the rescaled time intervals are
exactly descendants. By regularization
and $I(Y;V)=0$, each velocity prefix occurring in such a parent
has the same probability exponent there as in the marginal.
For an absent prefix the corresponding upper bound is automatic. The rescaled point
prefixes have entropy $hs$, $0\le s\le1$, in the new units. The
interval assumption in (i) persists since a new point prefix is a
deeper old point prefix. If $(y_0,t_0)$ is its lower corner, the new
projections before dilation are
$$
   y-y_0-(T-t_0)V,\quad N(V)\cdot(y-y_0-(T-t_0)V)
$$
in (ii), and the last coordinate in (i) is just the corresponding
coordinate difference. Replacing $V$ by its $l$-prefix in these
expressions costs bounded multiplicity. Releasing the later bits of
$V$ does not change the limiting conditional entropies since
$I(Y;V\mid Y_u,V_l)=0$. This argument uses the point translation
before reducing the angular precision. For example, if $V_l^*$
denotes a representative at depth $l$, the vector error is
$(T-t_0)(V-V_l^*)=O(D^{-u-l})$. The normal error has this same
size since both $y-y_0$ and $T-t_0$ are $O(D^{-u})$. Jointly with
the full label $V$, the translated cells at each internal depth
therefore have the original conditional exponents. Dropping the
suffix after $V_l$ changes a conditional entropy by at most
$I(Y;V\mid Y_u,V_l)$ up to these cell errors, by data processing.
Apply the parent bounds of Section~\ref{sec:regular} to the joint
codes with both choices of angular precision. This realizes the
rescaled law in the minimizing class. To see that the second
objective is preserved in this step, include in the old countable
list all the translated vector and scalar observations at rational
$u,l$, with the first $l$ velocity digits and all rational internal
point prefixes. Conditional on a parent, these joint codes have
the two support and mass bounds of Section~\ref{sec:regular}.
Any further regularization to add new observations preserves all
these entropies, in particular both $p$ and $z$ in local units.
For a fixed rational partition all parents obey the same estimates.
The identities extend to real cut positions by prefix comparison.
In the flat case the interval
bound for the fixed scalar uses no velocity at all.

On a partition of $[0,1]$, the sum of the entropies
$H(U_{u+l}\mid Y_u,V)$ is at most $p$, since $Y_u,V$ give $U_u$.
The same holds for $Z$ and $z$. Each segment satisfies the lower
bound from the first minimum times its length, so equality holds in
that comparison on every segment. The rescaled laws now qualify for
the second minimum. Applying the same summation to it gives, for the
minimizing law,
\begin{equation}\label{eq:reset}
\begin{aligned}
 H(U_{u+l}\mid Y_u,V)&=pl,& H(U_u\mid V)&=pu,\\
 H(Z_{u+l}\mid Y_u,V)&=zl,& H(Z_u\mid V)&=zu,\\
 H(Y_u\mid U_{u+l},V)&=\beta u,&
 H(Y_u\mid Z_{u+l},V)&=(h-z)u.
\end{aligned}
\end{equation}
Indeed equality holds in the projected entropy chains as well.
The last line follows by computing the joint entropy in the opposite
order. Conditioning between $Y_u$ and $Z_u$ gives
$H(Z_{u+l}\mid U_u,V)=zl$ and hence
$H(U_{u+l}\mid U_u,Z_{u+l},V)=(p-z)l$.
When the finest point and projection codes used have depth $v$,
one can keep just $V_v$ in these support counts. All these codes are
determined by $Y_v,V_v$ to bounded multiplicity, and
$I(Y;V\mid V_v)=0$. The same is true for every conditioning
label $V_w$ with $v\le w\le1$. Indeed, for any joint code $A$
of these observations,
$$
  0\le H(A\mid V_w)-H(A\mid V)\le I(Y;V\mid V_w)=0 .
$$
The upper bound is data processing up to bounded cell errors.
We include both the joint code and each conditioning code with
these label depths on the regularization list. Taking ratios gives
the counts in every surviving fiber, including those of the longer
velocity labels below. All changes of units here and below can
use the exact powers of two of the prefix lengths. In particular the
time grid is never replaced by one of merely comparable cardinality.
For the limiting entropy one can round depths within a bounded number
of bits, and for a descendant time tree one uses an aligned dyadic
interval. Its upper counting constant stays fixed.

\smallskip
\noindent\textit{An observation at a velocity parent.}
Let $f(s)=H(V_s)$ and let $f'(i)=\sigma>0$, $0<i<1$.
Choose $l\downarrow0$, $l<\min(i,1-i)$, and write
$\rho=D^{-i}$, $R=D^l$, $r_0=R^{-1}$. For a fixed velocity parent at
$i$ the descendants at $i+l$ have cardinality $R^{\sigma+o(1)}$.
After rescaling by $1/\rho$ the uniform law on these labels assigns
mass at most $R^{o(1)}u^\sigma$ to balls of radius $r_0\le u\le1$.
This follows from
$f(i+vl)-f(i)=\sigma vl+o(l)$ uniformly for $0\le v\le1$.
One first uses a finite net in $v$ and then lets the mesh tend to zero.
The same estimate holds with multiplicities if later descendants
are used as labels.
All these counts refer to the same parent. We take rational
approximations to $i$ as in Section~\ref{sec:regular}. For instance,
a ball of radius $R^{-v}$ after dilation meets boundedly many
descendants at relative depth $v$, and each accounts for a fraction
$D^{f(i)-f(i+vl)+o(l)}$ of the terminal labels. This argument
also applies to the longer labels used below.

Call a point cell and a velocity label incident when they occur
together. By \eqref{eq:point} and regularization each label is
incident to a subpower proportion of the point cells. Here all
subpower factors are in $R$, using errors $o(l\log D)$ as in
Section~\ref{sec:regular}. Cauchy--Schwarz on the point degrees
gives an anchor $v_0$ which has a subpower proportion of the points
in common with each of a subpower proportion of the other labels $v$.
Write $U_0=U(v_0)$ and $Z_0$ for the anchor projections.
Use one representative for each point cell, the same for every
incident label. At the finest depth $w$ in the count, replacing
a witnessing pair by these representatives changes each projection
by $O(D^{-w})$, uniformly on the bounded chart. For upper bounds
on the number of values in a fixed fiber we sum over the bounded
number of neighboring conditioning cells, then enlarge each possible
output cell by boundedly many neighbors. Lower bounds on the number
of common points count the original point cells themselves.
Group the points incident to the anchor by
$$
                       ((U_0)_i,(Z_0)_{i+l}).
$$
There are at most $D^{pi}R^{z+o(1)}$ groups. By \eqref{eq:reset}
each contains at most $D^{\beta i}R^{h-z+o(1)}$ point cells at depth $i+l$.
The product is the total point count up to a subpower factor.
By averaging, one group has at least
$D^{\beta i}R^{h-z-o(1)}$ common points for each of a subpower proportion
of the partners. In this group let $u_0$ be the representative of
$(U_0)_i$, and take the codes
$$
 x=[(U_0-u_0)/\rho]_{r_0},\quad b_T=[T]_{r_0},\quad Q_v=(v_0-v)/\rho .
$$
A cell is identified with its representative in sums. Let $X,B_0$
be the sets of position and time codes. We have
\begin{equation}\label{eq:count-block}
\begin{aligned}
 |X|&\le R^{p-z+o(1)},& |B_0|&\le R^{\beta+o(1)},\\
 |B_0\cap I_u|&\le R^{\beta+o(1)}u^\beta,&
 \#\{Y_{i+l}\text{ over }(x,b_T)\}&\le D^{\beta i}R^{o(1)} .
\end{aligned}
\end{equation}
To check the conditional counts, for $0\le s\le l\le i$ and
$w=i$ or $w=i+l$ one has
$$
 H(T_s\mid U_w,V)=H(Y_s\mid U_w,V)=\beta s.
$$
Here $U_w$ means the prefix of the projection. The first equality
uses the time coordinate of $Y_s$ in one direction and the equation
$y=U+TV$ in the other. The second is \eqref{eq:reset}. In particular
$$
 H(T_l\mid T_s,U_i,V)=\beta(l-s),\quad
 H(Y_{i+l}\mid T_l,U_{i+l},V)=\beta i.
$$
These are upper support counts in each conditioned fiber by
regularization. A finite mesh of values $s/l$ and nesting give the
interval bound uniformly. For the first time count we condition
only on the anchor and $(U_0)_i$, before imposing the scalar slice.
The final count uses the full $(U_0)_{i+l}$ and $T_l$.
Restricting to the scalar slice can only reduce these counts.

Thus each retained partner gives at least $R^{p-z+\beta-o(1)}$
distinct pairs $(x,b_T)$. Their sums $x+b_TQ_v$ occupy at most
$R^{p-z+o(1)}$ cells. In fact $U(v)=U_0+\rho TQ_v$, the partner's
$i$-prefix has bounded multiplicity, and its scalar at depth $i+l$
has bounded multiplicity too. This last fact is exact for a fixed
coordinate. On a curved velocity graph, with $N_0=N(v_0)$, use
$$
 N(v)\cdot U(v)-N_0\cdot U_0
   =(N(v)-N_0)\cdot u_0+O(\rho^2).
$$
The error is $O(\rho r_0)$ since $l<i$. Projecting the positions and
velocities onto the anchor tangent plane now has bounded rounding
multiplicity, since the normal thickness of the positions is $O(r_0)$
and $|N_0\cdot Q_v|\lesssim\rho$. In the flat case just discard the
last coordinate.

Cauchy--Schwarz on the sum cells gives at least
$R^{p-z+2\beta-o(1)}$ quadruples per partner with
\begin{equation}\label{eq:edge}
                  |x+(b_T-b_T')Q_v-x'|\lesssim r_0 .
\end{equation}
For fixed $x,b_T,b_T',v$ the multiplicity of $x'$ is bounded.
Average over $v$ and $b_T'$ to fix a common $b_T'$, then retain a
subpower proportion of $b_T$ with a subpower proportion of all pairs
$(x,Q_v)$ satisfying \eqref{eq:edge}. The parameter set of differences
has the required interval and tree bounds by \eqref{eq:count-block}.
Both cardinality upper bounds in \eqref{eq:count-block} are attained
in the exponent. For $\beta>0$ we can choose a difference of size
at least $R^{-o(1)}$, by first excluding differences smaller than
$R^{-\delta}$ for fixed $\delta>0$ and then taking a diagonal sequence.
Fixing a vertex of large degree, the velocity ball estimate gives
$p-z\ge\sigma$. If $\sigma+\beta/\alpha>r$, Lemma~\ref{lem:dense}
gives $p-z\ge r$. In applying that lemma one may round both
projected sets on the $r_0$ grid and keep their occupied cells.
The rounding multiplicities are bounded and each sum moves by
$O(r_0)$. If the common difference set was restricted to a subpower
fraction, its interval probability bounds deteriorate by a subpower
factor but its tree constant does not increase except for a fixed
translation factor. Thus the cardinality, separation and density
requirements all hold simultaneously.

In (i), $z\ge\zeta$ by the interval assumption and independence.
For any $0<c'<c$ we can take $i$ with $\sigma>c'$. If the threshold
in \eqref{eq:flat} is strict, take $c'$ sufficiently close to $c$.
The case $c=0$ follows from $p\ge z$ since $\beta_0\le\alpha$.
Passing from the minimum to the original $p$ proves (i).

\smallskip
\noindent\textit{The scalar estimate on a curved graph.}
It remains to prove $z\ge\beta/\alpha$ at the joint minimum in (ii).
We may assume $\beta>0$. Choose $i<1/3$ with $f'(i)=\sigma>\lfloor d/2\rfloor$,
where $d=n-1$, and take the velocity and point labels at depth $2i+l$.
We can find three velocities with a common subpower proportion of
points and with
\begin{equation}\label{eq:pairing}
 Q=(v_0-v_1)/\rho,\quad w=(N(v_2)-N(v_0))/\rho,\quad
                              |w\cdot Q|\ge R^{-o(1)}.
\end{equation}
To see this, take the three labels independently in one parent.
The expected fraction of common points is at least a subpower by
the third moment of the point degrees. With $v_0$ fixed, $Q,w$
are independent. Their projections to the anchor tangent plane have
the ball bounds of exponent $\sigma$ by the bi-Lipschitz assumption.
The discarded normal components are $O(\rho)$.
Write $j_0=\lfloor d/2\rfloor$. For fixed small $\delta>0$, raise
the probability of $|w\cdot Q|\le R^{-\delta}$ to the power $j_0+1$
and apply Jensen in $w$. Take $j_0+1$ independent copies of $Q$.
Except for an event of probability bounded by a negative power of $R$,
each avoids the $R^{-\delta/(2j_0+2)}$-neighborhood of the span of
its predecessors. Indeed a tube about a $j_0$-plane at width $u$ has
mass at most $R^{o(1)}u^{\sigma-j_0}$ by covering. The smallest singular
value is then $\gtrsim R^{-\delta/2}$. Simultaneous small pairings
force $w$ within $O(R^{-\delta/2})$ of a subspace of dimension
$d-j_0-1\le j_0$. This also costs a fixed power. Letting $\delta$
decrease proves \eqref{eq:pairing}.

Write $Z_2=N(v_2)\cdot U(v_2)$. On the common point set,
$$
 Z_2-Z_0=\rho w\cdot U_0-T N(v_2)\cdot(v_2-v_0).
$$
After conditioning on $Y_i$, the last term is a fixed translation
up to $O(\rho^3)=o(\rho^2 r_0)$. To bound the number of values of
$w\cdot U_0$, read the following codes in order:
\begin{equation}\label{eq:five}
 (Y_i,(Z_0)_{i+l}),\quad (Z_0)_{2i},\quad Y_{i+l},\quad
                  (Z_0)_{2i+l},\quad Y_{2i+l}.
\end{equation}
By \eqref{eq:reset} their successive log support bounds, in base $D$,
are
$$
 hi+zl,\quad z(i-l),\quad(h-z)l,\quad zl,\quad (h-z)i
$$
up to $o(l)$. In particular the third exponent comes from
$$
\begin{aligned}
 H(Y_{i+l}\mid Y_i,Z_{2i},V)
 &= H(Y_{i+l}\mid Z_{2i},V)-H(Y_i\mid Z_{2i},V)\\
 &= (h-z)(i+l)-(h-z)i=(h-z)l ,
\end{aligned}
$$
where $i+l\le 2i$ and we used the last line of \eqref{eq:reset}.
The five exponents sum to $h(2i+l)$. Write $M_j$ for the five
successive branching upper bounds including their subpower factors,
and let the common points number $\delta_*\prod_{j=1}^5 M_j$, so
$\delta_*=R^{-o(1)}$. Prune from level four down to level one.
At level $j$ delete every node with fewer than
$(\delta_*/10)M_{j+1}$ currently surviving children. At most
$\prod_{a\le j}M_a$ nodes are tested, and each deleted node accounts
for at most $(\delta_*/10)\prod_{a>j}M_a$ leaves.
More than half the common points survive. Thus there are at least
$(\delta_*/2) M_1$ first codes, for each of which we can fix a
second code and retain $R^{h-z-o(1)}$ third codes each with
$R^{z-o(1)}$ fourth codes.

Within any of these fixed first and second codes $(Z_2)_{2i}$ has
bounded multiplicity, by the difference formula. There are at most
$R^{2z+o(1)}$ pairs of deep scalar cells. For each retained
third code $C$ let $\mathcal P_C$ consist of the pairs of deep
scalar cells realized by its descendants. Each such pair determines
$[w\cdot U_0]_{D^{-i-l}}$ up to bounded multiplicity by the difference
formula, and a third code has only boundedly many values of this last
cell. Select one third code for each attained value, counting repeated
codes with their multiplicities. If $N_*$ values occur, then
$$
  N_* R^{z-o(1)}\le\sum_{C\ {\rm selected}}\#\mathcal P_C
                 \lesssim R^{2z+o(1)} .
$$
Indeed $\#\mathcal P_C\ge R^{z-o(1)}$ by the fourth codes, and
at most a bounded number of selected codes can use a given pair.
Hence $N_*\le R^{z+o(1)}$.
In this counting a third code used for a particular value may
also realize nearby values. All of them are within $O(D^{-i-l})$
of one another, so even the pairs arising from those other values
have bounded multiplicity. Also, a given $Y_{i+l}$ determines
$Y_i$ and allows only boundedly many $(Z_0)_{i+l}$ cells. Since
we kept just one second code per first code, the same $Y_{i+l}$
has bounded multiplicity among the retained third codes.

For each retained third code fix a witnessing point, using its
$(U_0)_i$ cell in the next grouping. Group the third codes by
$((U_0)_i,(Z_0)_{i+l})$.
There are at most $D^{pi}R^{z+o(1)}$ such groups. Select one with at
least $D^{\beta i}R^{h-z-o(1)}$ third codes. Apply \eqref{eq:count-block}
with the single partner $v_1$. Within the chosen group let the
degree of $x$ be the number of distinct $b_T$ occurring with it.
The third codes at positions of degree below $\lambda R^\beta$
number at most
$$
 R^{p-z+o(1)}\lambda R^\beta D^{\beta i}
   =\lambda D^{\beta i}R^{h-z+o(1)} .
$$
Choose $\lambda=R^{-o(1)}$ small enough to discard fewer than half.
The group has at most $D^{\beta i}R^{o(1)}$ possible $Y_i$ cells.
Fix one containing at least $R^{h-z-o(1)}$ remaining third codes.
Each $x$ accounts for at most $R^{\beta+o(1)}$ of these by
\eqref{eq:reset}. Hence their set $X_*$ satisfies
\begin{equation}\label{eq:XS}
        |X_*|=R^{p-z+o(1)},\quad
        |\{w\cdot x:x\in X_*\}|_{r_0}\le R^{z+o(1)} .
\end{equation}
Indeed the group has a fixed $(Z_0)_{i+l}$, so fixing $Y_i$
also fixes the first code and hence the one second code chosen
above. The bound for $w\cdot U_0$ therefore applies before
translation by $u_0$ and dilation by $1/\rho$.
For each $x\in X_*$ now restore all its time partners from the
merged group. Taking the times only from the fixed $Y_i$ would
lose the required branching. The upper bound for the sum cells
continues to hold. By Cauchy--Schwarz we recover \eqref{eq:edge}
with $Q$ in place of $Q_v$, on at least
$R^{-o(1)}|X_*||B_0|^2$ quadruples.

Partition the coordinates perpendicular to $Q$ into cubes of side
$C r_0$. Finitely many translated grids suffice to keep a fixed
fraction of pairs together. In some resulting tube the number of
quadruples is at least $R^{-o(1)}$ times the number of its points
times $|B_0|^2$. Use $Q$ as the basis vector of the longitudinal
coordinate, in the sense that displacement by $Q$ adds one.
Rounding that coordinate at mesh $r_0$ gives a set $Z_*$ of bounded
multiplicity. The error in \eqref{eq:edge} is now $R^{o(1)}r_0$.
Use left endpoints for the time cells. The error allows
$R^{o(1)}$ grid shifts. At each shift the number of pairs is
bounded up to constant factors by the autocorrelation at zero
of $\one_{Z_*}*\one_{B_0}$, by Cauchy--Schwarz. Thus
$$
 \|\one_{Z_*}*\mu_{B_0}\|_2^2
 \ge R^{-o(1)} |Z_*| .
$$
The diameter of $Z_*$ is $O(|Q|^{-1})=R^{o(1)}$. The time set
has cardinality $R^{\beta+o(1)}$ and inherits the fixed tree bound
by truncation. Lemma~\ref{lem:scalar} gives $|Z_*|\ge R^{\beta/\alpha-o(1)}$.
By \eqref{eq:pairing} a single $w$-projection cell meets only
$R^{o(1)}$ such longitudinal cells. By \eqref{eq:XS},
$z\ge\beta/\alpha$. This proves (ii) by the choice of the first minimum.
\end{proof}

\subsection{Velocities avoiding hyperplanes}\label{sec:spread}

For the decoupling argument we need a different consequence of the
inverse theorem. Let $K_0$ be a fixed large power of two. In this
subsection there are $N$ levels in base $K_0$. Let $\Omega\in\R^d$
be the parameter of a velocity graph $V=\Gamma(\Omega)$ in $\R^{d+1}$.
Assume that the chart and its Gauss map are uniformly bi-Lipschitz,
with bounded second derivatives on the patch. For a subset $I$ of
the first $\lfloor uN\rfloor$ levels, at every level in $I$ prescribe
an affine hyperplane in every parent. Let $\mathcal E_I$ be the
event that the selected child meets the prescribed hyperplane at
each of these levels. Suppose that for some fixed $\xi>0$ and
$0\le\eta<1/2$ we have
\begin{equation}\label{eq:avoid}
 \Prob(\mathcal E_I)\le
       K_0^{-\xi(|I|-\eta\lfloor uN\rfloor)_++o(N)}
\end{equation}
for each fixed $0<u\le1$, uniformly in $I$ and the hyperplanes.
It suffices to require this for rational $u$. The condition is on the
parameter cells, even when the corresponding velocity cells are curved.

\begin{lemma}\label{lem:spread}
Let $Y=(y,T)$ be bounded with the two point bounds in
\eqref{eq:flat-point} at base $D=K_0^N$, taken on aligned prefixes.
Write $U=y-T\Gamma(\Omega)$. Suppose $I(Y;\Omega)=0$ and
$H(T\mid U,\Omega)\ge b_0>0$. Under \eqref{eq:avoid},
$$
                        h\ge d+1-4d\eta+b_0 .
$$
\end{lemma}

\begin{proof}
With $Z=N(\Gamma(\Omega))\cdot U$, minimize $p=H(U\mid\Omega)$
first and then $z=H(Z\mid\Omega)$ on regularized tables,
retaining \eqref{eq:avoid}, the two point bounds and independence.
The reduction at the start of the proof of Lemma~\ref{lem:linear}
with first objective $p$ gives an initial regularized competitor with
$p$ no larger than the given one. In particular $h-p\ge b_0$ there
and at the minimum.
In a point parent, the probability of each velocity prefix of length
$lN$ is bounded by its marginal probability times $K_0^{o(N)}$.
This follows from regularization and $I(Y;\Omega)=0$.
The comparison holds for every union of cells, hence for all prescribed
plane events at once. The rescaled prefix condition at $u$ is the old
one at $lu$, to within a bounded rounding error in depth. Keep the
original parameter grid and truncate its digits without translating
the angular origin. Thus the minimization and \eqref{eq:reset} apply with
$\beta=h-p\ge b_0$. No upper bound on a reduced time dimension is
required.

First we show
\begin{equation}\label{eq:spreadthin}
                         p-z\ge d(1-2\eta).
\end{equation}
Take $N=2m$ and $R=K_0^m$, ignoring at most one terminal digit.
In every occupied angular parent $J$ at depth $m$ the incidence
relation to the final point cells has subpower density. Perform the
anchor selection leading to \eqref{eq:count-block} at $i=l=1/2$,
using the full descendants of this parent. The estimates for the
time codes use only $l\le i$, and the normal error is $O(R^{-2})$
before rescaling, so both remain valid. We do not invoke a positive
lower bound on the angular derivative in this selection. Let
$\Omega_J$ be the terminal parameter labels and $v_0=\Gamma(\omega_0)$
the selected anchor. With
$Q_\omega=R(v_0-\Gamma(\omega))$, average \eqref{eq:edge} over time
pairs. Pairs with separation at most $R^{-\delta}$ cost
$O(R^{-\delta\beta+o(1)})$ by \eqref{eq:count-block}.
For some $R^{-o(1)}\le|w_J|\lesssim1$ we obtain
$$
 \#\{(\omega,x,x')\in\Omega_J\times X^2:
                 |x+w_J Q_\omega-x'|\lesssim R^{-1}\}
                   \ge R^{-o(1)}|\Omega_J||X|.
$$
Here $|X|\le R^{p-z+o(1)}$ and all position codes lie in one
anchor normal slice of thickness $O(R^{-1})$.
Use the inverse of $\Gamma'(\omega_0)$ on its image and extend it
by zero on the normal line. On this slice its grid multiplicity is
bounded, and it maps $Q_\omega$ to $R(\omega_0-\omega)+O(R^{-1})$.
This reduction to the original parameter coordinates is essential for
using \eqref{eq:avoid}.

The constants in the following grid comparison may depend on the
fixed parameter box and uniform chart bounds. Contract to the central
third and round to a dyadic grid of depth
$M=L\lceil(\log_2R+C_d)/L\rceil$, for a sufficiently large fixed
$C_d$. Let $\mu$ be the uniform probability on the transformed
positions and let $\lambda$ be the push-forward of the uniform
parameter law under the rounded displacement. The convolution has
mass at least $R^{-o(1)}$ on $O_L(|X|)$ cells, hence
$\|\mu*\lambda\|_2\ge R^{-o(1)}\|\mu\|_2$. The estimates are uniform
over the occupied parents by the uniform fiber bounds.

Suppose $p-z<d(1-2\eta)$. Fix $\kappa>0$ with
$1-(p-z)/d>2\eta+4\kappa$. Choose the tolerance $\zeta$ in
Theorem~\ref{thm:inverse} so small that
$$
 1-\frac{p-z}{d(1-\zeta)}>2\eta+3\kappa,\quad \zeta<\xi\kappa/10 .
$$
Choose $L_0$ large compared with $\log K_0$ and
$(\log K_0)/(\xi\kappa)$, allowing also for the fixed geometric
constants in the grid comparison, and then take the resulting $L$.
For each $J$ at least $(2\eta+3\kappa-o(1))M/L$ steps have small
branching. A fraction at least $R^{-\zeta-o(1)}$ of the parameter
labels survive. In fact we pull the translated good set back through
the translation before measuring its mass. Rounding may identify
labels, so we take its entire preimage under the displacement map.
Regularization of the final parameter and the parent means that
the resulting conditional probability in $J$ differs from the
fraction of labels by at most $R^{o(1)}$. Their translated images are
$$
 y_J+\lambda_J\omega+O_d(R^{-1}),\quad
 |\lambda_J|=c_*|w_J|R
$$
for a fixed $c_*>0$. Write $b_J=\lfloor\log_2|\lambda_J|\rfloor$.
For a small branching step at depth $sL$, keep the levels $i$ satisfying
\begin{equation}\label{eq:slots}
\begin{aligned}
 i\log_2 K_0&\ge sL+b_J+C'_d,\\
 (i+1)\log_2 K_0&\le(s+1)L+b_J-C'_d,\quad m\le i<2m .
\end{aligned}
\end{equation}
Discard the last two steps to absorb the rounding error. For $C'_d$
large enough, labels in the same $i$-parent have images differing by
at most $2^{-sL}/4$. Those retained are in the same dyadic parent by
centering. Thus they lie within $C_d2^{-(s+1)L}/|\lambda_J|$ of
one hyperplane in parameter coordinates. At the last selected child
level of this step, finitely many parallel translates suffice to
meet all such cells. Indeed their projections onto a unit normal
have length at least the child side length. Use equally spaced
translates a quarter of this length apart and retain the most
populous choice in each inverse theorem parent. All larger ancestors
meet the same plane. This costs at most a factor $C''_d$ per
inverse theorem step. At successive steps make this choice among
the labels still retained. In a given parameter parent the centered
inverse theorem parent is unique, so no conflicting prescription
is made. A parent with no retained child may be assigned any plane.

The union $I_J$ of the levels in \eqref{eq:slots} has size at least
$(2\eta+2\kappa)m$ for $L_0$ sufficiently large, since
$b_J=\log_2R+o(m)$. There are $O_{K_0}(m)2^{M/L}$ choices for this union.
By averaging the mass of parents, retain one common $I$. The corresponding
plane assignments are compatible across $J$ since the selected levels
are in the second half of the tree. Increasing $L_0$ in advance gives
$$
 \Prob(\mathcal E_I)\ge R^{-\zeta-o(1)}(2C''_d)^{-M/L}
                   \ge R^{-\xi\kappa/2-o(1)}.
$$
This contradicts \eqref{eq:avoid} at $u=1$, which bounds this probability
by $R^{-2\xi\kappa+o(1)}$. This proves \eqref{eq:spreadthin}.

It remains to recover the normal coordinate. We show that $p-z\le d-1+z$.
A prescribed angular cell can be followed by hyperplanes meeting its
ancestors. Thus $H(\Omega_u)\ge\xi(1-\eta)u$.
Choose a differentiability point $s<1/2$ of positive derivative,
and fix $0<i<s$. Take $l\downarrow0$ with $i+l<s$ and $i+s+l<1$.
Use $D=K_0^N$, $R=D^l$. In an $s$-parent, two angular labels at
depth $i+s+l$ have a subpower proportion of common point cells and
can be chosen with
$$
 w=D^s(N(v_1)-N(v_0)),\quad |w|\ge R^{-o(1)},\quad
                         |w\cdot N(v_0)|\lesssim D^{-s}.
$$
Indeed averaging counts common points, while the ball bound at the
positive derivative excludes pairs closer than $D^{-s}R^{-\delta}$
at a power saving for each fixed small $\delta$.

Here $Z_1-Z_0=D^{-s}w\cdot U_0+O(D^{-2s})$, and the error is smaller
than the final grid width. In \eqref{eq:five} replace $2i$ by $i+s$.
The successive exponents are now
$$
   hi+zl,\quad z(s-l),\quad(h-z)l,\quad zl,\quad(h-z)s.
$$
The same counting of scalar pairs gives a fixed first and second
code and at least $R^{h-z-o(1)}$ third codes on which $w\cdot U_0$
has at most $R^{z+o(1)}$ cells at depth $i+l$.
Each $U_0$ cell has at most $R^{\beta+o(1)}$ point cells in this
parent. The normal coordinate has boundedly many values at this
precision. The two linear functionals have least singular value
at least $R^{-o(1)}$, and the remaining $d-1$ coordinates have at
most $O(R)$ cells each. Comparing counts gives $p-z\le d-1+z$.
Consequently $z\ge1-2d\eta$ and $h=p+\beta\ge d+1-4d\eta+b_0$.
\end{proof}

\begin{remark}\label{rem:mixture}
The entropy identity $H(Y_u)=hu$ alone cannot replace the two point
bounds in Lemma~\ref{lem:spread}. For example take $n=d+1$, a small
parameter cube with uniform grid law, and the velocity graph
$\Gamma(\omega)=(\omega,|\omega|^2/2)$. The parameter cube can be
taken to be the unit cube. Each hyperplane meets at most $C_d K_0^{d-1}$
children of a parent, so \eqref{eq:avoid} holds with $\eta=0$ and
$\xi=1/2$ for large $K_0$. Independently choose $Y$ to be the origin
with probability $1-\lambda$ and uniform on the space-time grid in
$[0,1)^{n+1}$ with probability $\lambda$, where $0<\lambda<1$.
Conditioning on the component costs at most one bit. On the uniform
component, at each fixed $T,\Omega$, $U$ is a translate of a uniform
$n$-dimensional grid up to bounded multiplicity. Hence
$$
 H(Y_u)=\lambda(n+1)u,\quad H(U\mid\Omega)=\lambda n,\quad
 H(T\mid U,\Omega)=\lambda.
$$
The conclusion with only the entropy identity would require
$\lambda(n+1)\ge n+\lambda$. The point probabilities at the origin
violate \eqref{eq:flat-point}. The point bounds in the application
will come from the conditional counting of record cells.
\end{remark}

\section{An entropy inequality for rays}\label{sec:rays}
\subsection{Coordinate changes}
Write
$$
 F_z(\theta)=\phi_\eta(z,\wh\theta),\quad
 V_z(\theta)=-(\partial_xF_z(\theta))^{-1}\partial_tF_z(\theta).
$$
The curve $F_z(\theta)=b_0$ has velocity $V_z(\theta)$.
At fixed $z$, use $\xi=\partial_x\phi$ as frequency coordinates and
write $\partial_t\phi=q(\xi)$. Then $V=-\nabla q(\xi)$, by differentiating
in frequency. The transverse rank of $q''$ is $d$, so the velocity
surface is immersed and has normal $\xi/|\xi|$ up to sign. The derivative
of the normal has rank $d$ as well. On small patches both the velocity
and the unit normal are bi-Lipschitz in the angular parameter.
More explicitly, at a fixed $(z,\eta)$, freeze the coefficients
of $\partial_t+V\cdot\nabla_x$ at that point. Twice differentiating
$\phi_t=q(\partial_x\phi)$ in $\eta$ gives
$$
 (\partial_t+V\cdot\nabla_x)\phi_{\eta\eta}
            =(D_\eta\xi)^\top q''(\xi)D_\eta\xi .
$$
The terms involving the second derivatives of $\xi$ cancel.
The invertible matrix $D_\eta\xi$ sends the radial vector to $\xi$,
so the restriction on the left to $\{\dot\eta_n=0\}$ is
nondegenerate with the required curvature counts, up to a common
change of sign.

We describe the class of phases used in scale comparisons. Start with
$$
 x\cdot\eta+t\eta_n Q(\theta)+\eta_n e(x,t,\theta),
 \quad \theta=\eta'/\eta_n ,
$$
where $Q$ is a nondegenerate quadratic form and $e$ is smooth, supported
in a fixed box, vanishes at $(x,t)=(0,0)$ and is sufficiently small in
a fixed number of low derivatives. Take uniform bounds for each higher
derivative. Include the changes
\begin{equation}\label{eq:change}
\begin{aligned}
 M\eta&=(u\eta'+\omega\eta_n,\eta_n),\quad
 \widetilde t=(t-t_*)/r,\quad 0<u,r\le1,\\
 \widetilde x&=(ru^2)^{-1}M^\top(F_z(\omega)-F_{z_*}(\omega)),\\
 \widetilde\phi(\widetilde z,\eta)
  &=(ru^2)^{-1}(\phi(z,M\eta)-\phi(z_*,M\eta)).
\end{aligned}
\end{equation}
Two changes compose to one, with parameters $r_1r_2,u_1u_2$ and center
$\omega_1+u_1\omega_2$, since the first subtracted phase cancels.
The quadratic model is unchanged. Taylor expansion at $\omega$ absorbs
the constant and linear angular terms in $\widetilde x\cdot\eta$.
The remaining terms contain $u^2$. Inverting the base change costs
$O(ru)$ for an $\widetilde x$ derivative and $O(r)$ for a
$\widetilde t$ derivative, with at least one factor $r$ for any positive
order. These bounds follow by differentiating the inverse of $F$ at
fixed time, which is a small perturbation of a translation. The angular
centers for which the perturbation occurs are bounded. Thus derivatives
involving a positive order in the new base variables are uniformly
bounded on the enlarged frequency chart and close in low orders to the
model. For each phase of the family, $x\mapsto F_{(x,t)}(\theta)$
at fixed $t,\theta$ differs from a translation by a function with
Lipschitz constant less than $1/2$, and hence is globally bi-Lipschitz.
This uniform assertion concerns the intercept map in the coordinates
of that phase. The change $x\mapsto\widetilde x$ itself includes
the factors $(ru)^{-1}$ and $(ru^2)^{-1}$.
The assertions on velocity and normal hold uniformly. Differences of
phases at base points a distance $R$ apart are $O(R)$ with all required
frequency derivatives.

To normalize \eqref{eq:operator}, make \eqref{eq:change} locally with
fixed small $u,r$ and restrict to a bounded box in the new variables.
Write $V_*=V_{z_*}(\omega)$. The definition of $\widetilde x$ gives
$$
 x-x_*=r\widetilde t V_*+O(ru+r^2).
$$
Indeed at $\widetilde x=0$ the inverse follows the central ray, and
an increment of order one in $\widetilde x$ moves $x$ by $O(ru)$.
Consequently the quadratic coefficient in the new slope variables is
$$
 \frac{\phi_{\eta'\eta'}(z,\wh\omega)-\phi_{\eta'\eta'}(z_*,\wh\omega)}r
 =\widetilde t\,
   (\partial_t+V_*\cdot\nabla_x)\phi_{\eta'\eta'}(z_*,\wh\omega)
    +O(u+r).
$$
The matrix multiplying $\widetilde t$ is nondegenerate by the
curvature identity above. The angular terms of order at least three
are $O(u)$ after rescaling. These error bounds hold
also after any fixed number of differentiations on these boxes.
Extend the remainder with a smooth cutoff on a larger box. This gives
the stated class. The frequency phase subtracted in this operation
will be included in the initial data in Section~\ref{sec:operator}.
In scale comparisons we use the family generated by these initial
extended charts and all the changes \eqref{eq:change}, with fixed
bounds on the initial charts. Repeated changes introduce no growing
sequence of derivative constants, by the composition identity. We
work on fixed bounded slope boxes with a margin. Subdivision, when
needed, is at the scale of the original change. In particular the
new phase vanishes at its base origin. Euler's identity gives
$$
 \wh\theta\cdot F_z(\theta)=\phi(z,\wh\theta),\quad
 (\partial_x F_z(\theta))^\top\wh\theta=\partial_x\phi(z,\wh\theta).
$$
The latter covector is normal to the velocity surface and its length
is bounded above and below on the charts.

\subsection{The extremal problem}\label{sec:extremum}
Let $\Lambda$ denote a label with parameters $(\Theta,b_\Lambda)$,
$X=(x,T)$ a space-time point and
$F_X(\Theta)=b_\Lambda+O(D^{-1+o(1)})$. All variables are bounded.
Assume a time tree of exponent $\alpha$ and, for fixed $\gamma>0$,
$0<\delta_0<1$, the bounds
\begin{equation}\label{eq:initial}
 \sup_{|I|=D^{-v}}\Prob(T\in I\mid\Lambda)
       \le D^{-\gamma v+o(1)}\quad(0<v\le\delta_0)
\end{equation}
uniformly in the labels at each fixed depth. Nonnegative reference masses
$w_\Lambda$ of total at most $D^{o(1)}$ satisfy
\begin{equation}\label{eq:contact}
 \sum_{\substack{|\Theta-\omega|\le u,\ |(b_\Lambda-b_0)'|\le u\\
        |\wh\omega\cdot(b_\Lambda-b_0)|\le u^2}} w_\Lambda
                  \le D^{o(1)}u^{n+1},\quad D^{-1}\le u\le1 .
\end{equation}
We call the testing regions contact boxes. Write $p_\Lambda$ for the
actual probabilities. In the notation of Section~\ref{sec:regular} let
$$
 P(v)=I(X_v;\Lambda),\quad A(v)=\alpha^{-1}H(T_v\mid\Lambda),
 \quad \rho(s)=H(\Theta_s\mid X),\quad
 R=\lim\sum_\Lambda p_\Lambda\log_D(p_\Lambda/w_\Lambda).
$$
Here the laws are finite at each scale and all limits are taken
along a common subsequence. A label of positive probability with
zero reference mass gives $R=+\infty$, in which case the assertion
below is immediate. It suffices to treat finite $R$.

\begin{proposition}\label{prop:rays}
For $n\ge3$ one has
\begin{equation}\label{eq:rays}
                          P(1)+R\ge k+A(1).
\end{equation}
\end{proposition}

We prove the proposition in the remainder of this section.
Given $\Lambda,T_v$, the number of choices of $X_v$ is $D^{o(1)}$.
We may move to the exact ray at the original time with this cost.
Fix the geometric bounds, the time interval and tree constant, and
$\gamma,\delta_0$ in \eqref{eq:initial}. Take point and intercept boxes
large enough to contain the rays with intercepts in the fixed small
box used below, for the entire time interval. Let $g$ be the supremum
of $k+A(1)-P(1)-R$ over the limiting tables with these bounds.
Since the reference mass is at most $D^{o(1)}$, the log-sum
inequality gives $R\ge0$, so $g$ is finite. If $g>0$, choose a
sequence attaining it by the diagonal procedure of
Section~\ref{sec:linear}. We first justify regularization.

Merge parameters on a $D^{-3}$ grid, adding masses of each kind.
Conditional time entropy increases, while mutual information and
relative entropy decrease by the chain rule and the log-sum inequality.
The contact and incidence tests lose only bounded enlargements. One can
also record time to this accuracy and recover the point up to the
permitted error. There are now only polynomially many atoms.
Use representatives on the original time support in all such
coarsenings. Later truncations and resamplings may retain the
actual point of the sampled atom. This preserves the time tree
constant at every depth.
In the selection of Section~\ref{sec:regular} retain the label marginal
among the fibers and use threshold $\tau D^{-\epsilon}/r$ with
$\epsilon\downarrow0$ slowly. Partition into the retained classes and
the discarded part. The entropy of this partition is $o(\log D)$.
Let $C$ denote this partition and let $g_D$ be the finite
objective expressed in base $D$. Then
$$
\begin{aligned}
 g_D&=k+\alpha^{-1}H_D(T\mid\Lambda)
        +H_D(\Lambda\mid X)+\E\log_D w_\Lambda,\\
 g_D-\sum_c\Prob(C=c)g_D(c)
    &=\alpha^{-1}I_D(T;C\mid\Lambda)+I_D(\Lambda;C\mid X)
       \le(1+\alpha^{-1})H_D(C)=o(1).
\end{aligned}
$$
Here $g_D(c)$ uses the conditional law on the class and the
unchanged reference masses. In particular the expectation of the
logarithm cancels even for very small weights. The objective on
discarded pieces is bounded above uniformly, so a retained class of
mass $D^{-o(1)}$ attains the same supremum in the limit. Each surviving
label keeps at least a $D^{-o(1)}$ fraction of its mass, preserving
\eqref{eq:initial}. Diagonal selection includes all the rational
observations below before any local limits are taken.

Define
$$
 S(v)=gv-kv-A(v)+P(v)+R,\quad D_0(w)=w-A(1)+A(1-w).
$$
We have
\begin{equation}\label{eq:compare}
 S(1)=0,\quad S(v)\ge0,\quad \rho(w)\ge(j+g)w+D_0(w).
\end{equation}
For the second inequality retain all weights and truncate to inverse
mesh $D^v$. The new initial condition uses only the old depths $v s$
for $s\le\delta_0$. The comparison with $g$ proves the inequality.
For the third, group labels in contact boxes of width $u=D^{-w}$,
$0<w<1$. First record the angular $u$-cell with center $\omega$,
then the $u$-cell of $b_\Lambda'$ and the $u^2$-cell of
$\wh\omega\cdot b_\Lambda$. Let $C$ be the resulting group index. Use
\eqref{eq:change} with $r=1$ and base point on a representative ray
at reference time zero, so there is no translation of the time
grid. We may use the global normalized chart at that time.
The new intercept is
$u^{-2}M^\top(b_\Lambda-F_{z_*}(\Theta))$. Its boundedness follows from
$\wh\theta^\top\partial_\theta F_z(\theta)=0$, giving a quadratic
remainder in the short coordinate. To see how contact boxes
transform, consider two labels in a new box of width $u'$ with
new slope center $\omega'$. Write $\vartheta_c=\omega+u\omega'$
and use $\Delta$ for the difference between the labels. Then
$$
 \wh{\vartheta_c}\cdot(\Delta b-\Delta F_{z_*})
       =u^2\wh{\omega'}\cdot\Delta\widetilde b,\quad
 |\wh{\vartheta_c}\cdot\Delta F_{z_*}|\lesssim (uu')^2 .
$$
The second estimate follows by expanding the two values of
$F_{z_*}$ at $\vartheta_c$. Also $|(\Delta b)'|\lesssim uu'$.
Thus the inverse image lies in a bounded enlargement of an old
contact box of width $uu'$. Subdivide each group into a bounded number of smaller
boxes if necessary, keeping the scale $u$ in the change, so that the
angular domain has a fixed margin and intercepts at the reference
time are in a fixed small box. The velocity bound then gives a common
working box throughout the time interval.

Read the new point $X'$ on the exact ray at inverse mesh $Du$ and
use weights $u^{-n-1}w_\Lambda$. In old units, with
$P'=I(X';\Lambda\mid C)$ and $R'$ the average within-group relative
entropy, extremality gives
$$
 k(1-w)+A(1-w)-P'-R'\le g(1-w),\quad
 R'=R+H(C)-(n+1)w .
$$
A fixed excess in the average would give a sequence of offending groups.
Indeed the bounds on incidence, the scaled contact tests and
\eqref{eq:initial} are uniform over the groups. For the last of
these, conditioning on $C$ imposes no further restriction once
$\Lambda$ is fixed, and a depth $v$ in the new problem corresponds
to depth $(1-w)v$ in the original time tree. An offending sequence
would have bounded normalized relative entropy, so a subsequence
would give a competitor for $g$.
Given $X,\Theta_w$, only the short coordinate of the group may require
extra information, at most $(2w-1)_+$ units. Given $X,C$, the new
transverse cells have subpower multiplicity and the short cells cost
at most $\min(w,1-w)$ by the change and the bounded working box.
Indeed, for fixed $X$ and angular cell,
$\wh\omega\cdot F_X(\Theta)$ varies by $O(u^2)$ as $\Theta$ varies
in the cell, plus $O(D^{-1+o(1)})$ for the point and incidence errors.
In the new coordinates the old spatial uncertainty is at most
$O(D^{-1+o(1)}/u)$ transversely and $O(D^{-1+o(1)}/u^2)$ in the
short direction, to be compared with mesh $(Du)^{-1}$.
Finally $H(X'\mid X,\Lambda)=0$ in the limit since the time is known
to finer accuracy than the new mesh. The chain rule yields
$$
 P(1)-P'=H(C)-H(C\mid X)-H(X'\mid X,C)+I(X;\Lambda\mid X',C).
$$
Since $(2w-1)_++\min(w,1-w)=w$, we obtain
$$
\begin{aligned}
 nw-\rho(w)&\le P(1)+R-P'-R'\\
            &\le(k-g)w+A(1)-A(1-w).
\end{aligned}
$$
Using $n-k=j+1$ proves the last inequality in \eqref{eq:compare}.
All the depth functions here are
Lipschitz by prefix counting. Write $a=A'$ and $r=\rho'$ almost
everywhere. The time tree gives $0\le a\le1$.

\subsection{Resampling after truncation}
For $0<i<1$, $0\le s\le1-i$, set $t=i+s$. With $\theta_s$ the
representative of $\Theta_s$, write
$$
 C_{i,s}=(X_i,\Theta_s,F_X(\theta_s)_t),\quad
 J(i,s)=I(X_t;C_{i,s}\mid X_i),\quad L_s(v)=I(X_v;\Theta_s).
$$
Here $F_X(\theta_s)_t$ means the depth $t$ cell of the displayed
vector. Given $X_i,\Lambda$ one can recover $C_{i,s}$ to subpower
multiplicity. Indeed the change of angle may be subtracted at the
center of $X_i$ with an error $O(D^{-i-s})$ in addition to the incidence
error. In particular
\begin{equation}\label{eq:rows}
 J(i,0)=0,\quad 0\le J(i,s)\le P(t)-P(i).
\end{equation}
The same mixed difference estimate compares two angular depths by
recovering the coarser displacement from the finer one at fixed $X_i$.
Thus both $H(C_{i,s})$ and
$$
 J(i,s)=L_s(t)-L_s(i)+H(F_X(\theta_s)_t\mid X_i,\Theta_s)
$$
are Lipschitz in $s$ by counting the extra cells, and in $i$ by nesting.

For $i>\delta_0$ we have the stronger bound
\begin{equation}\label{eq:remix}
 0\le L:=P(t)-P(i)-J(i,s)\le\frac{\alpha}{1+\alpha} S(t).
\end{equation}
Condition on $C=C_{i,s}$ and sample a label and a point independently
from their original conditional laws. Retain the point to depth $t$.
If $X^{(1)}$ is a witness for the chosen label and $X^{(2)}$ is the
new point, the incidence error is bounded by
$$
 D^{-1+o(1)}+O(D^{-t})+
 O(|X^{(2)}-X^{(1)}|\,|\Theta^{(1)}-\theta_s|)=D^{-t+o(1)}.
$$
This operation preserves the joint law of $X_i,\Lambda$, hence all
the required initial bounds at the new depths $tv\le\delta_0<i$.
It also preserves the law of $C,X_t$ and the label marginal.
Conditional independence and the chain rule give, in old units,
$$
 P_{\rm new}\le P(i)+I_{\rm new}(X_t;C\mid X_i)=P(i)+J(i,s).
$$
Since $H(X_t)$ is unchanged and conditional point entropy equals
conditional time entropy in both laws, the new value of $A$ is at
least $A(t)+L/\alpha$. Applying extremality at $D^t$ gives
$gt\ge kt+A(t)-P(t)-R+(1+1/\alpha)L$, proving \eqref{eq:remix}.
Here is a finite version of the comparison. Write $Y=X_t$, $B=X_i$,
$T_*=T_t$, with unnormalized entropies, and let $Q$ be the new law
and $P_0$ the old one. Thus $B$ is a function both of $Y$ and of $C$,
and $T_*$ is a function of $Y$. For every parent $b$,
$$
 Q(\lambda,b)=\sum_{c:\,B(c)=b}P_0(c)P_0(\lambda\mid c)
                  =P_0(\lambda,b).
$$
For any coarse time event determined by $B$ the same equality follows
by summing in $b$. Let
$\mathcal L=\II_{P_0}(Y;\Lambda\mid B)-\II_{P_0}(Y;C\mid B)$.
The preceding data processing step gives
$\II_{P_0}(Y;\Lambda)-\II_Q(Y;\Lambda)\ge\mathcal L$ exactly.
As $Y$ has the same marginal,
$$
\begin{aligned}
 \HH_Q(T_*\mid\Lambda)-\HH_{P_0}(T_*\mid\Lambda)
 &=\II_{P_0}(Y;\Lambda)-\II_Q(Y;\Lambda)\\
 &\quad+\HH_{P_0}(Y\mid T_*,\Lambda)-\HH_Q(Y\mid T_*,\Lambda)\\
 &\ge\mathcal L-\log_2 N ,
\end{aligned}
$$
where $N$ bounds the number of possible new spatial cells at fixed
label and time cell. The incidence calculation and the inverse bound
give $N=D^{o(1)}$. Also $\mathcal L\ge-\HH_{P_0}(C\mid B,\Lambda)$,
so any negative part disappears after normalization. This gives
the comparison with no exact recovery assumption on the spatial
codes. These operations are on finite distributions first, for rational
depths. The inequalities extend by continuity.

\subsection{A scalar projection on short intervals}
For $0<u<v\le1$, $v-u\le s\le1$, we have
\begin{equation}\label{eq:scalar-ray}
 H(\phi(X,\wh{\theta_s})_v\mid X_u,\Theta_s)
              \ge A(v)-A(u)-L_s(v)+L_s(u).
\end{equation}
To compare different $s$ in this range, subtract the change of angle
at the center of $X_u$ and use $D^{-u-s}\le D^{-v}$. Adding finer
angular digits costs at most $d$ times the added depth. When varying
$u,v$ first use the larger of the angular depths. This proves continuity
on the indicated region, so it suffices to work at rational depths.

Divide $[u,v]$ into $2^m$ steps of length $l<\min(u,s)$ with left
endpoints $y$. In each parent $X_y$ subtract the phase at its center
and linearize, replacing the angle in the linear part by $\theta_l$.
The error is $O(D^{-2y}+D^{-y-l})=O(D^{-y-l})$.
After magnification by $D^y$, the linear displacement is the spatial
increment minus the time increment times the central velocity, up to
the known invertible factor $\partial_x F$. Denote the displacement
cell at mesh $D^{-l}$ by $U_{y,l}$. The scalar cell $Z_{y,l}$ is the
normal projection up to a known factor bounded above and away from
zero, by the formula for $V$. Expand the scalar entropy by its chain
rule and add $X_y$ at each step as a condition. The previous scalar
prefix is then known to bounded multiplicity. Releasing $\Theta_s$
down to $\Theta_l$ costs at most $I(X_{y+l};\Theta_s\mid X_y)$
since the linearized scalar is determined by $X_{y+l},X_y,\Theta_l$
to bounded multiplicity. These costs telescope to $L_s(v)-L_s(u)$.

It remains to bound the sum of $H(Z_{y,l}\mid X_y,\Theta_l)$ from
below in the limit. We have
$$
 \sum_y I(X_{y+l};\Theta_l\mid X_y)\le dl,\quad
 H(T_{y+l}\mid X_y,\Theta_l,U_{y,l})\ge\alpha(A(y+l)-A(y)).
$$
The latter follows by conditioning further on $\Lambda$ and using
incidence to recover $U_{y,l}$ from $X_y,\Lambda$ to subpower multiplicity.
For the former, extend each summand divided by $l$ as a constant on
its step. Its integral summed over the steps is at most $dl$, summable
in $m$. Consequently at almost every point the limiting mutual
information in units $l\log D$ is zero. Differentiation of $H(X_v)$
gives a linear point entropy at every internal prefix in the limit
of the magnified parents. Conditional on $X_y$, the velocity prefixes
have entropy at least $(j+g)$ times their depth in these units,
by conditioning further on $X$ and using \eqref{eq:compare}.
To check \eqref{eq:flat-point}, the conditional support exponent
of $X_{y+ul}$ in $X_y$ is $H(X_{y+ul})-H(X_y)$, and its largest
conditional mass has the opposite exponent. At a differentiation
point both bounds give the required rate after division by $l$.
The upper bound on an angle cell in $X_y$ follows by averaging
the upper bound conditional on $X$ from the regularized joint
table of $X$ and the angle prefix. The velocity change has bounded
grid multiplicity. Since $j=\lfloor(n-1)/2\rfloor$,
Lemma~\ref{lem:linear}(ii) applies.
It gives a lower limit for $H(Z_{y,l}\mid X_y,\Theta_l)/l$ of at
least the derivative of $A$ at the point. Here one takes a subsequence
realizing the lower limit, using regularization of the joint cells
to pass from conditional entropies to each nonempty parent.
Fatou's lemma gives the desired lower bound $A(v)-A(u)$ for the sum.
This proves \eqref{eq:scalar-ray}.

\subsection{Differentiation in the angle}
We show that for almost every interior pair $(i,s)$ with $a(i)>0$,
\begin{equation}\label{eq:angular}
 \partial_s J(i,s)\ge a(i+s)+\mathcal D(r(s),a(i)),\quad
 \mathcal D(c,b_0)=\max\{c,k\one_{\{c+b_0>k\}}\}.
\end{equation}
Take $0<l<\min(i,s,1-i-s)$ and denote
$$
 C_0=C_{i,s},\quad C_1=C_{i,s+l},\quad E_0=\Theta_s,\quad
 E_1=\Theta_{s+l},\quad O=(X_{i+l},F_X(\theta_s)_{t+l}).
$$
The chain rule gives
\begin{equation}\label{eq:increment}
 J(i,s+l)-J(i,s)\ge H(C_1\mid C_0,E_1)+L_s(t+l)-L_s(t).
\end{equation}
Indeed $C_1$ determines $C_0$ to bounded multiplicity by subtracting
the angle change at the center of $X_i$. Also $X_{t+l},E_1$
determine $C_1$ up to bounded multiplicity. Insert $C_0$ into the
first term in $I(X_{t+l};C_1)-I(X_t;C_0)$. The error to subtract
on the right of \eqref{eq:increment} in bits is at most
$$
             \HH(C_0\mid C_1)+\HH(C_1\mid X_{t+l},E_1).
$$
Indeed the first term pays for adjoining $C_0$ to $C_1$.
Since $E_0$ is a function of $C_0$ and $X_t$ is a prefix of $X_{t+l}$,
the difference involving $C_0$ already dominates the corresponding
increment for $E_0$ by data processing. Finally $E_1$ is a function
of $C_1$, so
$\II(X_{t+l};C_1\mid C_0)\ge
\HH(C_1\mid C_0,E_1)-\HH(C_1\mid X_{t+l},E_1)$.
Thus no division by the small length $l$ is made until these recovery
costs have been estimated.

For fixed $s$, the function $H(E_1\mid C_{i,s})$ is nonincreasing
in $i$ and takes values in $[0,dl]$. Its drop from $i$ to $i+l$ is
$I(O;E_1\mid C_0)$. Thus on any interior interval of admissible $i$,
$$
 \int I(O;E_1\mid C_0)\,\frac{di}{l}\le dl.
$$
The joint entropies here are continuous by the mixed difference
estimate used for \eqref{eq:rows}. Summing over dyadic $l$ and using
Fubini gives $I(O;E_1\mid C_0)=o(l)$ almost everywhere. We choose
such a pair at which the partial derivatives of $J,H(C_{i,s})$,
$L_s$ and the indicated one-variable derivatives exist.
In this argument $i$ is integrated only after passage to the
limiting entropy functions. For fixed $s,l$ the two nested
observations are $C_{i,s}$ and $C_{i+l,s}$, and the latter is
equivalent to $(C_{i,s},O)$ up to bounded multiplicity. The integral
estimate follows by cancellation of the overlapping translates of
the nonincreasing function, leaving intervals of length $l$ at the
two ends.

In a cell $C_0$ with parent representative $z_i$ and displacement representative
$F_C$, define
$$
 R_0=D^t(F_X(\theta_s)-F_C),\quad Z=\wh{\theta_s}\cdot R_0,\quad
 \tau=D^i(T-T(z_i)),\quad Q_0=D^s(\Theta-\theta_s).
$$
For the time prefix tree take $z_i$ to be the spatial center
at the left endpoint of the time parent. In the displayed definitions
use the exact inverse dyadic sides at the floored binary depths of
$i,s$, and their product for $D^t$. This changes at most a bounded
number of bits and preserves the descendant grid exactly.
In units $l\log D$ write $H_*,I_*$ for a further limit. The cells of
$Y=(R_0',Z,\tau)$ and $O$ are equivalent at every internal prefix,
using the old fixed-time inverse and $D^{-t-vl}\le D^{-i-vl}$.
Consequently
$$
 H_*(Y_v)=h_*v,\quad I_*(Y;Q_0)=0,\quad H_*((Q_0)_v)\ge r(s)v.
$$
The first identity uses differentiation of $H(C_{i,s})$ in $i$.
For the last inequality condition further on $X$ and use that
$X,\Theta_s$ determine $C_0$ up to bounded multiplicity. For
$0\le v<v'\le1$, $X_{t+vl},\Theta_s$ determine $C_0,Y_v$ with
the same convention. By \eqref{eq:scalar-ray} on $[t+vl,t+v'l]$,
since $F_X(\theta_s)\cdot\wh{\theta_s}=\phi(X,\wh{\theta_s})$,
$$
 H_*(Z_{v'}\mid Y_v)\ge (a(t)-L_s'(t))_+(v'-v).
$$

To compute $C_1$, subtract the change at $z_i$ using the exact child
representative before approximating the angular increment. The
constraint on $F_X(\theta_s)$ gives
$$
 D^i(X-z_i)=c_C+(V,1)\tau+O(D^{-i}+D^{-s})
$$
with known bounded $c_C$, and $V$ evaluated at the chosen
representative. In fact solve the first-order expansion of $F$ for
the spatial increment, using $F_X(\theta_s)=F_C+O(D^{-t})$.
The error after multiplication by $D^i$ is
$O(D^{-i})+O(D^{-s})$.
Taylor expansion of the remaining mixed difference, multiplied by
$D^t$, gives a known linear function of $Q_0$ plus
$\tau\mathcal M Q_0$ up to $O(D^{-i}+D^{-s}+D^{-l})$, where
$$
 \mathcal M=(\partial_t+V\cdot\nabla_x)\partial_\theta F
               =-\partial_x F\,\partial_\theta V .
$$
Its columns are orthogonal to $\wh{\theta_s}$ by homogeneity.
The product on the right has rank $d$ with a uniform lower singular
value bound. On $\wh{\theta_s}^{\perp}$ the projection to the first
$d$ coordinates has bounded inverse $v'\mapsto(v',-\theta_s\cdot v')$.
The matrix $\mathcal M'$ consisting of these rows is therefore invertible
with bounded inverse.
Thus given $C_0,E_1$, the new displacement cell is equivalent to
$$
 U=(R_0'+\tau\mathcal M' Q_0,Z).
$$
In particular $H(C_1\mid C_0,E_1)/l$ tends along the selected sequence
to $H_*(U\mid Q_0)$, and $H_*(\tau\mid U,Q_0)\ge\alpha a(i)$.
For the latter, condition further on $\Lambda,X_i$, which determine
$C_0,C_1$ up to subpower multiplicity and leave
$\alpha(A(i+l)-A(i))$ units of time entropy in the step.

For these local limits approximate $i,s$ to $o(l)$ by rational depths
at each $l$, using the Lipschitz comparisons before passing to parents.
Include the corresponding rational internal prefixes in the joint
tables. First choose $D$ so large that their errors are $o(l)$ in
the old units, then let $l$ decrease. The coefficients of the linear
maps may vary with the parent but their bounds are uniform.
In detail, the support and maximum mass bounds for $Y_v$ follow
from those of the nested code $C_{i+vl,s}$ given $C_0$. For the
joint bound with $Z_{v'}$, include
$(C_{i+vl,s},\phi(X,\wh{\theta_s})_{t+v'l},C_0)$ in the same table.
Its conditional exponent given $C_0$ is at least
$l[h_*v+(a(t)-L_s'(t))_+(v'-v)]+o(l)$ by the preceding calculation.
The uniform mass estimate follows by taking the ratio of joint and
parent masses. The same calculation for $(C_0,\Theta_{s+vl})$
gives the angle bound after the linear change $\mathcal M'$.
These are precisely the cell bounds in Lemma~\ref{lem:linear}(i).
Lemma~\ref{lem:linear}(i) with velocity $(-\mathcal M' Q_0,0)$ now
gives $H_*(U\mid Q_0)\ge(a(t)-L_s'(t))_++\mathcal D(r(s),a(i))$.
This and \eqref{eq:increment} prove \eqref{eq:angular}.

\subsection{Intervals without time branching}
For almost every $i$ with $a(i)>0$, integrate \eqref{eq:angular}
over the full row, using continuity at the endpoints. With $w=1-i$,
\begin{equation}\label{eq:whole}
 \rho(w)\le P(1)-P(i)-A(1)+A(i)=(k-g)w-S(i).
\end{equation}
Such rows exist by \eqref{eq:initial}. If $j=k$, this contradicts
\eqref{eq:compare}. If $j=k-1$, we get $D_0(w)\le(1-2g)w$.
It follows that $\int_i^1 a\ge2g(1-i)$. Taking $i$ up to the essential
supremum of the positive set of $a$ shows that this supremum is one.

Choose any such good row $i>\delta_0$, and let $s_0=1-i$.
Integrate over $[s_0-w,s_0]$ for any $0<w\le s_0$. Use
\eqref{eq:rows} at the upper endpoint and \eqref{eq:remix} at the lower
endpoint. This yields
\begin{equation}\label{eq:tail}
\begin{aligned}
 \int_{s_0-w}^{s_0}\mathcal D(r(s),a(i))\dd s
 &\le P(1)-P(1-w)-A(1)+A(1-w)+\frac{\alpha S(1-w)}{1+\alpha}\\
 &=(k-g)w-\frac{S(1-w)}{1+\alpha}.
\end{aligned}
\end{equation}
At every left Lebesgue point $s_0$ of $r$ of this kind,
$r(s_0)+a(i)\le k$. Otherwise the strict integer improvement applies
on a proportion tending to one, contradicting \eqref{eq:tail}.

Fix one such endpoint $W$ and let $E$ be the closure in $[0,W]$ of
all such endpoints there. By continuity, $\rho(s_0)-\rho(v)\le
(k-g)(s_0-v)$ for $s_0\in E$, $v<s_0$. Hence $r\le k-g$ almost
everywhere on $E$. Where $a(1-s)>0$ we have the stronger bound
$r(s)\le k-a(1-s)$ almost everywhere. On each component of the
complement, $a(1-s)=0$ almost everywhere and we use the integral
bound with its right endpoint in $E$. Adding the countably many
components gives
$$
 \rho(W)\le kW-\int_0^W a(1-s)\dd s=(k-1)W+D_0(W),
$$
contrary to \eqref{eq:compare}. This proves Proposition~\ref{prop:rays}.

\section{Decoupling on a tree of times}\label{sec:dec}
\subsection{Transport of square mass}\label{sec:mass}
For frequency data $g$ write
$$
 \mathcal U_hg(z)=(2\pi h)^{-n/2}\int e^{i\phi(z,\eta)/h}g(\eta)\dd\eta .
$$
We record a position estimate used for several different data sets.
For a multiplier $m$ satisfying
$\|(h\partial_\eta)^\gamma m\|_\infty\le C_\gamma(AR)^{|\gamma|}$,
$A\ge1$, the operator between cubes indexed by $i,j$ of side $R$
has $L^2$ norm bounded by
\begin{equation}\label{eq:moment}
                  C_N(1+|i-j|/A)^{-N}.
\end{equation}
Indeed each output moment of order $N$ about the input center is
bounded by $C_N(AR)^N$ times the input norm, by Leibniz' rule and
Plancherel. Use the coordinate of largest separation and the zeroth
moment for neighbors. The proof allows Hilbert space valued symbols.
In frequency coordinates $((\eta'-\omega\eta_n)/u,\eta_n)$ with
derivative scale $ARu^2$ the position widths are $Ru,Ru^2$, the
latter measured by pairing with $\wh\omega$. Linear phases must first
be accounted for by translation.

Let $L=1/h$ and $g$ be supported in an angular cell of width
$O(L^{-\ell})$ about $\omega$. For nested space-time cells $Z_v$ of
sides $R=L^{-v}$ with representatives $z_v$, define
$$
 \mathcal E(z,R;g)=\int (1+|y|/R)^{-N_0}
 |\cF_h^{-1}(e^{i\phi(z,\cdot)/h}g)(y)|^2\dd y,\quad N_0>4n+10 .
$$
For $0<l\le\ell$, $v+l\le1-4\ell$, write $R'=RL^{-l}$ and
$U_v=[F_{z_{v+l}}(\omega)-F_{z_v}(\omega)]_{R'}$. Then in any parent
\begin{equation}\label{eq:mass}
 \sum_{U_v}\max_{Z_{v+l}\ {\rm over}\ U_v}
 \mathcal E(z_{v+l},R';g)\lesssim\mathcal E(z_v,R;g).
\end{equation}
After removal of the linear translation the phase difference has
first derivatives $O(RL^{-\ell})$ and higher derivatives $O_\gamma(R)$.
Since $RL^{-\ell}\le R'$, $hR\le(R')^2$ and $hL^\ell\le R'$,
the residual multiplier with a slightly larger window satisfies
\eqref{eq:moment} at $R'$ with $A=O(1)$. Summing the rapidly decreasing
matrix entries by Cauchy--Schwarz bounds each child mass by the parent
data with a weight of radius $R'$ centered at the positive displacement.
Indeed $e^{i b\cdot\eta/h}$ evaluates the old function at $y+b$.
These weights, one per displacement cell, sum to $O(1)$ within
$O(R)$ of the origin and to $O((R/R')^n(1+|y|/R')^{-N_0})$
farther away. This proves \eqref{eq:mass}, including independent
choices of the child times.

For each conditioning value of positive probability, take nonzero
data $g$ fixed by that value. Both weighted energies are then
positive by Plancherel. In units $\log L$ the log-sum inequality gives
\begin{equation}\label{eq:logmass}
 H_L(U_v\mid Z_v,\omega)\le
 \E\log_L\frac{\mathcal E(z_v,R;g)}{\mathcal E(z_{v+l},R';g)}
 +O(1/\log L).
\end{equation}
Data may depend on an ancestor determined by the conditioning.
A witness with $|\mathcal U_hg|^2\ge L^\gamma$ within $O(R)$ of $z_v$
implies $\mathcal E(z_v,R;g)\gtrsim L^{\gamma-n}$. Compare the base
points by \eqref{eq:moment} on the full annulus at scale $R$ and use
the reproducing kernel of a smooth annular cutoff at the witness.
For $v\ge l$ Taylor expansion identifies $U_v$ up to bounded multiplicity
with the mesh $L^{-l}$ projection of the rescaled child increment along
$(V_{z_v}(\omega),1)$, since $R^2\le R'$. At the first step keep the
exact displacement. Given the parent, angle, displacement and child
time cell, the child space cell has bounded multiplicity.

We spell out a limiting consequence. Let $\omega$ denote the full
angular leaf, possibly with additional marks, and $\Omega_l$ its first
$l$ units of angular depth. In a frequency argument $\omega$ denotes
just the center of the leaf. Define the scalar cell by
$$
 S_v=[\phi(z_{v+l},\wh\omega)-\phi(z_v,\wh\omega)]_{R'}
     =[\wh\omega\cdot(F_{z_{v+l}}(\omega)-F_{z_v}(\omega))]_{R'} .
$$
For $v\ge l$, write $A=\partial_x F_{z_v}(\omega)$ and
$(\Delta x,\Delta t)=z_{v+l}-z_v$. The displacement is
$A(\Delta x-V\Delta t)+O(R^2)$, so the scalar is the cell of
$\partial_x\phi(z_v,\wh\omega)\cdot(\Delta x-V\Delta t)$ up to
bounded multiplicity. This is the normal projection in physical
coordinates times a known factor bounded above and away from zero.
Replacing the angle by the center of $\Omega_l$ in either difference
costs $O(RL^{-l})=O(R')$. For equal steps,
\begin{equation}\label{eq:release}
\begin{aligned}
 \sum_v\{H(S_v\mid Z_v,\Omega_l)-H(S_v\mid Z_v,\omega)\}
    &\le\sum_v I(Z_{v+l};\omega\mid Z_v)\le H(\omega),\\
 \sum_v I(Z_{v+l};\Omega_l\mid Z_v)&\le dl .
\end{aligned}
\end{equation}
The first line holds also for $U_v$. For the following assertion
assume that the original record determines the spatial and temporal
prefixes, that the times lie on a tree of exponent $\alpha$ with
fixed constant, and that the records and the joint observations
specified below have been regularized. Suppose every angular prefix
of depth $w\le\ell$ has probability at most $L^{-cw+o(1)}$ given
each original record, where $c>\lfloor d/2\rfloor$.
For $b_v l=H(T_{v+l}\mid Z_v,\omega,U_v)$,
\begin{equation}\label{eq:scalar-mass}
 \liminf_{l\to0}\sum_v\{H(S_v\mid Z_v,\Omega_l)-lb_v/\alpha\}\ge0 .
\end{equation}
Take a sequence of equal-step partitions realizing the lower
limit, and pass to a subsequence with $\sum_j l_j<\infty$. On each
step let $I_j=I(Z_{v+l_j};\Omega_{l_j}\mid Z_v)/l_j$. By the second
line of \eqref{eq:release}, $\sum_j\int I_j\le d\sum_j l_j<\infty$.
Tonelli gives $I_j\to0$ almost everywhere. A first step with $v<l_j$
costs $O(l_j)$ in the sum and can be omitted. At differentiation points of
$H(Z_v)$ the point entropy is linear in the magnified parent. The
angular bound survives in every retained parent by the fiber deletion
rule of Section~\ref{sec:regular}, including the original record and
its prefixes. Releasing the fine leaf increases conditional time entropy
up to the cell errors. Lemma~\ref{lem:linear}(ii) therefore bounds the
scalar entropy rate below by the limit of $b_v/\alpha$ along every
convergent local subsequence. The difference of the two step
functions is bounded below by $-1$ since $b_v\le\alpha$. Apply
Fatou after adding one. No pointwise limit of $b_v$ is needed.

For clarity we give the cell estimates used in this application and
in the other step limits below. Include the parent and its internal
prefixes and their joint tables with the chosen angular codes before
conditioning. For fixed $v,l$ and rational $0\le u\le1$, let
$h_0(v)=H(Z_v)$ and $\delta_u=h_0(v+ul)-h_0(v)$. In every surviving
parent $P$ the support size and largest atom of $Z_{v+ul}$ satisfy
$$
 \#\supp(Z_{v+ul}\mid P)\le L^{\delta_u+o(1)},\quad
 \sup_C\Prob(Z_{v+ul}=C\mid P)\le L^{-\delta_u+o(1)}.
$$
Use the lower corner for the grid origin, moving any constant offset
into the projection. For a fixed differentiation point $v_0$ in this
step, $\delta_u=h_0'(v_0)ul+o(l)$ as the partition is refined.
Thus with local base $L^l$ both point inequalities in
\eqref{eq:flat-point} hold. To check the angular bound, let $E$ be
any event in the angular digits with original conditional probability
at most $b$ at every record. A retained parent whose mass before
renormalization is at least $L^{-o(1)}$ times its original mass has
conditional probability of $E$ at most $L^{o(1)}b$. The deletion rule
ensures this in every surviving parent when the parent codes were
listed. This works for all events with the stated bound simultaneously.
The bi-Lipschitz parametrization changes a ball test by a bounded
number of cells. For hyperplane events keep the parameter grid itself.
Finally the joint tables involving the time, leaf and displacement
make the lower bound on conditional time entropy uniform in these
parents. All errors are made $o(l)$ in global units before taking
the local limit.

More precisely, fix a surviving parent $P$ in a step starting
at $v\ge l$. Let $Y=(y,T)$ denote the magnified child increment
and $V$ the velocity at the representative of $\Omega_l$. At the
local mesh $R'/R$, let $U$ be the cell of $y-TV$. Conditional on
$P,\omega,U_v$ the pair $(V,U)$ has bounded multiplicity, by the
Taylor estimate and invertibility of $\partial_xF$. In bits this gives
$$
 \HH(T\mid U,V,P)\ge
 \HH(T_{v+l}\mid\omega,U_v,P)-O(1).
$$
Here the child time code and the magnified time code determine each
other up to a bounded number of choices. In each such $P$ the
quantities $\II(Z_{v+l};\Omega_l\mid P)$ and
$\HH(T_{v+l}\mid\omega,U_v,P)$ differ from their averages over
parents by $o(l\log L)$ bits along the diagonal sequence. To see
this, write each as a difference of joint entropies and use the
uniform fiber estimates for all marginals of
$(Z_v,Z_{v+l},\Omega_l)$ and $(Z_v,\omega,U_v,T_{v+l})$.

\subsection{The quadratic cone}
For this subsection and the next three let $n=d+1$ and
$$
 Q(\eta)=|\eta'|^2/(2\eta_n),\quad
 U_h(t)f=\cF_h^{-1}(e^{itQ/h}\cF_h f),\quad
 p=2+4\alpha/d,\quad q=p/2,\quad a=q-1.
$$
Take $D=4^N$, $h=D^{-1}$. The slope cube of side one is divided into
caps of side $\sqrt h$. Let $\cT$ consist of one arbitrary time from
each occupied interval of length $h$ in a time tree in $[0,1)$.
Fix an upper bound $C_{\rm tr}$ for the descendant counting constant
at all pairs of levels. All suprema over trees in this proof use
that same bound, independently of $N$.

\begin{proposition}\label{prop:cone}
For Schwartz data $f_\theta$ supported in semiclassical frequency in
fixed enlargements of their caps, $1/2\le\eta_n\le2$, one has
\begin{equation}\label{eq:cone}
 \sum_{t\in\cT}\left\|\sum_\theta U_h(t)f_\theta\right\|_p^p
 \epsloss D^{\alpha+\ve}\left(\sum_\theta\|f_\theta\|_p^2\right)^q.
\end{equation}
The constant may depend on $C_{\rm tr}$. The corresponding inequality
holds at every exponent between $2$ and $p$.
\end{proposition}

At $2$ use bounded overlap and the time count. Interpolation uses smooth
projections equal to one on the input caps. They have uniformly integrable
kernels after the linear window change. Fixed enlargements can be divided
into boundedly many translates with these projections. Bounded slope
translations are shears. To restore a radial interval it is enough to
subdivide it a bounded number of times and use
$(\eta',\eta_n)=(\sqrt{\gamma}\xi',\gamma\xi_n)$ for a bounded
positive $\gamma$ with bounded inverse. This leaves $Q$ and $h$
unchanged. Its spatial Jacobian is common to both sides. The slope
width changes by a bounded factor, handled by the projections above.
This also permits fixed radial margins in intermediate projections.
In all these comparisons a cutoff on a smooth enlarged cap has a
uniformly integrable kernel. One works on a bounded slope region,
which can be translated into finitely many unit charts.

Write $S_d(D)$ for the best constant in \eqref{eq:cone} without the
factor $D^{\alpha+\ve}$, and $P=\limsup\log_D S_d(D)$. This is finite
by the triangle inequality, since on each final cap removal of the
linear motion leaves a multiplier with bounded scaled derivatives
for unit times. To prove the proposition suppose $P=\alpha+\sigma$,
$\sigma>0$. Induct on $d$, starting with the one-cap estimate when
there are no transverse directions.
Here and throughout the proof of Proposition~\ref{prop:cone} the
supremum allows arbitrary data on the indicated fixed enlargements.
For a larger fixed enlargement, decompose each datum into $O(1)$
pieces on the original cap grid by a smooth partition. The new grid
indices have bounded multiplicity, and the projection kernels have
bounded mass. The triangle inequality over the bounded list of
pieces thus changes $S_d$ by at most a fixed factor.
In lower dimension the estimate is available at $p$ by interpolation. Write $F_\tau$ for the sum of
waves belonging to a node $\tau$ of the cap tree, and $F$ for the
whole wave. The identity
$$
 Q(M\eta)=u^2Q(\eta)+u\omega\cdot\eta'+|\omega|^2\eta_n/2
$$
shows that on an interval of length $r$ a cap of side $u$ rescales
to the same problem with $h'=h/(ru^2)$. The spatial Jacobians on
input and output agree. Initial data at the left endpoint are the
original waves at that time.

Fix a large dyadic $K_0$. At a node of width $u$ associate to its
wave the $\ell^p_t L^p_x$ norm with one representative per occupied
time interval of length $h/u^2$. Representatives at the same level are
common to all nodes. For a sum over a subset of children of width
$u/K_0$, its norm at the parent times is bounded by the square sum
of the children's norms at their times, to the power $1/2$, times
\begin{equation}\label{eq:step-cost}
 \begin{cases}
 C_\ve K_0^{2(P+\ve)/p}&\text{for arbitrary children},\\
 C_\ve K_0^{2(\alpha+\ve)/p}&\text{for children near a hyperplane}.
 \end{cases}
\end{equation}
Use left endpoints at the coarser time scale. On each such interval the
first bound follows from $S_d(K_0^2)$, then use Minkowski in the outer
time sum. In the second bound the centers are within $C_0/K_0$ of an
affine hyperplane in the normalized parent. Rotate and translate slopes
so that $|\eta_d|\lesssim 1/K_0$. At $h'=K_0^{-2}$ the factor
$e^{it'\eta_d^2/(2h'\eta_n)}$ with a cutoff in $(K_0\eta_d,\eta_n)$
has uniformly bounded kernel mass in the corresponding variables.
Remove this common multiplier. Apply the lower dimensional estimate
on spatial slices and use the $L^{p/2}$ triangle inequality. The
projected caps have bounded overlap since the discarded coordinate
has width $O(1/K_0)$. For any run of $i$ unrestricted levels one may
instead use $S_d(K_0^{2i})^{1/p}$ once.

\subsection{Selecting angular paths}
Fix small $\zeta>0$ and $0<\xi\ll\sigma/p$. A family of children
is admissible for an ordinary step if it carries a probability giving
every $C_0/K_0$ hyperplane neighborhood mass at most $K_0^{-\xi}$.
Otherwise $O(K_0^\xi\log K_0)$ such neighborhoods cover the family.
Indeed give the remaining children equal weights and remove a heavy
neighborhood at each iteration, assigning each child to its first
neighborhood. Every subset still fails the probability test.

For any retained subset of the leaves at depth $m_0$, try to construct
a path law supported there with at most
\begin{equation}\label{eq:budget}
                       \zeta i+\delta m_0
\end{equation}
exceptional steps on every prefix of length $i$, for a given $\delta>0$.
At each ordinary step use a probability as above. Feasibility can be
decided backwards, keeping the number of exceptions already used.
A retained leaf is feasible if the budget has been respected. At an
interior node either the children feasible without a new exception
pass the probability test or one can spend an exception and continue
to some feasible child.

If the root fails, split the children at each failed state into those
still failing without a charge and the remaining ones. For the first
family use the general bound of \eqref{eq:step-cost} and continue.
The second family fails the probability test, so use its cover and
the second bound of \eqref{eq:step-cost}. Charge one exception.
Every child in this family now fails unless the budget was exceeded,
in which case stop and use the full remaining scale estimate.
A path never stopped in this process ends at an absent leaf.
Choosing $\xi,\ve$ sufficiently small and then $K_0$ sufficiently
large, the costs including the triangle and Cauchy--Schwarz factors
are at most $K_0^{(2P+\zeta\sigma/4)/p}$ and $K_0^{(2P-\sigma)/p}$,
respectively. Each child occurs once under a square sum. The product
along a path stopped at step $i$ saves at least
$K_0^{\sigma\delta m_0/p}$ against $K_0^{2Pi/p}$.
The remaining factor is at most
$K_0^{2P(m_0-i)/p+o(m_0)}$ uniformly in $i$ by the definition of $P$.
Thus at $D=K_0^{2m_0}$ failure implies
\begin{equation}\label{eq:saving}
 \|F_{\rm retained}\|_{\ell^p_tL^p_x}
 \lesssim K_0^{(2P-\sigma\delta)m_0/p+o(m_0)}
       \left(\sum_{\tau\ {\rm at\ depth}\ m_0}\|f_\tau\|_p^2\right)^{1/2}.
\end{equation}
The choice of $K_0$ is independent of $\delta,m_0$.
By Cauchy--Schwarz, summation over the covering neighborhoods costs
$O(K_0^{\xi/2}(\log K_0)^{1/2})$ in norm.
Choosing $p\xi/2+2\ve<\sigma/2$ and $2\ve<\zeta\sigma/8$
leaves room for the fixed combination factors. At a stopped node
with $e$ exceptions the logarithm to base $K_0$ of the accumulated
cost in the $p$th power is bounded by
$$
 2Pi+(i-e)\zeta\sigma/4-e\sigma\le2Pi-\delta m_0\sigma .
$$
For the unrestricted tail the excess over $2P(m_0-i)$ is uniformly
$o(m_0)$ by taking the maximum of the positive excesses over all
lengths at most $m_0$. In each use of $S_d$ the interval is a dyadic
ancestor and the representative times are indexed by its occupied
descendants. Thus the same tree constant is used even when $K_0$
is fixed and the number of levels tends to infinity. The dependence
on this constant matters, as seen in Section~\ref{sec:weak-tree}.

Take a sequence attaining $D^{P-o(1)}$ with input sequence norm one.
We may restrict the output to one unit cube and arrange
$\sum_\theta\|f_\theta\|_2^2\le D^{o(1)}$ while retaining this exponent.
Indeed for each unit cube cut the input to its $D^\epsilon$ neighborhood
and reproject to slightly enlarged caps. Outside that neighborhood
integration by parts gives arbitrarily fast decay in distance and $D$,
since each cap derivative costs at most $D^{1/2}$ and velocities are
bounded. The tails sum in $\ell^p$ over the cubes by summable distance
decay, even after summing polynomially many caps. The $\ell^p$ sum
of the local input sequence norms is bounded by $D^{O(\epsilon)}$
by Minkowski and overlap. Hence some cube preserves the ratio up to
this factor. More precisely, for the unit cubes $Q$ and their
$D^\epsilon$ enlargements $Q^+$ one has
$$
 \sum_Q\left(\sum_\theta\|f_\theta\|_{L^p(Q^+)}^2\right)^q
 \le\left(\sum_\theta
      \left(\sum_Q\|f_\theta\|_{L^p(Q^+)}^p\right)^{1/q}\right)^q
 \lesssim D^{n\epsilon}.
$$
The triangle inequality on the output sequence separates the whole
tail before the choice of the cube. Renormalize using the truncated
input before projection
and use H\"older on its support and Plancherel. Let $\epsilon$ decrease
diagonally. A spatial translation moves the cube to the origin.

Select a dyadic level of the suprema on $h$-cubes at the given times.
For the selected records $Z$,
\begin{equation}\label{eq:cone-record}
 \#\mathcal Z=D^{h_0+o(1)},\quad
 \sup_Z |F|^2\ge D^{\gamma-o(1)},\quad
 h_0=n+P-q\gamma\le n+\alpha .
\end{equation}
Indeed $h^n$ times the sum of the $p$th powers of these suprema
dominates the integral and is controlled globally by it using a
smooth reproducing kernel. The supremum is polynomially bounded by
the energy, so only logarithmically many levels are needed.

Fix $0<\ell<1/20$, let $m_0=\lfloor\ell\log_{K_0}D\rfloor$,
$u_*=K_0^{-m_0}$ and group the records in time intervals of length
$L_0=h/u_*^2$ and space cubes of side $B_0=hD^{3\ell}$.
In each group retain the caps of side $u_*$ having some witness in
the group with modulus at least $c_d u_*^d D^{\gamma/2-o(1)}$,
using a small fixed multiple of the selected level. The remaining
caps contribute at most one quarter of the lower bound at each witness.
If a group fails the path test, apply \eqref{eq:saving} locally to
its retained caps. At the left endpoint $t_0$ of the time interval
truncate each $F_\tau$ to the enlarged space cube $CB_0$ and reproject.
Since $B_0/L_0\gtrsim D^\ell$ and $h/u_*\le L_0$, kernel decay gives
an arbitrarily small power error on the records. Reproduction bounds
the sums of suprema by the global integral of the truncated waves.
After time scaling by $L_0$ the inverse mesh is $K_0^{2m_0}$.
Summing the input terms over groups gives
$$
 \sum_{t_0,B_0}\left(\sum_\tau\|F_\tau(t_0)\|_{L^p(CB_0)}^2\right)^q
 \lesssim\left(\sum_\tau
       \left[\sum_{t_0}\|F_\tau(t_0)\|_p^p\right]^{1/q}\right)^q
 \le (D u_*^2)^{P+o(1)}.
$$
The last bound is angular rescaling and $S_d(Du_*^2)$. Thus the
failing groups contribute at most $D^{P-\ell\sigma\delta+o(1)}$,
and discarding them preserves \eqref{eq:cone-record}.

Regularize the remaining uniform records on their prefixes and choose
a leaf $\omega$ by their group's path law. For any prescribed plane
tests on levels $I$ among the first $i$, conditional on each record,
\begin{equation}\label{eq:path}
        \Prob(\mathcal E_I\mid Z)
        \le K_0^{-\xi(|I|-\zeta i-\delta m_0)_+}.
\end{equation}
Indeed multiplying the indicator of survival by $K_0^\xi$ at each
tested ordinary step gives a process with nonincreasing expectation.
Use \eqref{eq:budget} and choose $C_0$ large enough to cover the
child intersection test. Let $\delta\downarrow0$ diagonally at fixed
$\ell$. When regularizing again include all the old prefixes, so
the estimate holds up to subpower factors in every surviving parent,
by averaging over the original records in that parent.

\subsection{Two recursions for the selected wave}
Take $v_i=il$, $l=(1-4\ell)/J_0<\ell/4$, $0\le i\le J_0$, rounding
depths to even binary levels. Write $Z_i$ for the corresponding record
cell, $r_i=D^{-v_i+o(1)}$ for its side, $J=r_i/r_{i+1}$ and $t_i$
for its left time endpoint. Conditional on $\omega$ use only original
fine caps belonging to it in all the sums $F_\tau$ below. Define
$$
 w_i=\sqrt{h/r_i},\quad
 W_i=\left(\sum_{\tau\ {\rm of\ side}\ w_i}
 \|F_\tau(t_i)\|_{L^p(B(x_i,r_iD^{C_i\epsilon}))}^2\right)^q .
$$
For each fixed partition take $C_i$ decreasing by at least two per
step, ending above two. First take $D$ large at fixed small $\epsilon$,
then let $\epsilon$ decrease. We denote the resulting enlargement
costs by $D^{o(1)}$. At the root $W_0\le D^{o(1)}$. At the last step
$w_{J_0}=D^{-2\ell+o(1)}$ and at most $D^{d\ell+o(1)}$ caps are used.
The witness for the selected leaf need not be in the original
record. It is in the same group, hence within $O(r_{J_0})$ of the
representative since $L_0+B_0\lesssim hD^{3\ell}\ll r_{J_0}$.
Over this time each cap propagates after translation by a kernel
with uniform rapid decay on scales $h/w_{J_0},h\le r_{J_0}$.
H\"older bounds its value by $O(h^{-n/p})$ times the local norm,
with rapidly decreasing error by the energy bound. Cauchy--Schwarz
over the caps gives
\begin{equation}\label{eq:Wend}
                  W_{J_0}\ge D^{-n+q\gamma-O(\ell)-o(1)} .
\end{equation}

Let $U_i$ record the $r_{i+1}$-cell of
$x_{i+1}-x_i+(t_{i+1}-t_i)\nabla Q(\wh\omega)$. In each parent,
for any fixed $A>0$,
\begin{equation}\label{eq:recursions}
\begin{aligned}
 \sum_{Z_{i+1}}W_{i+1}&\le D^{o(1)}J^P W_i+O_A(D^{-A}),\\
 \sum_{U_i}\max_{Z_{i+1}\ {\rm over}\ U_i} W_{i+1}
       &\le D^{o(1)}J^\alpha W_i+O_A(D^{-A}).
\end{aligned}
\end{equation}
To prove these bounds, use Minkowski to handle separately each angular
cube of side $w_{i+1}=\sqrt J w_i$, containing $M\lesssim J^{d/2}$
old caps. At $t_i$ cut each old wave to the enlarged parent ball and
reproject. Since $r_i w_i^2=h$, the translated kernels in cap coordinates
are rapidly decreasing, and the margin and polynomial energy bounds
give the stated errors. Rescale the angular cube and the parent time
interval. The new $h$ is $1/J$. The child time intervals form the
required tree, and the enlarged child balls at fixed time overlap at
most $D^{o(1)}$ times. This proves the first line by $S_d(J)$.

For the second line choose at most one child per $U_i$. Consider the
operator from the old cap inputs to the sum restricted to the selected
balls at their individual times. Its $\ell^2(L^2)$ to $\ell^2(L^2)$
norm is $D^{o(1)}$. Indeed by bounded frequency overlap the inputs may
be summed in $L^2$ before propagation. Insert a common cutoff of width
$C/J$ around $\omega$, since $u_*\lesssim1/J$ and $w_i\ll1/J$.
After translation the residual phase has first derivative $O(r_i/J)$
and higher derivatives $O_m(r_i)$. Since $hJ\le r_{i+1}$ and
$hr_i\le r_{i+1}^2$, \eqref{eq:moment} at scale $r_{i+1}$ and the
selection by displacement give the asserted norm by summing the
matrix, with the enlargement factor. More explicitly, divide the
synthesized input into cubes indexed by $j$ of side $r_{i+1}$,
relative to $x_i$, and write $a_j$ for their $L^2$ norms. On one
output cube, after moving its center back by the linear propagation,
the bound has the form $\sum_j C_N(1+|j-k|)^{-N}a_j$ at index $k$.
Each enlarged ball uses indices within $O(D^{C_{i+1}\epsilon})$
of its displacement index. Because these indices of displacement are
distinct, summing the squares costs $O(D^{n C_{i+1}\epsilon})$
by discrete Young. This argument permits a different time for each
displacement. The $\ell^2(L^\infty)$ to
$\ell^\infty(L^\infty)$ norm is $O(M^{1/2})$ by single-cap propagation.
Interpolation at $p$ and taking the $p$th power cost
$M^a\lesssim J^{da/2}=J^\alpha$. Summing the angular cubes as above
gives the second line.
For interpolation the old inputs are arbitrary functions, with
the fixed smooth cap projections inserted in the summation map.
Both endpoint bounds thus concern the same operator. At each displacement select a maximizing child for the actual
data and keep these indices fixed during interpolation. The constants are
uniform in that selection.

\subsection{Excluding excess growth}
Include all rational subdivisions, angular prefixes and displacement
records in the regularization. Add floors $D^{-C'_i}$ to $W_i$,
starting with a sufficiently large $C'_0$ and increasing by $10(n+1)$
at each step, with $A$ even larger. These absorb the errors in
\eqref{eq:recursions}. In limiting units define
$$
 l s_i=H(Z_{i+1}\mid Z_i,\omega)+\lim\E\log_D(W_{i+1}/W_i),
 \quad l b_i=H(T_{i+1}\mid Z_i,\omega,U_i).
$$
Apply the log-sum inequality first to the child weights, then to
the maximal weights indexed by $U_i$. Since $U_i$ and the child
time recover the child up to bounded multiplicity,
$$
 s_i\le P,\quad s_i\le\alpha+b_i,\quad
 \sum_i l s_i\ge P-O(\ell).
$$
The last inequality follows by telescoping, using \eqref{eq:cone-record},
\eqref{eq:Wend}, the entropy loss $O(\ell)$ at the last depth and
$H(\omega)\le d\ell$. Thus $\sum_{b_i<\sigma/2}l\lesssim\ell/\sigma$.
For the same selected wave use its true square mass in \eqref{eq:logmass}.
Its initial energy is at most $D^{o(1)}$ by bounded overlap, its
terminal energy at least $D^{\gamma-n-O(\ell)-o(1)}$ by the witness.
Since $H(Z_{i+1}\mid Z_i,\omega)=H(U_i\mid Z_i,\omega)+l b_i$,
we obtain
$$
                     \sum_i l b_i\ge h_0-n+\gamma-O(\ell).
$$

Let $J_0$ tend to infinity through powers of two, and let $\bar b(v)$
be the upper limit of the step functions $b_i$. They lie in $[0,\alpha]$.
Fatou and its upper-limit version give
$$
 |\{\bar b=0\}|\lesssim\ell/\sigma,\quad
 \int_0^{1-4\ell}\bar b(v)\dd v\ge h_0-n+\gamma-O(\ell).
$$
At almost every $v$ take a subsequence attaining the upper limit.
As in \eqref{eq:release}, the point entropy in the magnified parent
is linear with slope $H_0'(v)$, $H_0(v)=H(Z_v)$, and the first
$l\log_{K_0}D$ angular digits have zero limiting mutual information
with the point. Releasing subsequent digits leaves conditional time
entropy at least $\bar b(v)$ given this angle and its displacement.
The velocity graph is $-\nabla Q(\wh\omega)$. Equation \eqref{eq:path}
gives \eqref{eq:avoid} with $\eta=\zeta$ at every fixed internal prefix
since $\delta$ was sent to zero before refining the subdivision.
Indeed, in the local base $K_0^{N'}$ with
$N'=\lfloor l\log_{K_0}D\rfloor$, the prefix tested in
\eqref{eq:path} has length $\lfloor uN'\rfloor$. The term
$\delta m_0+o(\log D)$ is $o(N')$ at fixed $l$. The two point
bounds follow from the record estimates of Section~\ref{sec:mass}
with $L=D$. Only entropy comparisons are made between the dyadic and
$K_0$ grids. All the prescribed plane events use the original
$K_0$-adic parameter cells.
Lemma~\ref{lem:spread} gives $H_0'(v)\ge n-4d\zeta+\bar b(v)$ wherever
$\bar b(v)>0$ outside the null set. Integration gives
$\gamma\le4d\zeta+O(\ell+\ell/\sigma)$, whereas
\eqref{eq:cone-record} forces $\gamma\ge\sigma/q$.
Taking $\zeta$ sufficiently small and then $\ell$ sufficiently small
proves Proposition~\ref{prop:cone}.

\subsection{Local and weighted estimates for a variable phase}
Return to the notation of \eqref{eq:parameters}. Use the centered
charts of Section~\ref{sec:rays}, on a fixed bounded working region
with room for a fixed enlargement. The chart bounds, the time tree
constant and the constants in \eqref{eq:AD} are held fixed.
In the rest of this
section $p=2+2a$, $0<a\le2\alpha/m$, $q=1+a$.
Write $Z=(X,s)=Dz$, $\Phi_D(Z,\eta)=D\phi(Z/D,\eta)$ and
$F_\tau(z)=\int e^{iD\phi(z,\eta)}g_\tau(\eta)\dd\eta$.
Data in a cap of width $u$ are supported on a fixed enlargement of
that cap in the annulus. We require boundedly many centers per angular
ball of radius $u$. The local waves have no output cutoff.

\begin{proposition}\label{prop:weighted}
Let $0<\ell<1/10$, $u\sim D^{-\ell}$ and let $B_0$ be a space-time
box of side $D^{-1+3\ell}$ with fixed enlargement $B_0^+$ in the
chart. For any common set $I$ of caps of width $u$ on this box, any
$N>0$ and $G^2=\sum_\tau\|g_\tau\|_2^2$,
\begin{equation}\label{eq:local-dec}
 \int_{B_0}\left|\sum_{\tau\in I}F_\tau\right|^p dx\,d\nu
 \lesssim_{\ve,\ell,N} D^\ve u^{-ba}
 \left(\sum_{\tau\in I}\|F_\tau\|_{L^p(B_0^+,dx\,d\nu)}^2\right)^q
 +D^{-N}G^p .
\end{equation}
The estimate also holds on this box for $D^{-\ell}\lesssim u\lesssim
D^{-c\ell}$ with any fixed $0<c<1$.

For the second assertion fix real windows $\psi_\theta$ as in
Section~\ref{sec:intro} at width $D^{-1/2}$, with $\sum_\theta
\psi_\theta^2=1$ on the data band and $\sum_\theta\psi_\theta^2\le1$
everywhere. In particular for each $\gamma$ we require
$$
  \sup_{D,\theta}\|\partial_{\rho,r}^{\gamma}
    \psi_\theta(\theta r+D^{-1/2}\rho,r)\|_\infty<\infty .
$$
Choose containing frequency boxes $P_\theta$ with a fixed margin
and fixed side lengths in $(\sqrt D(\eta'-\theta\eta_n),\eta_n)$.
Use the Fourier basis of each box to form atoms
$$
 a_T=|P_\theta|^{-1/2}\psi_\theta(\eta)e^{-iv_T\cdot\eta},
 \quad T=(\theta,v_T),\quad
 (v_T'/\sqrt D,\wh\theta\cdot v_T)\ \text{on a fixed lattice}.
$$
For any coefficients on a subfamily $\mathcal I$ define
\begin{equation}\label{eq:packets}
\begin{aligned}
 e_T&=|c_T|^2,\quad w_T=D^{-d/2}e_T,\quad E=\sum_{\mathcal I}e_T,\\
 F_T(Z)&=\int e^{i\Phi_D(Z,\eta)}c_T a_T(\eta)\dd\eta,\quad
 F_{\mathcal I}=\sum_{\mathcal I}F_T,\\
 d_T(Z)&=D^{-1/2}|(\partial_\eta\Phi_D(Z,\wh\theta)-v_T)'|
           +|\Phi_D(Z,\wh\theta)-\wh\theta\cdot v_T|,\\
 M_{\mathcal I}(Z)&=\sum_{\mathcal I}w_T\one_{\{d_T(Z)\le D^\kappa\}}.
\end{aligned}
\end{equation}
For $\kappa,B_1>0$ and one representative per occupied unit interval
of a tree of length $D$,
\begin{equation}\label{eq:weighted}
 \sum_{s\in\cT}\int
 \frac{|F_{\mathcal I}(X,s)|^p}{(D^{-B_1}E+M_{\mathcal I}(X,s))^a}\dd X
 \lesssim_{\ve,\kappa,B_1}D^{\alpha+ba/2+\ve}E .
\end{equation}
The integral is restricted to the dilated working chart, with value
zero if $E=0$. A common smooth frequency cutoff with the same
uniform derivative bounds is allowed. The constants may depend on
these bounds and on the fixed boxes.
\end{proposition}

The synthesis in \eqref{eq:packets} before the optional cutoff is a contraction into $L^2$ by
Parseval and the square partition. All estimates may thus be proved
first for finite sums. For a square summable family, the partial
frequency sums converge in $L^2$ on a compact band, hence the waves
converge pointwise. The positive weights and total energies converge
by monotone convergence along finite exhaustions. Fatou gives
\eqref{eq:weighted} when $E>0$. We prove the two assertions together.

\subsection{One step and the choice of reference time}
For a large dyadic $H$ and a nondegenerate symmetric matrix $Q_0$
of indices $(m,b)$, with $\|Q_0\|+\|Q_0^{-1}\|\le C_{\rm geom}$
fixed as a bound throughout, let
$Q(\xi)=\ang{Q_0\xi',\xi'}/(2\xi_n)$, $U_Q(S)=e^{iS Q(D_Y)}$,
where $D_Y=-i\nabla_Y$. For data $G_i$ in caps of width $1/H$
and a tree of length $H^2$ sampled at unit resolution,
\begin{equation}\label{eq:mixed}
 \sum_S\left\|\sum_i U_Q(S)G_i\right\|_p^p
 \lesssim_\chi H^{2\alpha+ba+\chi}
                 \left(\sum_i\|G_i\|_p^2\right)^q,\quad\chi>0 .
\end{equation}
A common time translation of size $O(H^2)$ is allowed by single-cap
propagation. A bounded linear change in the transverse variables
and, if necessary, a common change of sign give
$2\xi_n Q=|\xi_+|^2-|\xi_-|^2$. For the sign change use
$\mathcal J f(Y)=\overline{f(-Y)}$. Its Fourier transform is
$\overline{\wh f}$, so $\mathcal J U_Q(S)=U_{-Q}(S)\mathcal J$.
This isometry preserves frequency supports and leaves all the time
cells unchanged.
Group by negative slopes in cells of width $1/H$ with centers $\beta$.
At fixed time smooth projections in $(H(\xi_--\beta\xi_n),\xi_n)$
give bounded overlap and uniform kernel mass. Summation of the groups
costs a constant from $\ell^2(L^2)$ to $L^2$ and $O(H^{b/2})$ from
$\ell^2(L^\infty)$ to $L^\infty$. Interpolation costs $H^{ba}$
in the $p$th power. Within each group write the negative term as
$$
 -\beta\cdot\xi_-+|\beta|^2\xi_n/2-|\xi_--\beta\xi_n|^2/(2\xi_n).
$$
Its propagator is a translation and a common bounded kernel multiplier
on the group. Apply Proposition~\ref{prop:cone} in the $m$ positive
directions and the radial variable on each remaining spatial slice,
rescaling space and time by $H^2$. The projected overlap is bounded
and Minkowski gives \eqref{eq:mixed}. For example, writing $G_\beta(S)$ for a group output before
summation, the exchange in time is
$$
 \sum_S\left(\sum_\beta\|G_\beta(S)\|_p^2\right)^q
 \le\left(\sum_\beta\left(\sum_S\|G_\beta(S)\|_p^p\right)^{1/q}\right)^q .
$$
The same inequality with integration in the negative spatial variables
applies after removing the common multiplier. The definite case uses just
the last step.

Take $H\sim D^\lambda$ with $\lambda>0$ fixed small and
\begin{equation}\label{eq:range}
                      H^5\le A,\quad AH\le\sqrt D H^{-5}.
\end{equation}
A parent of width $1/A$ with center $\omega$ is divided into children
of width $1/(AH)$. On an interval of length $A^2H^2$ take a reference
$s_0$ at distance at most a constant times that length, a spatial center
$X_0$ and $Z_0=(X_0,s_0)$. Use $M$ from \eqref{eq:change} with $u=1/A$:
\begin{equation}\label{eq:parent-coord}
\begin{aligned}
 Y&=M^\top(\partial_\eta\Phi_D(Z,\wh\omega)
                    -\partial_\eta\Phi_D(Z_0,\wh\omega)),\quad S=(s-s_0)/A^2,\\
 \Psi(Y,S,\xi)&=\Phi_D(Z,M\xi)-\Phi_D(Z_0,M\xi).
\end{aligned}
\end{equation}
The spatial Jacobian is comparable to $A^{-d}$. On $|Y|\le H^3$,
$|S|\lesssim H^2$ one has $|Z-Z_0|\lesssim AH^3+A^2H^2$.
At $Y=0$ the spatial center moves on the actual central ray.
With $v_0=V_{Z_0/D}(\omega)$, the inverse map gives
$$
 |X-X_0-v_0(s-s_0)|\lesssim AH^3+(A^2H^3)^2/D .
$$
Taylor expansion in slope through order two gives
\begin{equation}\label{eq:freeze}
 \Psi=Y\cdot\xi+S Q(\xi)+R,\quad
 |\partial_\xi^\gamma R|\lesssim_\gamma H^3/A+A^2H^6/D
                                      \lesssim_\gamma H^{-2}.
\end{equation}
Here $Q_0=(\partial_s+v_0\cdot\nabla_X)
\partial_{\eta'\eta'}\Phi_D(Z_0,\wh\omega)$ has the required indices.
The terms through order one equal $Y\cdot\xi$ by homogeneity.
The cubic remainder costs $O_\gamma(|Z-Z_0|A^{-3})$. In the quadratic
coefficient the preceding inverse map estimate and the second base
derivative bound $O(D^{-1})$ give the stated error after division by
$A^2$. This uses one quadratic form throughout the space cell and
time interval.

Absorb the frequency Jacobian and $e^{i\Phi_D(Z_0,M\xi)}$ into the
child data, calling their ordinary inverse transforms $G_i$ with the
normalization making the following identity exact. If the original
total squared frequency norm is at most $E$, then
$\sum_i\|G_i\|_2^2\lesssim A^{-d}E$. In the new coordinates the waves
satisfy, for a fixed enlarged cutoff $\chi_*$,
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \widetilde F_i&=(I+\mathcal K_S)U_Q(S)G_i,\\
 \mathcal K_S(Y,W)&=(2\pi)^{-n}\int e^{i(Y-W)\cdot\xi}
               (e^{iR(Y,S,\xi)}-1)\chi_*(\xi)\dd\xi,\\
 |\mathcal K_S(Y,W)|&\lesssim_N H^{-2}(1+|Y-W|)^{-N}.
\end{aligned}
\end{equation}
The kernel estimate follows by frequency integration by parts. Even at
$S=0$ we must invert this comparison. For
$\Omega(Y)=(1+|Y|/H^2)^{-N_0}$ the ratio $\Omega(Y)/\Omega(W)$
is at most $(1+|Y-W|)^{N_0}$. Thus the weighted operator on
$|Y|\le H^3$ costs $O_{N_0}(H^{-2})$. Outside, band limitation bounds
the weighted norm of $G_i$ by $C H^{-N_0}\|G_i\|_2$. Absorption gives
$$
 \|\Omega G_i\|_p\le 2 X_i+C H^{-N_0}\|G_i\|_2,\quad
 X_i^p=\int_{|Y|\le H^3}\Omega^p|\widetilde F_i(Y,0)|^p\dd Y .
$$
For the output sum on $|Y|\le C H^2$ use \eqref{eq:kernel} to restrict
the model sum to $|Y|\le 2C H^2$ up to rapidly decreasing error.
Before applying \eqref{eq:mixed} cut $G_i$ to $|Y|\le C'H^2$ and
reproject to its enlarged cap. The resulting norm is bounded by
$C_{C',N_0}\|\Omega G_i\|_p$. The propagation kernel after translation
has uniform decay at widths $H,1$ by the cap coordinates, so taking
$C'$ beyond the displacement range makes the cutoff error arbitrarily
small in powers of $D$. Choose $N_0$ large in terms of $\lambda$
and the desired error, then $D$ large. It follows that
\begin{equation}\label{eq:onestep}
 \sum_S\int_{|Y|\le C H^2}\left|\sum_i\widetilde F_i\right|^p\dd Y
 \lesssim_\chi H^{2\alpha+ba+\chi}\left(\sum_i X_i^2\right)^q
                                      +O_N(D^{-N})E^q .
\end{equation}
In this estimate the implicit constants may also depend on the
fixed $\lambda$ and the requested error power $N$. The estimate
is uniform in $D$. Here $S$ ranges over one sample per occupied
unit interval of a common translated grid. At fixed
parent and time window use a grid of side $H^2$ in $Y$. Changing $X_0$
translates the grid coordinates. The Jacobians cancel up to constants,
the weights $\Omega^p$ sum boundedly, and the sums over cells and
time windows use
\begin{equation}\label{eq:exchange}
 \sum_j\left(\sum_i X_{ij}^2\right)^q
               \le\left(\sum_i\left(\sum_j X_{ij}^p\right)^{2/p}\right)^q .
\end{equation}

Fix the time windows on the original aligned grid before making any
choice of reference time. Their occupied children, divided by $A^2$,
have the required covering bound. In the model estimate translating
the origin to $s_0$ amounts to a common time translation of size
$O(H^2)$, which can be placed on the individual cap inputs. If a
change of grid origin is necessary in this single
model comparison, split the samples into boundedly many lists and
use the covering bound on comparable intervals. The next generation
of windows is still indexed by the original tree. In particular the
constant in this comparison is never used to define the next tree.
Choose one reference time per window, common to its spatial cells
and angular groups. At intermediate levels one may take its left
endpoint. The output region and the union of all the enlarged input
regions are contained in deterministic enlargements, uniformly in
the allowed reference times. Consequently the last reference times
can be averaged after the spatial summation.

\subsection{Recovery of the time measure}
Let $A_j=H^j$ from $j=5$ to the last $j_*$ with $A_{j_*}\le u^{-1}$.
Take $\lambda$ so small that $H^6\ll u^{-1}\le\sqrt D H^{-5}$ and
$u^{-2}H\ll D^{3\ell}$. Assign each angular center to one parent per
level. Boundary caps have only fixed enlargements. The first level
has $O(H^{5d})$ groups and each last cell has $O(H^d)$ final caps,
so both end comparisons cost fixed powers of $H$.

First split the original times into intervals of length $D^{-1}$,
each of mass at most $CD^{-\alpha}$. Average over one representative
chosen with the conditional measure on each occupied interval.
In wavelength coordinates there are $O(H^{10\alpha})$ representatives
per interval of length $A_5^2$. Separate by their order in each interval.
At each successive step use \eqref{eq:onestep} over time windows of
length $A_j^2 H^2$ with one representative per subinterval of length
$A_j^2$. After \eqref{eq:exchange} the cost in norm is
$C_\chi H^{(2\alpha+ba+\chi)/p}$ per level. Each child has a unique
parent. Total spatial and temporal enlargement is
$O_\lambda(A_{j_*}^2H)$ by \eqref{eq:parent-coord}, inside $B_0^+$.

At the last level let $r_*=A_{j_*}^2/D$ in original units. Center
an interval of radius $r_*$ at a support point in each occupied window.
These intervals have bounded overlap and mass at least $c r_*^\alpha$.
Take the final reference times independently according to their
normalized restrictions. They are within the allowed displacement.
Use the integral form of \eqref{eq:exchange} to take expectations inside
the $p$th powers. The last time sum is then controlled by
$C r_*^{-\alpha}$ times the corresponding integral on $B_0^+$.
Once the tree bound is given, this averaging is where the lower
mass bound in \eqref{eq:AD} is needed. We never divide by the mass
of a half-open terminal window in this comparison. In the
$p$th power the cost is bounded by
$$
 C_{\lambda,\chi}H^{C_{n,p}}D^{-\alpha}
        A_{j_*}^{2\alpha+ba+\chi} r_*^{-\alpha}
 \lesssim_{\lambda,\chi} H^{C_{n,p}}u^{-ba-\chi}.
$$
Choose $\chi$ and then $\lambda$ small. There are boundedly many
levels for fixed $\lambda$ and polynomially many cells, so all error
powers can be chosen in advance. This proves \eqref{eq:local-dec},
also for the indicated range of widths. A scale between powers of
four is handled by a neighboring scale and boundedly many lists of
representatives.

\subsection{Propagation of the packet weight}
For \eqref{eq:weighted} assume $E>0$ and take $j_*$ maximal with
$A_{j_*}\le\sqrt D H^{-5}$. Choose $\lambda<\kappa/5$ sufficiently
small so that $(2j_*+2)H^4\le D^\kappa$. At level $j$ define
$$
 F_\sigma=\sum_{T\prec\sigma}F_T,\quad
 V_\sigma=D^{-B_1}E A_j^{-d}
   +\sum_{T\prec\sigma} w_T\one_{\{d_T\le(2j_*+2-j)H^4\}},
$$
always using just $\mathcal I$. Within a cell of \eqref{eq:parent-coord}
for $A=A_j$, take two points $Z,Z'$ and write
$\Delta=\Phi_D(Z,\cdot)-\Phi_D(Z',\cdot)$. For every $T\prec\sigma$,
\eqref{eq:freeze} gives
$$
 |\Delta(\wh\theta_T)|\lesssim H^3,\quad
 |\partial_{\eta'}\Delta(\wh\theta_T)|\lesssim A_jH^3,\quad
 |d_T(Z)-d_T(Z')|\le H^4 .
$$
The last bound holds for $H$ sufficiently large. Thus a packet
counted anywhere in the enlarged reference region for a child is
counted everywhere in the output region for the parent. Since
$H^d A_{j+1}^{-d}=A_j^{-d}$,
$$
 \sum_{\tau\prec\sigma} b_\tau\le
     \inf_{|Y|\le CH^2,\ S\ {\rm sampled}} V_\sigma,\quad
 b_\tau=\sup_{|Y|\le H^3,\ S=0} V_\tau ,
$$
where $\tau$ ranges over the immediate children.
In particular the supremum defining each $b_\tau$ is taken
on the same reference region for this parent. For any fixed output
point, all packets contributing to any one of these suprema belong
to its parent list. The lists for different children are disjoint
because each packet center has a unique assigned child.
Apply
$(\sum X_\tau^2)^q\le(\sum b_\tau)^a\sum X_\tau^p b_\tau^{-a}$
in \eqref{eq:onestep}. Weight the output by $V_\sigma^{-a}$.
Inside the input integral $b_\tau^{-a}\le V_\tau^{-a}$.
The error costs at most $D^{B_1a}A_j^{da}E^{-a}$, leaving $E^{q-a}=E$.

Let $J_j$ be the sum of $\int |F_\sigma|^p V_\sigma^{-a}\dd X$
over the level, at the representative times of intervals of length
$A_j^2$ on the successively enlarged regions. The total enlargement
is $O_\lambda(D H^{-9})$. Summing in space and time as above gives
$$
          J_j\le C_\chi H^{2\alpha+ba+\chi}J_{j+1}+O_N(D^{-N})E .
$$
The original denominator dominates each initial weight. Splitting
initial times into lists and using the triangle inequality at level
five cost a fixed power of $H$.

At the final level, expansion on the finest cap followed by integration
by parts in its box coordinates gives
\begin{equation}\label{eq:packet-tail}
 |F_T|\lesssim_N\sqrt{w_T}(1+d_T)^{-N},\quad
                \int |F_T(X,s)|^2\dd X\lesssim e_T .
\end{equation}
Indeed the nonlinear remainder has bounded derivatives since the
angular width is $D^{-1/2}$. The second estimate follows by the fixed-time
inverse and position volume $D^{d/2}$. Each final group contains
$O(H^{6d})$ angular centers, each with $O_\lambda(H^{4n})$ incident
lattice points at a given $Z$. For $M>n$, Cauchy--Schwarz in
\eqref{eq:packet-tail} and summation in lattice shells bound the
sum of the absolute values of all other terms in the group by
$$
 C_{M,\lambda}\sqrt E\,D^{-d/4}H^{3d}(H^4)^{n/2-M}.
$$
Indeed in each direction the sum of $(1+d_T)^{-2M}$ over the
exterior lattice is $O_{M,\lambda}((H^4)^{n-2M})$. At fixed
$\lambda$ we can therefore make the error $O_N(D^{-N})\sqrt E$.
For the incident set $\mathcal N$ of positive weights,
$$
 \left|\sum_{\mathcal N}F_T\right|^p
 \lesssim_\lambda H^{C_{n,p}} V_\sigma^a
             \sum_{\mathcal N}|F_T|^p w_T^{-a}
 \lesssim_\lambda H^{C_{n,p}} V_\sigma^a \sum_{\mathcal N}|F_T|^2 .
$$
The first inequality uses Cauchy--Schwarz and weighted H\"older, the
second uses $p-2=2a$. There are $O(H^{12\alpha})$ final times.
Hence $J_{j_*}\lesssim_\lambda H^{C_{n,p}}E$. Iterating costs at most
$C_{\lambda,\chi}H^{C_{n,p}}D^{\alpha+ba/2+\chi/2}$. Taking $\chi$
and then $\lambda$ small proves \eqref{eq:weighted} and finishes
Proposition~\ref{prop:weighted}. In returning to probability time one
may average the representatives as above at a cost $CD^{-\alpha}$,
and returning to $x$ costs $D^{-n}$.

\section{The critical estimate in dimensions three and higher}\label{sec:operator}
\subsection{A density of the initial data}
Let $h=L^{-1}$, $\delta=\sqrt h$, $a=\alpha/K$, $p=2+2a$ and
$U_Lg=\mathcal U_h g$. For $\delta\le v\le1$ use smooth protective
frequency windows $P_{\theta,v}$ in $((\eta'-\theta\eta_n)/v,\eta_n)$.
Define
\begin{equation}\label{eq:density}
\begin{aligned}
 Q_{\theta,v}(y)&=\{q:|(q-y)'|\le v,\ |\wh\theta\cdot(q-y)|\le v^2\},\\
 \cW_L(g)&=\sup_{\theta,v,y}v^{-n-1}
             \int_{Q_{\theta,v}(y)}|\cF_h^{-1}(P_{\theta,v}g)|^2 .
\end{aligned}
\end{equation}
Use translates of a fixed window equal to one on a smaller box
and a fixed radial cutoff. Fixed enlargements give equivalent upper
bounds by dividing into neighboring windows. The convolution widths
$h/v,h$ are at most $v,v^2$, and changing the angle by $O(v)$ changes
each position test by boundedly many boxes. Thus smooth multipliers
with bounded window derivatives are allowed, by summable kernel decay.

Let $\mathscr S(L)$ be the supremum over nonzero frequency
data on the fixed band, normalized charts and time measures of
\begin{equation}\label{eq:ext}
 \frac{\int |U_Lg|^p dx\,d\nu}{\cW_L(g)^a\|g\|_2^2},\quad
 s=\limsup_{L\to\infty}\log_L\max(1,\mathscr S(L)).
\end{equation}
Fix the constants $c,C$ of \eqref{eq:AD}, the chart bounds
(including upper and lower singular value bounds for the initial
quadratic forms) and the size of the working region before taking
the supremum. Observe on a unit box in this region and allow
locally finite time measures satisfying \eqref{eq:AD} at radii
up to one. For $0<r\le1$ use
$\widetilde\nu(E)=r^{-\alpha}\nu(t_0+rE)$ on the whole line
before restriction to a strip. At a support point, a ball of
radius $s'\le1$ pulls back to a ball of radius $rs'$, preserving
both constants. Fixed larger
domains use finite coverings. Allow real $L$ and fixed radial margins,
by partition into finitely many annuli and a bounded dilation of $L$.
The change \eqref{eq:change} leaves $\eta_n$ fixed. A fixed angular
subdivision using the original scale in the change keeps the transformed
supports inside the working chart.
The same proof of Proposition~\ref{prop:weighted} applies to these
locally finite measures on fixed boxes. The packing argument controls
the number of occupied cells there, and the only measure estimates
used are upper bounds on cells and lower bounds on balls centered
on the support, at radii at most one.

We specify the frequency margins in applying the supremum to a packet
subsum. Choose once and for all a slightly larger compact band
containing the supports of all the frame windows. On this larger band
use the auxiliary density $\cW_L^+$ given by \eqref{eq:density} with
a protective radial cutoff equal to one there and with all relevant
slope centers allowed. On the original data band the upper tests for
$\cW_L^+$ follow from the original tests by a bounded subdivision
and summable kernel decay. In the estimates for subsums, including
\eqref{eq:resc-density}, we prove the upper tests directly for this
larger band. Indeed a window of width $v$ has bounded derivatives
in the coordinates of every intersecting atom of width $\delta\le v$,
so the same atom tails and coefficient bounds apply. The supremum
$\mathscr S$ itself is still taken on the original band.

To return to that supremum, divide the radial support smoothly into
finitely many pieces. On each piece write $\eta=\gamma\xi$ and
$g^\gamma(\xi)=\gamma^{n/2}g(\gamma\xi)$, with $\gamma$ and its
inverse bounded, so the new radial support is in the original band.
Homogeneity gives $U_{\gamma L}g^\gamma=U_Lg$ and
$\cF_{1/(\gamma L)}^{-1}g^\gamma=\cF_{1/L}^{-1}g$.
After inserting any test window, its pullback has the same angular
scale and bounded window derivatives. A bounded change of the lower
endpoint $L^{-1/2}$ costs a constant by the same box comparison.
Thus the original tests of each transformed piece are bounded by a
constant times the auxiliary density before subdivision. If an
angular subdivision is needed for a cap of width $u$, split the set of packet centers into
boundedly many cells of side $c_1u$ with $c_1$ fixed and small, keeping
$u$ in \eqref{eq:change}. Choose the center of each change so that the
transformed cell lies in the interior of the original slope band.
The sums of the squared norms are controlled by the same coefficient
sum, with bounded multiplicity. All these operations are made before
applying the supremum. In particular an unrestricted subsum can
be treated by taking $u=1$ and $r=1$. At these scales the
change centered at the base origin has no frequency phase to
subtract. Its spatial map is bi-Lipschitz, and the transformed
region is covered by boundedly many unit boxes. Recentering
such a box at time zero in these coordinates multiplies the data by the base phase
as in \eqref{eq:change}. On a window of width $v$, subtract the linear part
of this phase and denote the remainder by $R_v$. In window
coordinates $\zeta$ we have $\partial_\zeta^\beta R_v=O_\beta(v^2)$.
Since $h\le v^2$, the product rule gives
$$
 \left|(h\partial_\zeta)^\beta e^{i R_v/h}\right|
 \lesssim_\beta \sum_{a=1}^{|\beta|} h^{|\beta|-a}v^{2a}
 \lesssim_\beta v^{2|\beta|}\quad (|\beta|\ge1).
$$
Apply \eqref{eq:moment} at position widths $v,v^2$, translating
each window separately. The resulting summable bound preserves
the upper density estimates up to a constant.

Use the atoms of \eqref{eq:packets} with $D=L$, writing $b_\lambda=h v_T$,
$e_\lambda=|c_\lambda|^2$ for the coefficients of $g$. The expansion
is isometric in analysis and contractive in synthesis for every subsum.
In normalized coordinates the spacing is $\delta,\delta^2$, and
\begin{equation}\label{eq:atom}
 |\cF_h^{-1}a_\lambda(y)|\lesssim_N\delta^{-(n+1)/2}
 (1+|(y-b_\lambda)'|/\delta+
            |\wh{\theta_\lambda}\cdot(y-b_\lambda)|/\delta^2)^{-N}.
\end{equation}
After multiplication by $e^{i\phi(z_0,\eta)/h}$ replace the center by
$b_\lambda-F_{z_0}(\theta_\lambda)$, since the residual phase has
bounded window derivatives. Wider smooth cutoffs are allowed.

Normalize $\cW_L(g)=1$. We have
\begin{equation}\label{eq:coeff}
 \sum_{\substack{|\theta_\lambda-\theta|\le Cv\\
               b_\lambda\in Q_{\theta,v}(y)}}e_\lambda
                                  \lesssim_C v^{n+1}.
\end{equation}
First insert a protective window of width $O_C(v)$ and divide the
physical input into translates of the test box. Its squared norm on
each is $O_C(v^{n+1})$. On the box with index $i$ relative to the
target box the analysis map to the indicated coefficients has norm
$O_N((1+|i|)^{-N})$. To see this use a coordinate of maximal separation.
Expand a power of the difference between its input box center and the
atom center as the sum of products of internal coordinates and powers
of the physical variable minus $b_\lambda$. Moving the latter factors
to frequency derivatives of the window costs $O(\delta)$ transversely
and $O(\delta^2+v\delta)$ in direction $\wh\theta$. After division by
$v,v^2$ respectively the resulting windows have bounded Bessel constants
by the same Fourier bases and bounded angular overlap. The expansion
gives the asserted decay. The vector triangle inequality over $i$
proves \eqref{eq:coeff}.

On the working box labels outside a large fixed position box contribute
$O_N(L^{-N})$ by \eqref{eq:atom}, \eqref{eq:coeff} and lattice counting,
and also $O_N(L^{-N})\|g\|_2$ by Cauchy--Schwarz. Their $p$th mass is
thus $O_N(L^{-N})\|g\|_2^2$. The retained coefficients have bounded
total energy and polynomial cardinality. Each subsum of the
retained labels has auxiliary density $L^{o(1)}$ at most, by discarding atoms outside an $L^\epsilon$
enlargement of each test with \eqref{eq:atom}, then using synthesis
contraction and \eqref{eq:coeff} inside. Take $\epsilon$ arbitrarily
small. These estimates give $s<\infty$ by the pointwise polynomial
bound and the fixed-time $L^2$ estimate. The latter follows by
integrating by parts in the frequency of the product kernel and using
the fixed-time inverse followed by Schur's test.

Suppose $s/a=B+G$ with $G>0$. On a sequence attaining $s$ we may
assume $\|g\|_2^2=L^{-r_0+o(1)}$, $0\le r_0<\infty$. Indeed if the
energy exceeded a fixed positive power, applying \eqref{eq:ext} to the
retained subsum would lose this power in the ratio. An arbitrarily
small negative power with unbounded exponent is excluded by
$\|U_Lg\|_\infty\lesssim L^{n/2}\|g\|_2$ and the fixed-time square bound.
We keep the original labels throughout, omitting the negligible tails.

\subsection{Joint rescaling of a strip and an angle}
Fix $0<\ell<1/10$. Take $L^{-\ell}\le u,r\le1$, caps $\tau$ of
width $u$ and strips $I$ of length $r$ with bounded overlap of
fixed enlargements $I^+$. For each pair choose any subset of its
angular labels, using each label at most $M_0$ times. Let $g_{\tau,I}$
be the resulting subsum. As in \eqref{eq:ext}, we restrict the
observations to a fixed bounded working box. The notation
$\int_{I^+}$ below also imposes this restriction on $(x,t)$. Only
strips whose enlargements meet the working box need be kept. Then
\begin{equation}\label{eq:joint}
 \sum_{\tau,I}\int_{I^+}|U_L g_{\tau,I}|^p dx\,d\nu
      \le L^{o(1)}(Lu^2)^s r^{s+\alpha-da} M_0\|g\|_2^2 .
\end{equation}
At each pair use \eqref{eq:change} at angle $\theta_0$, dividing the
new spatial coordinates into unit boxes. For each box choose its
preimage $z_b$ at the left endpoint as base point. Within that box
$|z-z_b|\lesssim r$ and the displacement at $\theta_0$ has widths
$ru,ru^2$. These bounds hold in the corresponding coordinates of
any angle in the cap by the mixed difference estimate and homogeneity.
Since $\delta\le ru$ and $\delta^2\le ru^2$, retain just the labels
with $b_\lambda-F_{z_b}(\theta_\lambda)$ in this box enlarged by
$L^\epsilon$. A label occurs in $O(L^{C_n\epsilon})$ boxes per pair.
Indeed its true position at the left endpoint is within
$O(L^\epsilon ru)$ of the base point by the inverse bound. Changing
the angle there to $\theta_0$ costs $O(L^\epsilon ru^2)$ in the short
coordinate. Hence its new box indices differ by $O(L^\epsilon)$.
The errors from \eqref{eq:atom} absorb polynomially many cells.
Divide an enlarged time strip, if necessary, into a bounded number
of intervals of length at most $r$, keeping the parameter $r$ and
using the left endpoint of each interval for its own change of
coordinates. On each such interval the spatial coordinates from
\eqref{eq:change}, formed first with any fixed origin, differ from
those formed at $z_b$ by a constant translation. Taking $z_b$ over
the center of the chosen unit cube thus places the observation in a
fixed unit spatial box and the transformed time in $[0,1]$. The
transformed phase vanishes at the new origin and is in the original
class by the composition identity. The time measure is rescaled on
the whole line before restricting the observation. This uses the
same constants in the supremum, and multiplies the total label
multiplicity by at most a fixed factor.

For each retained subsum $g_{\rm sub}$ take
$g_b(\xi)=u^{d/2} e^{iL\phi(z_b,M\xi)}g_{\rm sub}(M\xi)$.
The transformation is unitary and $L'=Lru^2$. In fact, with
$h'=1/L'$ and $f_b=\cF_h^{-1}(e^{i\phi(z_b,\cdot)/h}g_{\rm sub})$,
the substitution $\eta=M\xi$ gives
$$
  \cF_{h'}^{-1}g_b(y)=(r^nu^{n+1})^{1/2} f_b(ru^2 M^{-\top} y).
$$
Inserting a new window in the left side inserts the window composed
with $M^{-1}$ on the old frequency data. The same substitution with
the new phase gives the wave and Jacobian factors below. We next prove the bound
\begin{equation}\label{eq:resc-density}
                    \cW^+_{L'}(g_b)\le L^{O(\epsilon)}u^{n+1}r.
\end{equation}
A new test at $v\ge(L')^{-1/2}$ pulls back to angular width $uv$
and position widths $ruv,r(uv)^2$. Cover its angles by $O(r^{-d/2})$
caps of width $w=uv\sqrt r\ge\delta$. Rotating the short coordinate
to any of these centers costs $O((uv)(ruv))=O(w^2)$.
The transverse width is at most $w$. Replacing the center shift
$F_{z_b}(\theta_\lambda)$ by its value at the small cap center costs
$O(w),O(w^2)$ in the two coordinates. The translated atom itself has
widths at most $O(\delta),O(\delta^2+w\delta)$. Thus after discarding
tails by \eqref{eq:atom} each small cap requires one enlarged old
contact test. Apply the synthesis contraction once to all retained
labels, followed by \eqref{eq:coeff}. This bounds the energy by
$L^{O(\epsilon)}r^{-d/2}w^{n+1}=L^{O(\epsilon)}r u^{n+1}v^{n+1}$,
proving \eqref{eq:resc-density}.

The old wave modulus is $r^{-n/2}u^{-(n+1)/2}$ times the new one.
The spatial volume factor is comparable to $r^n u^{n+1}$ and the
time factor is $r^\alpha$. Applying \eqref{eq:ext} gives the product
$$
 r^{-na+\alpha}u^{-(n+1)a}(Lru^2)^{s+o(1)}
                      (L^{O(\epsilon)}r u^{n+1})^a .
$$
The total squared input norm is at most
$L^{O(\epsilon)}M_0\|g\|_2^2$. Letting $\epsilon$ decrease proves
\eqref{eq:joint}.

\subsection{Deletion of time strips and selection of directions}
Use $D=2^{\lfloor(\log_2 L)/2\rfloor}$ for the coarse grid.
Thus $D\sim\sqrt L$ and $\log_LD=1/2+o(1)$.
Let $a_1=2\alpha/m$, $p_1=2+2a_1$. Choose a height
$|U_Lg|^2=L^{\gamma+o(1)}$ carrying $p$th mass $L^{s-r_0+o(1)}$
by dyadic selection as in \eqref{eq:cone-record}. Write
$$
 t=a\gamma-s,\quad T=t/\alpha,\quad \gamma=B+G+KT.
$$
The fixed-time square estimate gives $T\ge0$. Take nested record cells
$Z$ of dyadic side comparable to $L^{-1+3\ell}$ with parents $X$
of side $D^{-1}$. Fix in each $X$ of positive height-level mass a point of the original
height set whose time is in $\supp\nu$, using this representative
for the coarse ray law under every rule. It has the same time
prefixes as $X$, and replacing the cell center by this point costs
$O(D^{-1})$ in the incidence estimates. We choose our fixed
working region to contain the enlarged records as well.
Regularize the height-level masses on the cells and their prefixes.
Let the numbers of records and parents be $L^{h_0+o(1)}$ and
$L^{H+o(1)}$. The portions $Y_Z$ of the height set satisfy
\begin{equation}\label{eq:high}
 \int_{Y_Z}|U_Lg|^p dx\,d\nu=L^{s-r_0-h_0+o(1)},\quad
 h_0\ge n+\alpha-r_0-\gamma-t-O(\ell),
\end{equation}
by the volume upper bound on each cell. Keep these original records
common to the following choices of forbidden strips.

Fix a finite list of rational $0<v\le\delta_0=\ell/2$ and
$0<\gamma_0<\min(\alpha,aG)$. A rule forbids for each original label
at most $\lfloor D^{\gamma_0 v}\rfloor$ time intervals of length $D^{-v}$
at each listed depth. Assign overlapping prohibitions to the first
forbidden ancestor. All intervals in a rule are aligned cells, so each record is
inside a unique cell at each listed depth. This is enforced by
rounding all depths in the same binary tree. In \eqref{eq:initial}
an arbitrary interval is then covered by a bounded number of cells.
At any angular scale $L^{-\ell}\le u\le1$ the
sum over caps and strips of the $p$th masses of their removed waves
on enlarged strips is at most
\begin{equation}\label{eq:delete}
        (Lu^2)^{s+o(1)} L^{-r_0} D^{-v(aG-\gamma_0)}
\end{equation}
at this depth, by \eqref{eq:joint} and $s+\alpha-da=aG$.
At $u=1$ discard the points where the removed sum exceeds half of
the original modulus and the records losing more than half their mass.
The discarded fraction tends to zero. For each retained record the
remaining angular waves are original subsums minus the forbidden
subsums in its own strips. On an enlarged record keep this choice
fixed throughout the integral. Enlarged strips still have bounded
overlap at each depth, so \eqref{eq:delete} controls the subtractions
even in these enlarged integrals.

Choose $j<c<\min(d,2s/a-b)$, possible since $2B=j+b$.
Call a leaf of width $L^{-\ell}$ good if the remaining leaf wave on
the retained $Y_Z$ has $L^p$ norm at least $c_0 L^{-d\ell}$ times
the original norm there. With small $c_0$ the total bad contribution
is less than one quarter of the original norm. Suppose the good leaves
can be covered by ancestors with sum of widths to the power $c$
less than $L^{-\iota\ell}$, $\iota>0$. Take a cover without nested
members. At width $u$ there are at most $u^{-c}$ members and
$u\le L^{-\iota\ell/c}$. The wave from the covered leaves, including
any bad leaves in the cover, has norm bounded below by a fixed fraction
of the original. Apply \eqref{eq:local-dec} to each width in each
record and use discrete H\"older at cost $u^{-ca}$ in the $p$th
power. At a fixed width, bound each selected subsum on an enlarged
record by the original cap wave and the subtractions indexed by
the forbidden ancestors of that record. For the original waves
sum first over records, using bounded overlap of their enlargements.
For a subtraction at fixed depth and strip, sum over the records
of that strip. Their enlargements have bounded overlap inside its
fixed enlargement. Thus \eqref{eq:joint} with $r=1$ and
\eqref{eq:delete} count each subtracted wave only at the strip
level. Relative to the original mass the resulting bound is
$$
 L^{o(1)}\max_{L^{-\ell}\le u\le L^{-\iota\ell/c}}
                                      u^{2s-a(b+c)} .
$$
Here the logarithmic number of levels and polynomial data in the
rapid errors are harmless, and the common factor $(2\pi h)^{-n/2}$
is restored on both sides of \eqref{eq:local-dec}. This bound tends
to zero. On all remaining records the minimum covering cost is at
least $L^{-\iota\ell}$. Assign zero capacity to bad leaves, width
to power $c$ to good ones and to each parent the minimum of its cost
and the sum of its children's capacities. Induction identifies the
root capacity with the least cover cost. Distribute its mass down
the tree within these capacities and normalize. Sending $\iota$ to
zero diagonally gives conditional prefix masses at most
$L^{-cw+o(1)}$ for all fixed depths $0<w\le\ell$.

Let $\omega$ record the chosen leaf and finest listed time strip,
so $H(\omega)=O(\ell)$ in units $\log L$. Given $\omega$ the subsum
$F_\omega$ of $U_Lg$ is fixed. By H\"older, the good leaf bound
and the height level give
\begin{equation}\label{eq:strong-height}
 \int_{Y_Z}|F_\omega|^{p_1}dx\,d\nu
       \ge L^{s-r_0-h_0+(a_1-a)\gamma-O(\ell)-o(1)} .
\end{equation}
There is also a witness with $|F_\omega|^2\ge L^{\gamma-O(\ell)-o(1)}$.
Start with the uniform law on the surviving records followed by this
angular choice. Regularize jointly, preserving the old prefixes and
their probability upper bounds. In particular each $Z$ and each $X$
have probabilities at most $L^{-h_0+o(1)}$ and $L^{-H+o(1)}$.

\subsection{Two choices of the original label}
Take small $\xi>0$ and $0<\kappa<\min(\xi/4,\ell)$. In the subsum at $X,\omega$
let $G^+$ be the total energy of labels with
$|F_{z_X}(\Theta)-b_\Lambda|\le L^{-1/2+\xi}$ at the parent center.
Select a dyadic level $G^+=L^{-e+o(1)}$ of subpower probability.
The witness and \eqref{eq:atom} give a polynomial lower cutoff.
After this restriction regularize the surviving law once more.
For each finite list include the record cells, the entire leaf and
strip mark, the displacements, child time and scalar codes and all
their joint observations. The old record exponents survive. To
see the pointwise angular bound after the energy selection, one
may first delete records retaining less than a subpower fraction
of their conditional mass. If the selected class has mass $\tau_{\rm sel}$,
the records retaining less than $\tau_{\rm sel}/2$ together carry at most
$\tau_{\rm sel}/2$ of that mass. On the remaining records the angle bound
loses at most $2/\tau_{\rm sel}$, and subsequent fiber deletion has the
same subpower cost. Equivalently one can include the record itself
in every regularization from the start and enforce this deletion
relative to the original record law.
Write
$$
 \tau=e-H+\alpha/2-r_0,\quad x=\tau/\alpha .
$$
At fixed parent time each label occurs in $O(L^{n\xi})$ possible
space cells by the inverse bound. Its leaf is fixed and the parent
time determines the strip. Thus the sum of energies over these pairs
is at most $L^{\alpha/2-r_0+O(\xi)}$, while there are at least
$L^{H-o(1)}$ pairs. Hence $x\ge-O_\alpha(\xi)$.

Let $M(Z,\omega)$ sum $w_\Lambda=L^{(n+1)/2}e_\Lambda$ over labels
of the subsum incident anywhere in the record at the threshold of
\eqref{eq:weighted}. They belong to the $G^+$ list by the parent
size and $\kappa<\xi/4$. The power in $w_\Lambda$ follows by multiplying
the squared weights of \eqref{eq:packets} by $L^n$ for the unitary
normalization, with fixed constants suppressed. The witness and the
tails in \eqref{eq:packet-tail} give $M\ge L^{-C}$ on the selected
records, so $B_1$ may be chosen large enough to absorb the floor.
Apply \eqref{eq:weighted} at $p_1$ separately for each $\omega$,
using $L^{-\alpha}$ for the time and $L^{-n}$ for the space conversion.
Replacing the pointwise incidence sum by the larger record sum gives
$$
 \sum_{Z,\omega}\int_{Y_Z}|F_\omega|^{p_1} M(Z,\omega)^{-a_1}dx\,d\nu
                      \le L^{ba_1/2-r_0+O(\ell)+o(1)} .
$$
Indeed taking $D=L$ in \eqref{eq:weighted} contributes
$L^{n(1+a_1)}$ from the numerator, $L^{-na_1}$ from the weight
and $L^{-n-\alpha}$ from the variables and the time mass. Their
product $L^{-\alpha}$ cancels the time factor on the right.
The floor in these units is $L^{n-B_1}$ times the subsum energy.
Choose $B_1$ so that this is at most $M(Z,\omega)$ on every
selected record, which permits the replacement up to a fixed factor.
Here the total energy over $\omega$ is at most $L^{-r_0+O(\ell)}$
by the number of strips. Combine \eqref{eq:strong-height} with the
record probability bound and Jensen's inequality for $M^{-a_1}$.
Indeed the probability of each pair $(Z,\omega)$ is bounded by
the probability of $Z$, so
$$
\begin{aligned}
 L^{-a_1\E\log_L M}
 &\le\E M^{-a_1}\\
 &\le L^{-h_0+o(1)}
     L^{-s+r_0+h_0-(a_1-a)\gamma+O(\ell)+o(1)}
     L^{ba_1/2-r_0+O(\ell)+o(1)} .
\end{aligned}
$$
Since $s+(a_1-a)\gamma=a_1\gamma-t$,
\begin{equation}\label{eq:mass-lower}
 \mathfrak m:=\lim\E\log_L M\ge
                    \gamma-b/2-mT/2-O_\alpha(\ell).
\end{equation}

Sample $\Lambda_f$ within $M$ proportionally to $w_\Lambda$.
As a comparison law given $X,\omega$ use the normalized energies
in $G^+$. The average relative entropy to this law equals the
conditional mutual information plus a nonnegative relative entropy.
For a fixed record the ratio of the two conditional probabilities
on the fine list is exactly $L^{(n+1)/2}G^+/M$.
In particular no count of the labels of very small individual
energy is needed.
Thus
\begin{equation}\label{eq:fine-info}
 I(Z;\Lambda_f\mid X,\omega)\le(n+1)/2-e-\mathfrak m .
\end{equation}
Separately sample $\Lambda_c$ directly from the comparison law.
Neither sampling changes the marginal of $(Z,\omega)$.

\subsection{From the fine grid to the ray inequality}
Use the $G^+$ list for the data in each parent. It has squared norm
at most $G^+$ by synthesis contraction. Other atoms of the same
subsum have arbitrarily small tails there. Subdivide from depth
$1/2$ to $1-4\ell$ in equal steps $l<\ell$, with base $L$.
Use \eqref{eq:logmass} conditional on $\omega$. The displacement
entropies sum to at most $-e+n-\gamma+O(\ell)$ by the initial
energy and the witness. Since the record entropy increment conditional
on the leaf is at least $h_0-H-O(\ell)$, and displacement and child
time recover the child, the notation of \eqref{eq:scalar-mass} gives
\begin{equation}\label{eq:below}
 \sum_v l b_v\ge h_0-H-n+\gamma+e-O(\ell)
                       \ge\alpha/2-t+\tau-O(\ell).
\end{equation}
The time tree also gives $x\le T+O_\alpha(\ell)$.

Write $\Theta$ for the actual angle of $\Lambda_f$, $\omega_0$ for
the leaf center, and $\Delta z=z_{v+l}-z_v$. The incidence point
and the child representative are at distance $O(L^{-v-l})$.
Consequently
$$
 \wh\Theta\cdot b_{\Lambda_f}-\phi(z_v,\wh\Theta)
 =\partial_z\phi(z_v,\wh{\omega_0})\cdot\Delta z
 +O(L^{-v-l}+L^{-1+\kappa}+L^{-2v}+L^{-v-\ell}).
$$
All four errors are $O(L^{-v-l})$ on these steps. The left side is
known given $Z_v,\omega,\Lambda_f$ and the right side determines
the scalar cell $S_v$ up to bounded multiplicity. In particular the
constant term has retained the actual angle. Since $S_v$ is a
function of $Z_{v+l},Z_v,\omega$, data processing gives
$$
 I_L(Z_{v+l};\Lambda_f\mid Z_v,\omega)
 \ge H_L(S_v\mid Z_v,\omega)-O(1/\log L).
$$
Sum at fixed subdivision, use the chain rule, and then apply
\eqref{eq:release} to replace $\omega$ in the scalar entropies by
$\Omega_l$ at total cost at most $H(\omega)=O(\ell)$.
Since $c>j$, \eqref{eq:scalar-mass} and \eqref{eq:below} give
$$
          I(Z;\Lambda_f\mid X,\omega)\ge1/2-T+x-O_\alpha(\ell).
$$
Comparing with \eqref{eq:mass-lower} and \eqref{eq:fine-info}, and
using $n-j=k+1$, gives
\begin{equation}\label{eq:upper-e}
                  2e\le k+1-2x-2G-(k-2)T+O_\alpha(\ell).
\end{equation}

In base $D\sim\sqrt L$ each rule has a coarse law with
$$
 \Prob(X=X_0)\le D^{-2H+o(1)},\quad
 \Prob(X=X_0,\Lambda_c=\lambda)
                   \le D^{-2H+2e+o(1)}e_\lambda .
$$
Use the largest selected exponent $e_*$ among the rules and the
corresponding $x_*$. The bounds including \eqref{eq:upper-e} hold
uniformly in the following sense. Fix finitely many depths and an
error tolerance. If along arbitrarily large frequencies some rule
had no suitable law, choose one failing rule at each such frequency.
All preceding bounds are uniform in the forbidden sets, so the same
subsequence construction gives a suitable law, a contradiction.
We may therefore increase the list and decrease tolerances, including
$\xi,\kappa$, diagonally. More precisely, first fix rational $\ell$,
the finite depth list, $\xi,\kappa$ as above and a tolerance
$\epsilon>0$. For every sufficiently large frequency in the sequence
choose one law for each rule satisfying the two displayed pointwise
bounds at tolerance $\epsilon$, supported on the allowed pairs from
the $G^+$ lists. Require its finite energy exponent
$e_{\mathcal R}$ to satisfy
$$
  2e_{\mathcal R}+
   2(e_{\mathcal R}-H+\alpha/2-r_0)/\alpha
 \le k+1-2G-(k-2)T+C_\alpha\ell+\epsilon .
$$
The constant multiplying $\ell$ comes from the terminal entropy
loss, strip count and leaf size, all fixed independently of the
rule. A fixed finite number of listed levels only contributes
$o(1)$ at this stage. This condition is increasing on the left in
$e_{\mathcal R}$. The largest exponent therefore works in both
pointwise bounds and still satisfies this condition. Pass to a
convergent subsequence of these maxima after forming the finite
mixtures. The original exponents $h_0,H,r_0,\gamma$
were fixed before the rule.
Only linear probability bounds pass to the mixture. We compute
its entropies afresh. In particular no equality between its mutual
information and an average of mutual informations is used.

At finite frequency let $N_v=\lfloor D^{\gamma_0 v}\rfloor$ and for
each law form the array
$$
 \Prob(\Lambda_c=\lambda,T_v=I)-\Prob(\Lambda_c=\lambda)/(1+N_v).
$$
Each row is indexed by the original unmerged label and one depth.
The time cell of the selected record is the same as that of its
coarse parent at each listed depth. Hence a rule gives zero joint
mass on every entry it forbids. The convex hull of these arrays
meets the closed negative orthant.
Otherwise strict separation gives a nonnegative separating array.
Forbid in each row $(\lambda,v)$ the $N_v$ largest entries, or the
entire row if shorter. Each remaining entry is at most the row sum
divided by $1+N_v$. The law of this rule has nonpositive pairing,
contradicting separation. Thus a mixture gives \eqref{eq:initial}
at the listed depths, hence at all required depths by approximation
from below. The incidence error is $D^{-1+o(1)}$ and the weights
$e_\lambda$ satisfy \eqref{eq:contact} by \eqref{eq:coeff}.
To see that the two pointwise bounds survive this operation,
replace $e_{\mathcal R}$ by its maximum before taking convex
combinations. The incidence and contact conditions use the same
original label set and the same reference weights for every rule.
The time estimate is conditional on each such label with positive
mass because the separating inequalities use its own marginal.

Now $H(X)=2H$ in base $D$ by the marginal bound and the original
count. The joint bound yields
$$
 P(1)+R=H(X)+\lim\E\log_D\frac{\Prob(X,\Lambda_c)}{e_{\Lambda_c}}
       \le2e_*,\quad
 \alpha A(1)\ge2H-2e_*+2r_0=\alpha(1-2x_*) ,
$$
since $R\ge2r_0$ by the total reference mass. Proposition~\ref{prop:rays}
and \eqref{eq:upper-e} give
$$
 k+1-2x_*\le k+A(1)\le 2e_*
                  \le k+1-2x_*-2G-(k-2)T+O_\alpha(\ell).
$$
For $n\ge4$ we have $k\ge2$, so letting $\ell$ decrease contradicts
$G>0$. In particular the height coefficient vanishes when $n=4$.

\subsection{Two records on a single packet in odd dimensions}
For $n=2k+1\ge3$ the following comparison also covers $k=1$.
Use base $L$ throughout. In the original records of \eqref{eq:high}
say that a label hits $Z$ if at a common point $z$ of $Z$,
\begin{equation}\label{eq:hit}
 |F_z(\Theta)-b_\Lambda|\lesssim L^{-1/2+\xi},\quad
 |\phi(z,\wh\Theta)-\wh\Theta\cdot b_\Lambda|\lesssim L^{-1+\xi}.
\end{equation}
Before angular selection, use strips of width $L^{-\zeta+o(1)}$
with $0<\zeta\ll\ell$, and forbid for each label its most frequently
hit strip and its two neighbors. These three prohibitions are allowed
by \eqref{eq:delete} at $v=2\zeta$. Take $0<\kappa<\xi\ll\ell$.
Use all remaining hits in the chosen leaf for $M$.
This enlarges the list in \eqref{eq:mass-lower}, which therefore
remains valid without selection of a $G^+$ level.

Sample $\Lambda$ by $w_\Lambda/M$ at $(Z,\omega)$. Let $d_\Lambda$
count hits among all original records. Since $w_\Lambda\lesssim1$
by \eqref{eq:coeff}, $H(\Lambda\mid Z,\omega)\ge\mathfrak m$.
Moreover,
$$
 \E(M/d_\Lambda)
 \le L^{-h_0+o(1)}\sum_{d_\Lambda>0}w_\Lambda
 \le L^{(n+1)/2-r_0-h_0+o(1)} .
$$
Indeed each original hit contributes at most once after averaging
the conditional probabilities of the leaf choices. Given the label,
choose $Z'$ uniformly among its original hits in the most frequently
hit strip. Their number is at least $d_\Lambda L^{-\zeta-o(1)}$,
and the time separation is at least a constant times $L^{-\zeta}$.
Jensen's inequality applied to $M/d_\Lambda$ gives
$$
 H(Z'\mid Z,\omega,\Lambda)\ge h_0+\mathfrak m+r_0-(n+1)/2-\zeta .
$$

For two fixed record centers the allowed slopes lie in a ball of
radius $O(L^{-1/2+\xi+\zeta})$. To verify the lower Lipschitz
bound, let $x(s,\theta)$ solve the ray equation from the first
center at time $t$, and let $J=\partial_\theta x$. Then
$\dot J=V_x J+V_\theta$ and $J(t)=0$. Write the model quadratic
form as $\theta^\top A_0\theta/2$. With chart error $\epsilon_0$,
$V_x=O(\epsilon_0)$ and the first $d$ rows of $V_\theta$ are
$-A_0+O(\epsilon_0)$. Integration on the bounded time interval gives
$$
 J_{\rm trans}(t')=-(t'-t)A_0+O(\epsilon_0|t'-t|).
$$
Integrate this estimate on the line segment between the two slopes
in the enlarged patch. For small fixed $\epsilon_0$ the least
singular value of $A_0$ gives a lower bound by a constant times
$|t'-t|$ times the slope separation. For each compatible slope the
endpoint is within $O(L^{-1/2+\xi})$ of the second center by the
two incidence tests and the fixed-time inverse. Since $|t'-t|
\gtrsim L^{-\zeta}$, this gives the asserted radius.
At each allowed slope there are $O(L^{d\xi})$
transverse position cells and $O(L^{3\ell+\xi})$ short cells by
\eqref{eq:hit}. Consequently $H(\Lambda\mid Z,Z',\omega)
\lesssim_n\ell+\xi+\zeta$. Expanding the joint entropy of $(\Lambda,Z')$
given $(Z,\omega)$ in both orders and using $H(Z')\le h_0$ yields
\begin{equation}\label{eq:two-upper}
 I(Z;Z')\le(n+1)/2-r_0-2\mathfrak m+O_n(\ell+\xi+\zeta).
\end{equation}

Consider a step $v$ to $v+l$ with $l\le\ell$, $v>l+3\zeta$ and
$v+l\le1-5\ell$. Given $Z_v,Z'$ choose any compatible slope
$\theta_0$. Its distance to the actual slope $\theta$ is
$O(L^{-v+\zeta}+L^{-1/2+\xi+\zeta})$ by the same flow bound.
For $\Delta(\eta)=\phi(z,\eta)-\phi(z',\eta)$ at the record centers
we have $|\Delta(\wh\theta)|\lesssim L^{-1+3\ell+\xi}$ and
$|\partial_\eta\Delta(\wh\theta)|\lesssim L^{-1/2+\xi}$.
Taylor's formula yields
$$
 |\Delta(\wh{\theta_0})|\lesssim
 L^{-1+3\ell+\xi}+L^{-2v+2\zeta}+L^{-1+2\xi+2\zeta}
                                      \lesssim L^{-v-l}.
$$
Expand the first point about the parent center. The constant term
uses $\theta_0$. Only in the linear part can one replace the slope by
the representative of $\Omega_l$, with error $O(L^{-v-l})$.
Thus $Z_v,Z',\Omega_l$ determine the normal scalar $S_v$ to bounded
multiplicity. At finite resolution both conditional entropies
$$
 H_L(S_v\mid Z_v,\Omega_l,Z'),\quad
 H_L(S_v\mid Z_v,\Omega_l,Z_{v+l})
$$
are $O(1/\log L)$. For the second bound use the phase difference
with the representative of $\Omega_l$, whose error is $O(L^{-v-l})$.
Inserting $S_v$ in the mutual information chain therefore gives
$$
 I_L(Z_{v+l};Z'\mid Z_v,\Omega_l)
 \ge H_L(S_v\mid Z_v,\Omega_l)-O(1/\log L).
$$
Sum over the retained steps, using nonnegativity on the omitted
steps. Finally $I_L(Z;Z'\mid\Omega_l)\le I_L(Z;Z')+H_L(\Omega_l)$
and $H_L(\Omega_l)\le dl+O(1/\log L)$. The subdivision is fixed
when the errors in bits are removed. Hence
$$
 I(Z;Z')\ge\sum_v H(S_v\mid Z_v,\Omega_l)-O(\ell).
$$
Use \eqref{eq:logmass} for the entire chosen subsum, whose energy
is at most $L^{-r_0+o(1)}$ and whose terminal energy is at least
$L^{\gamma-n-O(\ell)-o(1)}$. Neither sampling changed its record law.
From \eqref{eq:high} the time entropies satisfy
$\sum l b_v\ge h_0+r_0+\gamma-n-O(\ell)\ge\alpha-t-O(\ell)$,
including the cost of omitting the short end intervals. By
\eqref{eq:scalar-mass}, $I(Z;Z')\ge1-T-O_\alpha(\ell)$.
Combining this with \eqref{eq:mass-lower} and \eqref{eq:two-upper}
and sending the errors to zero gives
$$
 1-T\le(n+1)/2-r_0-2\gamma+b+mT=1-r_0-2G-kT .
$$
This contradicts $G>0$ even for $k=1$. We have therefore obtained
\begin{equation}\label{eq:critical-density}
 \int |U_Lg|^{p_*}dx\,d\nu
        \epsloss L^{aB+\ve}\cW_L(g)^a\|g\|_2^2,\quad n\ge3 .
\end{equation}

\section{Spatial dimension two}\label{sec:plane}
\subsection{Observations above the wavelength}
Here $n=2$, $d=1$, $a=\alpha$, $q=1+a$ and $p=2q$. The observation
mesh $\delta=1/D$ is dyadic and $0<h\le\delta$. Use an arbitrary
subtree of the time tree on $[0,1)$ with one common representative
per final time interval. At each such time use any subset of the
spatial $\delta$-cubes in a fixed box, with one point in each.
For a smooth partition of unity $\psi_{\theta,u}$ at angular scale
$u$ and a tiling by boxes $P$ of widths $u,u^2$ in the coordinates
$(y',\wh\theta\cdot y)$ let
\begin{equation}\label{eq:plane-in}
\begin{aligned}
 e_{\theta,P}(g)&=\int_P|\cF_h^{-1}(\psi_{\theta,u}g)|^2\dd y,\\
 \cA(g)&=\sum_{\max(\sqrt h,\delta)\le u\le1}
                  u^{-(n+1)a}\sum_{\theta,P}e_{\theta,P}(g)^q,\\
 E_\delta(z;g)&=\int_{|y|\le\delta}
            |\cF_h^{-1}(e^{i\phi(z,\cdot)/h}g)(y)|^2\dd y .
\end{aligned}
\end{equation}
Take dyadic angular widths, with a fixed small factor in the supports
to leave a margin after rescaling. Let
\begin{equation}\label{eq:plane-ext}
 \mathcal S(D)=\sup\frac{\sum_z\delta^{-na} E_\delta(z;g)^q}{\cA(g)},
 \quad P_*=\limsup\log_D\max(1,\mathcal S(D)).
\end{equation}
The supremum ranges over nonzero data, the choices above, normalized charts and $h$.
We will show $P_*\le\alpha$.

Fixed enlargements, translations of the tiling and changes by bounded
factors in the lower angular cutoff cost constants, provided that
the modified lower cutoff is at most one. Indeed neighboring
angles at distance $O(u)$ have comparable boxes. The projection
kernels have widths $h/u,h\le u,u^2$, respectively, so summing the
partition and applying discrete Young gives the comparison. Changes
by a factor $A\ge1$ cost at most $A^C$ by covering and a fixed number
of kernel bounds. We use nonnegative smooth partitions satisfying
the uniform derivative and center-count conventions in
Section~\ref{sec:intro}. Thus even the fixed enlarged caps have
bounded overlap and there are $O(u^{-d})$ windows. The supremum in
\eqref{eq:plane-ext} keeps the chart bounds, the size of the working
box, the tree constant, the number of centers per $u$-ball, the
support enlargement factors and all scaled derivative bounds fixed.
A ball in the numerator enlarged by $A$ is covered
by $O(A^n)$ translates, corresponding to linear modulations of the
data. Their input costs are bounded by the translation comparison.
We describe how to apply the same supremum on a fixed enlarged
frequency band, including the band used after localization below.
With a finite smooth subdivision, write $\eta=\gamma M\xi$ on each
piece, using $u=r=1$ and $z_*=0$ in \eqref{eq:change}. Here $\gamma$
and $\gamma^{-1}$ are bounded. The slope translation and the radial
dilation take the piece into the original band. For its data $g_1$
let $g_2(\xi)=\gamma^{n/2}g_1(\gamma M\xi)$ and $h'=h/\gamma$.
The new inverse transform at $M^\top y$ is the old one at $y$,
also with the respective phases inserted. This follows by
substitution and $\phi(0,\eta)=0$. The change sends old position
boxes to boxes of the same widths at the translated slopes. Hence
the preceding comparison controls the new input functional by the
old one. We use a full partition on the enlarged band for this
comparison, including at the boundary of the original band.

If the transformed observation region leaves the fixed spatial
box, cover it by boundedly many unit boxes. For each, translate
its center to zero by a further change with $r=u=1$, $\omega=0$
and reference time zero. Indeed after the first change
$F_{(x,t)}(0)=x$ in the new coordinates. This further change only
multiplies the data by the compensating base phase. On a window
of width $v$ the phase, after subtraction of its linear part,
has window derivatives $O(v^2)$ since the centers remain bounded.
As $h'\le v^2$, \eqref{eq:moment} and translation of the tiling
bound the input functional by a constant times its previous
value. Neither change alters time.

For sufficiently small $\delta$ take the smallest dyadic mesh $\delta'\ge\max(h',\delta)$.
Then $\delta'\sim\delta$. The fixed-time change in space is
bi-Lipschitz, so each new spatial cell contains boundedly many
records per old time. Split the records first by the rank of the
old time within each new time cell, then by spatial multiplicity.
Each resulting list has one common time per occupied interval.
Its tree is contained in a truncation of the old tree. Neither
the tree constant nor the number of times increases. Cover the
transformed observation balls by a bounded number of balls at
the new mesh. These comparisons thus also apply when the number
of times is constrained.

At unit angular scale the input
controls the energy on every unit position box. On the working box
the frequency gradient of the phase is bounded, since the phase is
centered at the origin. Thus \eqref{eq:moment} at scale one gives
$E_\delta\lesssim\cA(g)^{1/q}$. The polynomial number of records
implies $P_*<\infty$.

Assume $P_*>\alpha$. Among sequences attaining this exponent minimize
the limiting exponent $\beta_*$ of the number of occupied time cells,
by diagonal selection as in Section~\ref{sec:linear}.
For every $\varkappa>0$ there is $\rho(\varkappa)>0$ such that
\begin{equation}\label{eq:time-gap}
 \mathcal S_{\#\mathrm{times}\le J^{\beta_*-\varkappa}}(J)
                       \le J^{P_*-\rho(\varkappa)}
\end{equation}
for all sufficiently large dyadic $J$. Failure would give an attaining
sequence with fewer times. A bounded scale change or subpower multiplicity
is allowed after decreasing $\varkappa$.

For $r\ge\delta$ define the local functional at a parent center $z$ by
\begin{equation}\label{eq:plane-local}
\begin{aligned}
 g_z&=e^{i\phi(z,\cdot)/h}g,\quad m_r=\max(\sqrt{h/r},\delta/r),\\
 \cA_r(z;g)&=\sum_{m_r\le u\le1}(r^n u^{n+1})^{-a}
 \sum_{\theta,P:\,P\cap B(0,rA_0)\ne\varnothing}
          \left(\int_P|\cF_h^{-1}(\psi_{\theta,u}g_z)|^2\dd y\right)^q .
\end{aligned}
\end{equation}
Now $P$ has widths $ru,ru^2$. For each finite partition use
$A_0=D^{C_i\epsilon}$ at level $i$, with the constants decreasing
so that successive enlargements leave a factor at least $D^\epsilon$
and space for the intervening cutoffs. At the root take all boxes,
$z=0$. First fix all scales and constants, then let $\epsilon$ tend
to zero diagonally. Below $D^{o(1)}$ allows such losses. Error bounds
are independent of $h^{-1}$ even when it exceeds every power of $D$.
We use dyadic angular widths and may round the depths of a fixed
partition to even binary levels, so the ratios $J$ in the steps
below are powers of four. We take the representative times of
intermediate cells to be their left endpoints. In a recursive call
at a parent, rescale from its left endpoint. The new time cells
are descendants on the original grid, and the descendant constant
in the supremum stays unchanged.

We detail the localization convention. After subtracting the linear
translation, a phase with window derivatives $O_N(A_0ru^2)$ gives
\eqref{eq:moment} in boxes $ru,ru^2$ since $h\le ru^2$. The same
applies to smooth projections. Initially normalize $\cA(g)=1$,
multiply the physical input by a smooth cutoff to radius $D^\epsilon$
and reproject on a slightly enlarged compact chart. The unit tests
give squared norm $O(D^{n\epsilon})$ for the result and summation of
the unit-scale tails in \eqref{eq:moment} gives errors $O_N(D^{-N})$
in the observed square roots. To control reanalysis, expand at each
old angular scale. For adjacent windows use the position estimate
and bounded overlap. For separated windows the frequency kernel of
the cutoff is bounded by
$$
 C_M(D^\epsilon/h)^n(1+D^\epsilon|w|/h)^{-M},\quad |w|\gtrsim u .
$$
Insert a protective multiplier after the old projection before splitting
into unit position boxes. Outside twice the cutoff radius sum the unit
position tails. Inside use the polynomial energy bound and the displayed
kernel between the two frequency projections. Since $u\ge\sqrt h$
the error is smaller than any power of $D^{-1}$ after summing the
polynomially many windows. The inverse volumes are polynomial in $D$.
We thus retain the attaining lower bound with
$\|g\|_2^2+\cA(g)\le D^{o(1)}$. For local data use the same argument
at radius $r D^{C'\epsilon}$ between the required child region and
the parent enlargement. For example, for a cutoff at radius
$R=rD^{C'\epsilon}$ both Schur integrals between separated
windows are bounded by
$$
 C_M\int_{|w|\gtrsim u}(R/h)^n(1+R|w|/h)^{-M}\dd w
 \lesssim_M (1+Ru/h)^{n-M}.
$$
Since $h\le ru^2$, we have $Ru/h\ge D^{C'\epsilon}/u$.
The number of windows and the inverse box volumes are polynomial
in $D$ since $u\ge\delta/r$, so the tail is negligible uniformly
in $h$. We recompute the functional of the localized data.
To make the order of these
operations precise, first take the supremum in \eqref{eq:plane-ext}
on the original class. The cutoff of an attaining input is used
only to preserve a lower bound for the numerator with controlled
input functional. In \eqref{eq:plane-all} below the supremum at $J$
is applied to individually recentered and cut off data. The frequency
margin comparison preceding \eqref{eq:plane-local} costs a fixed factor
and at most a bounded change of $J$ at this application. It does not
enter the definition of $\beta_*$. The lower bound after removing
unused times remains an attaining one on the original class by taking
the same records of the original input, since the cutoff changes
their square roots by arbitrary negative powers. In particular the
time count cannot be reduced by a fixed power via this localization.

\subsection{All children and children separated by displacement}
For $r'=r/J\ge\delta$, dyadic $J=D^{l+o(1)}$ at fixed $l>0$,
\begin{equation}\label{eq:plane-all}
 \sum_{z'\ {\rm child}}\cA_{r'}(z';g)
       \le D^{o(1)}J^{P_*}\cA_r(z;g)+O_N(D^{-N}).
\end{equation}
Fix a child angular scale $u\ge m_{r'}$ and center $\omega$. Use
\eqref{eq:change} at $r,u$, so $h'=h/(ru^2)\le1/J$ and the new
observation mesh is $1/J$. Group by unit cubes of
$X=(ru^2)^{-1}M^\top(F_{(x,t)}(\omega)-F_z(\omega))$.
At each cube use as base point $z_b$ the preimage of its center at
the parent's left time endpoint. The data become
$$
 g_b(\xi)=u^{d/2}e^{i\phi(z_b,M\xi)/h}
                         \psi_{\omega,u}(M\xi)g(M\xi).
$$
For a child position box centered at $y$ solve at the child time
$F_{z_*}(\omega)=F_{z'}(\omega)+y$.
Then $|z_*-z'|\lesssim r'D^{O(\epsilon)}$. The phase difference
minus $y\cdot\eta$ has window derivatives $O_m(r'D^{O(\epsilon)}u^2)$.
The position estimate moves the box to zero at $z_*$ with a
$D^{O(\epsilon)}$ enlargement and rapid tails. Its new widths are
isotropic of order $1/J$ before enlargement, and energy is unchanged.
For example, in the new variables the Fourier argument corresponding
to an old position offset $y_1$ about the moved center is
$M^\top y_1/(ru^2)$. The two components are
$y'_1/(ru)$ and $\wh\omega\cdot y_1/(ru^2)$.
Thus a box of widths $r'u,r'u^2$ gives side $1/J$ in both
coordinates. Group using $X(z_*)$. At a given time two points in the same new
cell have original spatial separation $O(r'u)$, so there are only
$D^{O(\epsilon)}$ choices of $z'$. Given $z'$, the cell constrains
$M^\top y/(ru^2)$ to a box of side $O(1/J)$, giving bounded multiplicity.
Separate the records by index, keeping the common time representatives.

Apply \eqref{eq:plane-ext} on each unit group after the position cutoff
just described in the new variables. For this angle the bound is
$$
 D^{o(1)}J^{P_*}(r^n u^{n+1})^{-a}\sum_b\cA(g_b^{\rm loc})
$$
up to rapid errors, since $(r')^{-na}=J^{na}r^{-na}$. Each new test
$v\ge\max(\sqrt{h'},1/J)$ has $uv\ge\sqrt{h/r}$ and
$uv\ge u/J\ge\delta/r$. Its old center angle is $\theta=\omega+u\zeta$
for new slope $\zeta$. The position pullback $ru^2 M^{-\top}P$ has
widths $ruv,r(uv)^2$ with center shifted by
$F_{z_b}(\theta)-F_z(\theta)$. After this translation the residual
window derivatives are $O_m(rD^{O(\epsilon)}(uv)^2)$, so only enlarged
parent boxes are needed. For a fixed old test and fixed $u,v$, the
angular centers have bounded multiplicity. Changing $\theta$ to
$\omega$ in this shift costs at most $D^{O(\epsilon)}$ times $ru,ru^2$
by homogeneity. The possible $X(z_b)$ therefore lie within
$D^{O(\epsilon)}$ unit cells. Within each cell the translated boxes
also overlap at most $D^{O(\epsilon)}$ times. The denominators combine
to $(r^n(uv)^{n+1})^{-a}$. Summing the logarithmically many widths
proves \eqref{eq:plane-all}. More explicitly, let $e_P$ denote
the old box energies at width $uv$ and $\widetilde e_{b,\zeta,Q}$
the new ones at $v$, at fixed $u,\omega$. For suitable sets
$\mathcal P(b,\zeta,Q)$ of old angle and position indices, the
position bounds above give
$$
 \widetilde e_{b,\zeta,Q}
 \lesssim D^{O(\epsilon)}\sum_{P\in\mathcal P(b,\zeta,Q)} e_P
          +O_N(D^{-N}).
$$
Both the number of indices in each such set and the number of
appearances of an old index, including the choices of $\omega$,
are $D^{O(\epsilon)}$. The first follows by covering the enlarged
pullback by old boxes, the second by the group and within-group
counts above. In summing the per-box error first restrict to
the polynomially many boxes meeting a fixed enlargement of the
localized new position region. Outside this region the total energy
is $O_N(D^{-N})$ by \eqref{eq:moment} after the protective projection.
The sum of its $q$th powers is bounded by the $q$th power of this
total, and the inverse volume factors grow only polynomially.
For the retained boxes raise to $q$ by the finite sum inequality
$(\sum_{j=1}^M e_j)^q\le M^{q-1}\sum_{j=1}^M e_j^q$ and then sum.
This also gives the same comparison for any subset of groups, a fact
used below for restricted time counts.

Now suppose $g_\omega$ has width $O(D^{-\ell})$, $0<l<\ell/3$ and
$r'\ge\delta D^{4\ell+o(1)}$. Let
$U(z')=[F_{z'}(\omega)-F_z(\omega)]_{r'}$. We need two bounds,
where the superscript $\ge$ restricts the child widths to $u\ge1/J$:
\begin{equation}\label{eq:plane-sparse}
\begin{aligned}
 \sum_U\max_{z':U(z')=U}\cA_{r'}(z';g_\omega)
   &\le D^{o(1)}J^{da}\cA_r(z;g_\omega)+O_N(D^{-N}),\\
 \sum_U\max_{z':U(z')=U}\cA^{\ge}_{r'}(z';g_\omega)
   &\le D^{o(1)}\cA_r(z;g_\omega)+O_N(D^{-N}).
\end{aligned}
\end{equation}
Choose at most one record per $U$ at each $u$. In the first line
take parent width $v=u/\sqrt J$. We have $v\ge m_r$ and $rv^2=r'u^2$.
Treat the physical pieces on the parent angle and position boxes as
independent $L^2$ inputs. Synthesize with slightly enlarged protective
windows, insert a common smooth cutoff of width $O(1/J)$ equal to one
on the leaf, propagate by the phase difference and analyze in the
child windows and boxes. More explicitly the synthesis of the
independent inputs $f_{\theta,P}$ uses
$$
  \chi_{\rm leaf}\sum_\theta\widetilde\psi_{\theta,v}
           \cF_h\left(\sum_P\one_P f_{\theta,P}\right),
$$
where the enlarged window is one on the corresponding parent window.
On the actual data, taking $f_{\theta,P}$ to be the corresponding
parent analysis function on $P$ recovers $e^{i\phi(z,\cdot)/h}g_\omega$
before the negligible exterior truncation. Synthesis is bounded on
the square sum by
disjoint position boxes within each angle and bounded frequency overlap.

The map on $\ell^2(L^2)$ has norm $D^{o(1)}$. On the common window
the phase gradient after translation is $O(r/J)$, higher derivatives
are $O_m(r)$, and $hJ\le r'$, $rh\le(r')^2$. The child analysis
windows are a Hilbert space valued multiplier with the same bounds
since $h/u\le r'$. Apply \eqref{eq:moment} at scale $r'$ and sum
the translated weights, using the distinct $U$ cells. On
$\ell^\infty(L^2)$ fix a single child test. At most $O(J^{d/2})$
parent angles contribute. In each such window the phase after its
own translation has derivatives $O_m(rv^2)$ and the common cutoff
is permitted since $hJ\lesssim rv$ and $h(1+Jv)\lesssim rv^2$.
For both choices of $v$ we have $h\le rv^2$ from $v\ge m_r$
and $hJ^2\le r$ from $rh\le(r')^2$. Multiplying and taking square
roots gives $hJ\le rv$, whence $h(1+Jv)\le 2rv^2$.
The child box fits within fixed multiples of parent widths, including
the short-coordinate change $O(r'u^2)$. Only $D^{o(1)}$ parent boxes
per angle are needed, with the distant boxes summed by the moment
bound. Applying the global square estimate to these inputs before
spatial restriction costs $D^{o(1)}J^{d/4}$. Interpolation to
$\ell^{2q}(L^2)$ and raising to $2q$ costs $J^{da/2}$, and the
volume ratio $(r^n v^{n+1}/((r')^n u^{n+1}))^a$ costs another
$J^{da/2}$.

For the second line take $v=u/J\ge J^{-2}$. This is at least $m_r$
by the margin on $r'$. Before interpolating, restrict the input
index set to the parent angles whose analysis windows meet the
support of $g_\omega$. All other actual inputs vanish. There are
only boundedly many such angles since $D^{-\ell}=o(J^{-2})$ and
$v\ge J^{-2}$. Interpolate on this restricted index set, keeping
the same common cutoff of width $O(1/J)$ for the square estimate.
Now $rv=r'u$ and the short child width is $J$ times the parent
width. The $\ell^\infty(L^2)$ argument uses $O(JD^{o(1)})$ parent
boxes and costs $D^{o(1)}J^{1/2}$. For arbitrary inputs, summing the
tails beyond $D^\epsilon$ parent widths uses arbitrarily many moments,
absorbing the polynomial number of child subboxes. Interpolation costs
$J^a$ in the powered norm, canceled by the volume ratio $J^{-a}$.
In both cases the omitted exterior parent boxes on the actual data
give rapid errors by the enlargement margin and the global square
bound. Sum over $u$ to prove \eqref{eq:plane-sparse}.

\subsection{Angular selection at two relative resolutions}
Choose a common dyadic level of $E_\delta$ contributing
$D^{P_*-o(1)}$ in the numerator, discarding values below a sufficiently
small fixed negative power. Regularize the uniform records $Z$ and
all rational time prefixes before angular selection. Unused time
cells may be removed. Minimality of $\beta_*$ then gives $H(T_1)=\beta_*$
and the entire time entropy curve persists on further subpower
restrictions. Take a subsequence with
$\sigma=\lim\log_D(\delta/h)\in[0,\infty]$ and fix rational
$0<\ell<1/10$, requiring also $\ell<\sigma/2$ when $\sigma>0$.

For $0<c<\min(1,(P_*-\alpha)/a)$ we construct a joint law on records
and leaves of width $u_*\sim D^{-\ell}$ such that
\begin{equation}\label{eq:plane-choice}
\begin{aligned}
 H(\omega_w\mid Z)&\ge cw\quad(0\le w\le\ell),\\
 H(Z)+q\lim\E\log_D E_\delta(Z;g)+na&\ge P_*,\\
 E_\delta(\widetilde Z;g_\omega)&\ge
 D^{-C\ell-o(1)}E_\delta(Z;g),\quad |\widetilde Z-Z|\lesssim\delta D^{2\ell}.
\end{aligned}
\end{equation}
The witness is at the same time. Use a smooth tree of $m_0$ steps
at dyadic widths $u_j=2^{-\lfloor j\ell\log_2D/m_0\rfloor}$,
$0\le j\le m_0$, multiplying partitions along paths. Thus both
$\delta/u_j$ and $\delta/u_j^2$ are aligned ancestor scales.
At any width $u$ there are at most $C_0^{m_0}$ nodes
meeting an angular ball of radius $u$. Fix $m_0$ first, then increase
it diagonally. The leaf includes the path index, but the prefix in
\eqref{eq:plane-choice} records just its center.

For sets $I(z)$ of at most $M$ nodes at one level we have
\begin{equation}\label{eq:two-regimes}
 \sum_z\delta^{-na} E_\delta\left(z;\sum_{\tau\in I(z)}g_\tau\right)^q
 \le D^{P_*+o(1)}
 \begin{cases}
 M^a u^{P_*-\alpha},&\sigma>0,\\
 M^{2a}u^{2P_*-2\alpha},&\sigma=0 .
 \end{cases}
\end{equation}
In the second line keep $I$ common to each spatial cube of side
$L_*=\delta D^{2\ell}$ at a given time.

If $\sigma>0$, then $h\le\delta u$. Multiply in the position variable
$y$ by a Schwartz function at scale $\delta$ bounded below on the
ball, with compact Fourier support. The semiclassical frequency
thickening $O(h/\delta)$ leaves bounded overlap for fixed $m_0$.
Plancherel and convexity cost $C_{m_0}M^{q-1}$, using individual
energies on balls enlarged by $D^\epsilon$ and rapid tails.
For one cap use $h'=h/u^2$, $\delta'=\delta/u$. The old ball becomes
a box of widths $\delta',\delta'/u$. Split into $O(1/u)$ balls of
the new size, allowing subpower enlargements. To check multiplicity,
in the old coordinates split into boxes of widths $\delta,\delta u$
and move their centers $y$ to true output points by
$F_{z_*}(\omega)=F_z(\omega)+y$ at fixed time. The residual window
derivatives are $O(\delta u^2)$ before enlargement, so the position
bound applies at these box widths since $h\le\delta u$. A new spatial
cell restricts the old shifted points to an $O(\delta)$ ball. There
are boundedly many original records and then boundedly many short
indices, up to enlargement costs. The same new time cell contains at
most $O(u^{-\alpha})$ old times. Split first by the common order of
times in each coarse interval and then by spatial multiplicity.
The argument after \eqref{eq:plane-all} with $r=1$ sums the localized
inputs at cost $u^{(n+1)a}$, since $uv\ge m_1$ for each new test $v$.
Together the factors are
$$
                 u^{P_*}u^{-\alpha}u^{-a}u^{-na}u^{(n+1)a}
                                     =u^{P_*-\alpha},
$$
where $u^{-a}$ is the convexity cost for the short boxes.

If $\sigma=0$, then $h=\delta D^{-o(1)}$. Use spatial interpolation
at each fixed time for functions of $x$ with values in
$L^2(\{|y|\le\delta\})$. We give the localization details. Multiply
each wave by a Schwartz window at scale $L_*$ with Fourier support
of radius $O(1/L_*)$ and modulus bounded below on the selected cube.
Linearize the phase in $x$ about the center. On the $D^\epsilon$
enlargement the remaining exponent is
$O(\delta^2D^{4\ell+2\epsilon}/h)$, a fixed negative power of $D$.
Expand the phase to sufficiently high order and then its residual
exponential into a Taylor polynomial. Errors are arbitrarily small
powers in $L^2$ and $L^p$, also outside the enlargement by the Schwartz
tails, since $h^{-1}$ and the data norms are polynomially bounded.
Multiplication by the polynomials preserves the Fourier support of
the window. Thus the spatial frequencies are within $O(1/L_*)$ of
the images under $\partial_x\phi/h$ at the center. These images have
bounded angular overlap after thickening since $h/L_*=o(u_*)$.
In normalized frequency the homogeneous fixed-time map sends each
cap into a constant enlargement of a cap of the same width with
bounded overlap, by its angular diffeomorphism. Insert smooth enlarged
cap projections. The summation map on the Hilbert space valued functions
has bounded $\ell^2(L^2)$ to $L^2$ norm by Plancherel, and
$\ell^\infty(L^\infty)$ to $L^\infty$ norm $O(M)$ by the kernel bound.
Interpolation costs $C_{m_0}M^{p-2}$ in the $p$th power.

To pass from samples to integrals, average over $h$-balls at the
selected points, using \eqref{eq:moment} to enlarge the $y$-balls
to $D^\epsilon\delta$ with rapid tails. Use this enlarged Hilbert space
in the preceding argument. These spatial balls have bounded overlap.
For the reverse comparison on each individual cap use the supremum
in each spatial $\delta$-cell, choosing representatives separately
for that cap with the same time list. The net cost is
$(\delta/h)^n=D^{o(1)}$. Spatial windows sum boundedly over cubes
at a time, also when only part of each cube was selected.
For example, if $H_z(y)=\cF_h^{-1}(e^{i\phi(z,\cdot)/h}f)(y)$
for a fixed subsum $f$ on the cube, the sample at $z=(x,t)$ is
controlled by
$$
 \|H_z\|_{L^2(B_\delta)}^p
 \lesssim h^{-n}\int_{|x'-x|\le h}
       \|H_{(x',t)}\|_{L^2(B_{D^\epsilon\delta})}^p\dd x'
       +O_N(D^{-N}).
$$
Indeed the phase difference has frequency derivatives $O(h)$,
so \eqref{eq:moment} at radius $\delta$ applies for every $x'$ in
the ball. The reverse comparison on a single summand costs the
volume $\delta^n$ times a cell supremum. A continuous representative
of the energy can be approximated arbitrarily closely inside each
half-open cell.

Now take $\delta'=\delta/u^2$, $h'=h/u^2$. The new position box
has widths $u\delta',\delta'$. A smooth reproducing kernel at scale
$h'=\delta'D^{-o(1)}$ and Cauchy--Schwarz bound its energy by
$u^d D^{o(1)}$ times the energy in a $D^\epsilon\delta'$ ball plus
rapid tails, by the volume ratio. A new spatial cell contains at most
$O(u^{-d})$ old records at each time, since its preimage has widths
$O(\delta/u),O(\delta)$ in the $F_z(\omega)$ coordinates. Cover it
by $\delta$-cubes and apply the fixed-time inverse. The time cost is
$O(u^{-2\alpha})$. Summing the input tests as before gives
$$
 u^{2P_*}u^{-2\alpha}u^{-d}u^{dq}u^{-2na}u^{(n+1)a}
                                      =u^{2P_*-2\alpha}.
$$
This proves \eqref{eq:two-regimes}.

Call a leaf good if its energy reaches $c_{m_0}u_*^{2d}$ times the
common level at the record, or at some record of the same spatial
cube and time in the second case. Choose the constant small enough
that bad leaves account for at most a quarter of the original Hilbert
norm. If the good leaves admit a cover of $c$-cost below
$D^{-\iota\ell}$, take a disjoint tree cover as in Section~\ref{sec:operator}.
At each participating width $M\le u^{-c}$ and $u\le D^{-\iota\ell/c}$.
Equation \eqref{eq:two-regimes} saves a fixed power because
$P_*-\alpha-ca>0$. In the second case the cover is common to the
whole cube at that time. Discard these records and distribute the
remaining angular probabilities by the capacity construction.
Between listed depths the loss is at most
$D^{\iota\ell+c\ell/m_0+o(1)}$. Letting $\iota$ decrease and $m_0$
increase diagonally proves \eqref{eq:plane-choice}, with the prefix
probability bounds on each surviving record.
After this selection and after the improved selection in
\eqref{eq:plane-c} below, regularize the joint law
as follows. List the original record, its point and time prefixes, the
full path and its angular prefixes, and the joint observations of
$(Z_i,\omega,U_i,T_{i+1})$ for the subdivisions below. The fiber
deletion rule preserves the angular upper bounds on every surviving
record up to subpower factors. All previously regularized point
and time entropies are unchanged in the limit, and the witness
inequality is pointwise. We use this new law to define $b_i$.
In particular the conditional counts below are obtained from
ratios of regularized masses. At fixed $l>0$ the cost $D^{o(1)}$
is also $J^{o(1)}$.

\subsection{Time branching of a minimizing sequence}
Take equal steps $l=(1-4\ell)/J_0<\ell/3$, with $v_i=il$,
$r_i=D^{-v_i+o(1)}$ and representatives at the spatial centers and
time left endpoints, except that the root uses $z=0$ as in \eqref{eq:plane-local}. Set $W_i=\cA_{r_i}(Z_i;g_\omega)$, adding small
positive floors as for \eqref{eq:recursions}. Then
$$
 \limsup\E\log_D W_0\le C\ell,\quad
 W_{J_0}\gtrsim D^{-C\ell-o(1)}\delta^{-na}E_\delta(Z;g)^q .
$$
At the root, multiplying by the leaf costs at most $D^{C\ell}$ in
a fixed number of scaled derivatives for tests wider than the leaf,
and a bounded factor for finer tests. The last bound uses the unit
angular terms at the terminal parent, \eqref{eq:moment} at its
radius $r_{J_0}$, the witness and $r_{J_0}/\delta=D^{4\ell+o(1)}$.
The errors are absorbed by the lower cutoff on the energy level.

For $U_i=U(Z_{i+1})$ define
$$
\begin{aligned}
 l s_i&=H(Z_{i+1}\mid Z_i,\omega)+\lim\E\log_D(W_{i+1}/W_i),\\
 l b_i&=H(T_{i+1}\mid Z_i,\omega,U_i).
\end{aligned}
$$
By \eqref{eq:plane-all}, \eqref{eq:plane-sparse} and the log-sum
inequality, in the limit
\begin{equation}\label{eq:plane-bounds}
 s_i\le P_*,\quad s_i\le da+b_i,\quad
                 \sum_i l s_i\ge P_*-C\ell .
\end{equation}
The last bound follows by telescoping, since
$H(Z_{J_0}\mid\omega)\ge H(Z)-(4(n+1)+d)\ell$ and we have
\eqref{eq:plane-choice}. Only the two end costs enter the constant.
If $\beta_*=0$ then all $b_i=0$, contradicting $P_*>\alpha=da$
as $\ell$ decreases. Thus $\beta_*>0$.

For each fixed $0<\varkappa<\beta_*$ we show
\begin{equation}\label{eq:time-rigidity}
 b_i\le\beta_*-\varkappa\ \Longrightarrow\
 s_i\le P_*-\tau(\varkappa),\quad
 \sum_{\{i:b_i\le\beta_*-\varkappa\}}l\lesssim\ell/\tau(\varkappa)
\end{equation}
for a positive $\tau(\varkappa)$ independent of the partition.
Write $\mathcal C_i=(Z_i,\omega,U_i)$. For each surviving pair of
values of $\mathcal C_i,T_{i+1}$, division of the two regularized masses gives
$$
 \Prob(T_{i+1}=t'\mid \mathcal C_i=c')=D^{-lb_i+o(1)}=J^{-b_i+o(1)} .
$$
Thus each occupied fiber of $\mathcal C_i$ has at most $J^{b_i+o(1)}$
child times. At fixed child time each displacement has bounded
spatial multiplicity. Thus the second line of \eqref{eq:plane-sparse}
bounds the sum over the actual records of the terms $u\ge1/J$ by
$D^{o(1)}J^{b_i}$ times the parent weight, up to rapid errors.

For $u<1/J$ apply the proof of \eqref{eq:plane-all} inside each new
unit group. Its contributing angles $\theta$ are within
$O(u+D^{-\ell})=O(1/J)$ of $\omega$. In this group the shifted points
$z_*$ have $F_{z_*}(\theta)-F_z(\theta)$ differing by $O(ru)$.
The center offsets $y$ are $O(r'D^{o(1)})$, and the change from
$\theta$ to $\omega$ in the displacement difference costs $O(r/J)$.
More precisely, for two children in the same unit group at that
fixed $\theta$, each displacement in the old leaf direction differs
from $F_{z_*}(\theta)-F_z(\theta)$ by at most
$|y|+C r|\theta-\omega|$. Consequently their old displacements differ
by at most $C(ru+r'D^{o(1)}+r/J)=r'D^{o(1)}$.
Thus there are at most $D^{o(1)}$ old displacement cells in this
group. Its actual number of child times is at most
$J^{\beta_*-\varkappa/2}$ for large $D$ at fixed $l$.
Use \eqref{eq:time-gap} before summing the groups, decreasing
$\varkappa/2$ to $\varkappa/3$ for bounded scale changes. All input
tests and overlap estimates are unchanged. The narrow terms now cost
$D^{o(1)}J^{P_*-\rho(\varkappa/3)}$. Since $b_i\le\alpha<P_*$,
the log-sum inequality proves the first part of \eqref{eq:time-rigidity}.
One can use $\tau(\varkappa)=
\frac12\min(P_*-\alpha,\rho(\varkappa/3))$, independent of $l$.
The conclusion about the exceptional length follows by subtracting
the lower bound of \eqref{eq:plane-bounds} from the sum of the
upper bounds. The exponent $\rho$ is invoked for each fixed angle
and unit group separately. A union of their time sets could lose
the time deficit.

The time entropy increment on any run of steps dominates the sum
of $l b_i$ there. Refine the partition, let $\ell$ decrease on the
same original time curve, then let $\varkappa$ decrease.
Equation \eqref{eq:time-rigidity} gives a lower bound
$\beta_*(v'-v)$ for every increment from $v$ to $v'$. Since the
total is $\beta_*$,
\begin{equation}\label{eq:linear-time}
                           H(T_v)=\beta_* v .
\end{equation}
Return to the records regularized before the first angular selection.
For fixed $m_0$ their time prefixes at $v=1-j\ell/m_0$ and
$v=1-2j\ell/m_0$ are on the rational list. Divide the terminal
time masses by a nonempty prefix mass and use \eqref{eq:linear-time}.
Each such prefix has at most $D^{(1-v)\beta_*+o(1)}$ terminal times.
Rounding to the depths of $\delta/u_j$ and $\delta/u_j^2$ changes
the counts by at most a constant factor. Repeating the proof of
\eqref{eq:two-regimes} on these records therefore replaces the
two time multiplicities by $u^{-\beta_*}$ and $u^{-2\beta_*}$
up to subpower factors. We may now select
\begin{equation}\label{eq:plane-c}
             1-\beta_*/\alpha<c<\min(1,(P_*-\beta_*)/\alpha).
\end{equation}
The interval is nonempty. The second selection preserves
\eqref{eq:linear-time} and the proof of \eqref{eq:time-rigidity}.

\subsection{The curve threshold and the last comparison}
Let $V$ lie on a velocity curve in $\R^2$ as in
Lemma~\ref{lem:linear}(ii). Assume \eqref{eq:point} and
\eqref{eq:flat-point}, the time tree bound of exponent $\alpha$
with fixed constant, $H(T\mid U,V)\ge b_0>0$ and $c+b_0/\alpha>1$. Then
\begin{equation}\label{eq:curve}
                       H(Y)\ge1+(1+1/\alpha)b_0 .
\end{equation}
Indeed, first use the regularization reduction in that lemma
with first objective $p_0=H(U\mid V)$. At fixed $H(Y),c$ minimize
$p_0$ and then
$z=H(Z\mid V)$ with the normal scalar of Lemma~\ref{lem:linear}.
The reset argument there gives \eqref{eq:reset} for this order of
minimization, with $\beta=H(Y)-p_0\ge b_0$. Take a velocity entropy
derivative $\sigma>1-\beta/\alpha$. The tangent-plane argument
through \eqref{eq:edge} applies on this curve. In a velocity parent
of radius $\rho$ the change of normal times the centered displacement
and the pairing of the velocity difference with the normal are both
$O(\rho^2)$, below the child mesh. The projection of the curve to the
anchor tangent is bi-Lipschitz and the position set has exponent
$p_0-z$. Lemma~\ref{lem:dense} at rank one thus gives $p_0-z\ge1$.
Lemma~\ref{lem:linear}(ii), applied to this minimizing distribution,
gives $z\ge\beta/\alpha$ since $c>0$. Adding proves \eqref{eq:curve}.

Choose $\varkappa>0$ with $c+(\beta_*-\varkappa)/\alpha>1$ and
$\varkappa<\beta_*$. Let $\bar b$ be the upper limit of the step
functions $b_i$ along dyadic subdivisions. By \eqref{eq:time-rigidity}
the set where $\bar b<\beta_*-\varkappa$ has length
$O(\ell/\tau(\varkappa))$. At almost every other point take a
subsequence giving that upper limit. Indeed, if $I_j$ equals
$I(Z_{i+1};\Omega_{l_j}\mid Z_i)/l_j$ on each step of the $j$th
partition, then \eqref{eq:release} gives
$\sum_j\int I_j\le d\sum_j l_j<\infty$. Outside a single null
set the local mutual information tends to zero along every
subsequence. The point entropy in a magnified parent is linear
with slope $H_0'(v)$, $H_0(v)=H(Z_v)$. The second selection gives
the velocity prefix bound with $c$ as in \eqref{eq:plane-c}.
By the parent estimates in Section~\ref{sec:mass}, with $D$ as
base, these bounds and both point estimates in \eqref{eq:flat-point}
hold in the same parent in which we release the fine angular label.
The conditional time entropy in the limit is at least $\bar b(v)$.
Thus \eqref{eq:curve} gives
$H_0'(v)\ge1+(1+1/\alpha)\bar b(v)$.

Write $E_\delta(Z;g)=D^{-\Gamma+o(1)}$ on the common level and
$h_Z=H(Z)$. For actual square mass the root bound is $D^{o(1)}$
and the terminal lower bound is $D^{-\Gamma-O(\ell)-o(1)}$
by the witness and \eqref{eq:moment}. In \eqref{eq:mass} use $D$
for the grid and leaf widths, retaining the original $h$ in the
derivatives. The inequalities $hR\le(R')^2$, $hD^\ell\le R'$ hold
since $h\le\delta$. Thus \eqref{eq:logmass} and the record chain
give $\sum l b_i\ge h_Z-\Gamma-O(\ell)$ and so
$\int\bar b\ge h_Z-\Gamma-O(\ell)$ by reverse Fatou. Integrating
the derivative bound and using $0\le\bar b\le\alpha$ yields
$$
 h_Z\ge1+(1+1/\alpha)(h_Z-\Gamma)-O_\varkappa(\ell),\quad
 P_*\le h_Z+2\alpha-(1+\alpha)\Gamma
                           \le\alpha+O_\varkappa(\ell).
$$
Here the middle bound is \eqref{eq:plane-choice}. Letting $\ell$
decrease proves $\mathcal S(D)\epsloss D^{\alpha+\ve}$.

\section{General inputs and necessary powers}\label{sec:sharp}
\subsection{A direct consequence of continuous-time estimates}
There is a range of \eqref{eq:main} that can be checked independently
of Sections~\ref{sec:entropy}--\ref{sec:plane}. It requires only the upper
mass bound on $\nu$. Namely, for
$$
 p\ge 2(n+1)/(n-1),\quad\text{or}\quad n=2,\ p\ge4 ,
$$
the second power in \eqref{eq:main} follows by transfer from
\cite[Theorem~1.2]{Wolff} and the planar local smoothing theorem of
Gao, Liu, Miao and Xi \cite{GLMX}, respectively. We give the
argument for a fixed phase, uniformly over the symbol family.

Write $s_p=d\Delta_p$. The cited estimates give
$\|T_L f\|_{L^p(dx\,dt)}\epsloss L^{s_p-1/p+\ve}\|f\|_p$.
To see uniformity for the symbol family, if this failed one could take
a sequence with ratios tending to infinity and $L_{i+1}>16L_i$.
The symbol $\sum_i L_i^{-s_p+1/p-\ve} a_{L_i}$ has order
$-s_p+1/p-\ve$. Apply the continuous-time theorem to this one operator
with smooth input projections equal to one on the individual annuli
and supported away from the others. Their kernels have uniformly
bounded mass, contradicting the choice of the sequence. Local input
cutoffs, if needed, have rapidly decreasing exterior errors by the
kernel argument in the next subsection. The graph condition gives
the mixed rank assumption of the cited theorems and the second
hypothesis in Section~\ref{sec:intro} gives their curvature assumption.

For $F=T_Lf$ use a time multiplier $\chi(D_t/L)$ equal to one on a
fixed neighborhood of the range of $\partial_t\phi(z,\eta)$ on the
normalized support. For $|\tau|$ in the complementary region
$|L\partial_t\phi-\tau|\gtrsim L+|\tau|$, using a cutoff equal to
one on a sufficiently large centered interval. Integration by parts
in $t$ bounds the transformed kernel by $C_N L^n(L+|\tau|)^{-N}$
on bounded input sets. Outside a large ball first integrate in $\eta$
to gain summable spatial decay, then in $t$ with as many additional
derivatives as needed. Inversion gives an $O_N(L^{-N})\|f\|_p$
error in the observed norm. If $K_L$ is the convolution kernel of
the retained multiplier, then
$$
 \sup_v\int |K_L(t-v)|\dd\nu(t)
 \lesssim \sup_v\sum_{j\ge0}L2^{-Nj}\nu(B(v,2^j/L))
 \lesssim L^{1-\alpha}.
$$
H\"older against $|K_L|$ and Fubini therefore give the transfer
factor $L^{(1-\alpha)/p}$. The resulting power is $s_p-\alpha/p+\ve$.
For smaller $p$ a direct transfer from a bound involving the first
power at $\alpha=1$ can lose a positive power of $L$.

\subsection{Return to the original operator}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
It suffices to prove the critical bound at $p_*$. We use the
notation $a=\alpha/K$ and $q=1+a$, so $p_*=2q$.
Localize to the fixed charts in Section~\ref{sec:rays} and set $\xi=L\eta$.
We may use time intervals with transformed times in $[0,1)$ by
choosing the initial time of each chart slightly before its support.
Affine rescaling in time preserves the two-sided bounds after
normalization as in Section~\ref{sec:operator}.
Expand the amplitude, after insertion of a protective cutoff, in a
Fourier series on a fixed frequency box. Each term has a smooth
output coefficient decreasing rapidly in the index, and a linear
modulation of the data. The latter translates all position tests.
For $|f|\le\one_E$ take $\cF_h f$ with the frequency cutoff and
linear modulation. In the initial chart multiply the data by
$e^{+i\phi(z_*,\cdot)/h}$ to compensate for the phase subtracted
in \eqref{eq:change}, and apply the fixed frequency change with the
unitary factor as in the joint rescaling above. Relabel the transformed
scale as $L$ and the transformed data as $g$. Then
$$
                      \cW_L(g)\lesssim1,\quad \|g\|_2^2\lesssim|E|.
$$
In fact on a cap of width $v$ the subtracted phase after removal of
its linear part has derivatives $O(v^2)$ in window coordinates by
homogeneity. Since $h\le v^2$, \eqref{eq:moment} applies in boxes of
widths $v,v^2$. Each input box has energy at most its volume
$O(v^{n+1})$, and the tails sum. The global bound is Plancherel.
All fixed linear changes and fixed scale factors cost constants.

For $n\ge3$ use \eqref{eq:critical-density}. For $n=2$ take dyadic
$D$ with $h\le\delta=D^{-1}<2h$. The same input estimates at each
scale give $\cA(g)\lesssim(1+\log D)|E|$, by bounding $e_{\theta,P}^a$
by $C u^{(n+1)a}$ and summing the remaining energies. At a record
representative $z_B$ in a wavelength cell, \eqref{eq:moment} and the
smooth reproducing kernel give throughout that cell
$$
 |U_Lg|^2\lesssim h^{-2} E_{D^\epsilon\delta}(z_B;g)
                                +O_N(D^{-N})\|g\|_2^2 .
$$
Here the subscript denotes the enlarged ball alone. Use common times
in each time interval and spatial cell centers. Since each cell has
mass $O(\delta^{2+\alpha})$, \eqref{eq:plane-ext} gives the factor
$$
  C_\ve D^{C\epsilon} \delta^{2+\alpha}h^{-2q}
                \delta^{2a}D^{\alpha+\ve}
  \lesssim_\ve D^{C\epsilon+\ve}
$$
multiplying $\cA(g)$, since $q=1+a$ and $h\sim\delta$.
For the remainder term first restrict the input to a fixed large
ball $\mathcal B$, so $|E\cap\mathcal B|^q\lesssim_{\mathcal B}|E|$.
For its complement the kernel estimate below gives a contribution
of at most $C_N L^{-N}\|f\one_{\mathcal B^c}\|_{p_*}
\le C_N L^{-N}|E|^{1/p_*}$ in the target norm. Thus after summing
the Fourier series we obtain, for every measurable $E$ of finite measure,
\begin{equation}\label{eq:restricted}
 \|T_L f\|_{L^{p_*}(dx\,d\nu)}^{p_*}
                  \epsloss L^{aB+\ve}|E|.
\end{equation}

For the strong bound normalize $\|f\|_{p_*}=1$. Outside a fixed
large input ball the frequency gradient of the kernel phase is
bounded below by a constant times the input distance. Frequency
integration by parts gives arbitrary negative powers in operator norm.
Inside the ball the parts $|f|>L^M$ and $|f|<L^{-M}$ have $L^1$ norms
at most $L^{-(p_*-1)M}$ and $O(L^{-M})$. Use the $O(L^n)$ kernel
bound with large fixed $M$. On the remaining $O_M(\log L)$ dyadic
levels use \eqref{eq:restricted} and finite H\"older, absorbing
logarithms into the loss. Since $a/p_*=\Delta_{p_*}$ this gives the
required power at $p_*$. At $2$ the fixed-time product kernel is
$O_N(L^n(1+L|x-x'|)^{-N})$ on a small patch by the graph condition,
so Schur and time integration suffice. At infinity each cap of
width $L^{-1/2}$ has a uniformly integrable kernel after translation,
by bounded window derivatives. Summing costs $L^{d/2}$. The two
interpolation segments in $1/p$ are $B\Delta_p$ and
$d\Delta_p-\alpha/p$, giving \eqref{eq:main}.
\end{proof}

\subsection{One phase with two kinds of concentration}
\begin{proof}[Proof of Theorem~\ref{thm:lower}]
We use the compression matrices in \cite{Wang}, related to the
examples in \cite{HI}, and add a focusing input to the same operator.
Write $j_0=m-k$, $e=2k+1-n\in\{0,1\}$. Then
$d=2b+2j_0+e$, $B=b+j_0/2$. Split $\eta'=(w,z,r)$ with
$w=(u,v)\in\R^b\times\R^b$, $z\in\R^{2j_0}$, $r\in\R^e$,
omitting empty blocks. Define
\begin{equation}\label{eq:matrix}
\begin{aligned}
 w^\top A_t w&=|u+tv|^2,\quad
 C_t=\bigoplus_{i=1}^{j_0}
 \begin{pmatrix}t&\sqrt{1+t^2}\\ \sqrt{1+t^2}&t\end{pmatrix},
 \quad J=\bigoplus_{i=1}^{j_0}\begin{pmatrix}0&1\\-1&0\end{pmatrix},\\
 H_t&=(I+A_t)\oplus C_t\oplus(1+t)I_e,\quad
 P_t(\eta)=\frac{(\eta')^\top H_t\eta'}{2\eta_n},\quad
 \phi=x\cdot\eta+P_t(\eta).
\end{aligned}
\end{equation}
Here and in Section~\ref{sec:weak-measure} a quotient defining a
phase is needed only on a cone strictly inside $\eta_n>0$. Multiply
the nonlinear part by a smooth degree-zero angular cutoff equal to
one on a neighborhood of the chosen band and supported inside that
cone to obtain a phase smooth away from the zero section.
For $1\le t\le2$, $H_t$ is invertible since each block of $C_t$
has determinant $-1$. The spatial mixed matrix is the identity.
The quadratic form of the Hessian of $\partial_tP_t$ at a vector
$\lambda$ is
$$
 \eta_n^{-1}(\lambda'-\eta'\lambda_n/\eta_n)^\top
 H_t'(\lambda'-\eta'\lambda_n/\eta_n).
$$
Each block of $A_t'$ has determinant $-1$ and those of $C_t'$ have
eigenvalues $1\pm t/\sqrt{1+t^2}>0$. Thus the curvature counts
are $(m,b)$ and the kernel is radial. Take a smooth cutoff $0\le a_0\le1$
near the last unit vector, equal to one in a smaller neighborhood,
and let
$$
 U_h(t)f=\cF_h^{-1}(e^{iP_t/h}a_0\cF_h f),\quad
 T_L f(x,t)=\kappa_0(x,t)U_h(t)f(x),\quad h=L^{-1}.
$$
The compact output cutoff will equal one on the regions used below.

For Schwartz inputs with $\|f_h\|_2\sim1$, $\|y'f_h\|_2+\|(y_n-q_0)f_h\|_2\lesssim1$
and $\|(hD_n-1)f_h\|_2\lesssim h$, set $g_t=U_h(t)f_h$.
For any bounded real matrix $S$ and transverse orthogonal projection
$\Pi$,
\begin{equation}\label{eq:project-moment}
\begin{aligned}
 \|x'g_t\|_2+\|(x_n-q_0)g_t\|_2&\lesssim1,\\
 \|\Pi x'g_t\|_2&\le\|\Pi(y'-ShD')f_h\|_2+
                          C\|\Pi(S-H_t)\|_{\rm op}+Ch .
\end{aligned}
\end{equation}
Here $D'=-i\nabla_{y'}$. Differentiate the multiplier by $ih\partial_\eta$
and use $S\eta'-\partial_{\eta'}P_t=(S-H_t)\eta'+
H_t\eta'(\eta_n-1)/\eta_n$ on its support. This requires no symmetry
of $S$, and the constants are independent of $q_0$.

Pick $t_0\in\supp\nu$ and let $S=H_{t_0}$. With nonzero smooth
compactly supported $c_1,\chi$ and $\supp\chi\subset(-1,1)$, set
$$
 f_h^{\rm foc}=c_1(y')\chi(y_n-q_0)
      \exp\left(\frac{i}{h}\left(y_n+\frac12(y')^\top S^{-1}y'\right)\right).
$$
The transverse error in \eqref{eq:project-moment} is $O(h)$ and
the longitudinal hypotheses hold. Thus $\|x'g_t^{\rm foc}\|_2
\lesssim R_t:=h+|t-t_0|$. For the second input take
$S=I_{2b}\oplus J\oplus I_e$. Let $\Pi_w$ project onto $\ker A_t$
in the first block and $\Pi_z$ onto $\operatorname{ran}(C_t-J)^\perp$
in the second. They have ranks $b,j_0$ and both annihilate $S-H_t$,
since $A_t$ has rank $b$ and each block of $C_t-J$ is nonzero with
determinant $t^2-(\sqrt{1+t^2}-1)(\sqrt{1+t^2}+1)=0$.

Let $\rho=\sqrt h$, take $\Theta$ to be the $\rho$-lattice points
in a small fixed cube about zero in $\R^{2j_0}$ and
$0\ne\omega\in C_c^\infty(B(0,1/4))$. Define
\begin{equation}\label{eq:compress}
\begin{aligned}
 G_h(y_z)&=\sum_{\theta\in\Theta}
    \omega((y_z-J\theta)/\rho)e^{i\theta\cdot(y_z-J\theta)/h},\\
 f_h^{\rm cmp}(y)&=c_0(y_w,y_r)\chi(y_n)G_h(y_z)
       \exp\left(\frac{i}{h}\left(y_n+\frac{|y_w|^2+|y_r|^2}{2}\right)\right).
\end{aligned}
\end{equation}
Use a smooth nonzero $c_0$ supported near zero and take empty factors
to be one. The packets are disjoint since $J$ is orthogonal, and
$\#\Theta\sim\rho^{-2j_0}$. Both inputs have $L^p$ norms comparable
to one. On each packet $|y_z-J\theta|\lesssim\rho$ and differentiating
the envelope costs $h/\rho=\rho$. Thus
$$
 \|(y_z-JhD_z)f_h^{\rm cmp}\|_2\lesssim\rho,\quad
 \|(y_w-hD_w)f_h^{\rm cmp}\|_2\lesssim h .
$$
By \eqref{eq:project-moment} the projected position norms on these
two blocks are $O(\rho)$ and $O(h)$, respectively, at every time.

Choose the supports and the cube small enough that all phase gradients
are inside $\{a_0=1\}$ with a fixed margin. On the support of $1-a_0$
the phase gradient in the physical Fourier integral has size at least
$c(1+|\eta|)$. Each integration by parts gains $h/(1+|\eta|)$ with
at most $\rho^{-1}$ lost at the envelope. Arbitrarily many iterations
absorb the polynomial number of packets and the Fourier normalization.
Thus $\|(1-a_0(hD))f_h\|_2=O_N(h^N)$ for either input and both
output square norms are bounded below uniformly.

For sufficiently large fixed $M$ the two regions
$$
\begin{aligned}
 \Omega_t^{\rm foc}&=\{|x'|\le MR_t,\ |x_n-q_0|\le M\},\\
 \Omega_t^{\rm cmp}&=\{|x'|\le M,\ |x_n|\le M,\
                       |\Pi_w x'|\le Mh,\ |\Pi_z x'|\le M\rho\}
\end{aligned}
$$
retain a fixed positive square mass by Chebyshev's inequality.
Their volumes are $O(R_t^d)$ and $O(h^b\rho^{j_0})=O(h^B)$.
Choose $q_0>2M+2$ so large that the other wave on either region
has $L^2$ norm at most half the corresponding lower bound, by the
first line of \eqref{eq:project-moment}. All choices are uniform in
$t_0$ by boundedness of $H_t^{-1},H_t'$ on $[1,2]$. Take $\kappa_0$
equal to one there on the union of these regions. The input
$f_h^{\rm cmp}+f_h^{\rm foc}$ has disjoint supports in the two terms.
The reverse triangle inequality followed by H\"older gives, for
$z_p=p/2-1$,
\begin{equation}\label{eq:lower-integral}
 \|T_L f_h\|_{L^p(dx\,d\nu)}^p\gtrsim_p
      \max\left\{h^{-Bz_p},\int (h+|t-t_0|)^{-dz_p}\dd\nu(t)\right\}.
\end{equation}
The interval $|t-t_0|\le h$ has mass at least $c h^\alpha$.
This proves the bound for $L$ sufficiently large, uniformly in $t_0$.
For the remaining compact interval of $L$ use two nonzero smooth
bumps with disjoint supports as input. The Fourier transform of
their sum cannot vanish on the open set where the multiplier is
one before propagation. At each $(L,t)$ the propagated wave before
the output cutoff is thus a nonzero real analytic function of $x$
by compact frequency support. Its $L^p$ norm on a fixed open ball
where $\kappa_0=1$ is positive and continuous in $(L,t)$, hence
uniformly positive by compactness.
\end{proof}

For the large frequencies in the construction, when $m=k$, $G_h=1$ and both inputs together have the form
$c(y)e^{i\psi(y)/h}$ with fixed smooth $c,\psi$. Indeed interpolate
between the two quadratic matrices using a smooth function of $y_n$
constant on neighborhoods of the two separated supports.
Also, when $dz_p=\alpha$, choose $\lambda>0$ small enough that the
upper mass bound at $\lambda r$ is at most half the lower bound at
$r$. The disjoint shells $\lambda r<|t-t_0|\le r$ down to $r=h$
give a lower bound of order $\log(1/h)$ in \eqref{eq:lower-integral}.
In dimension two this is the critical exponent $p_*$ and the
logarithm rules out a lossless strong estimate there. For $B>0$,
the exponent $2+2\alpha/d$ lies strictly below $p_*$. At that
exponent the logarithm is dominated by the compression power,
so the argument gives no logarithmic obstruction at $p_*$.

\appendix
\section{Why the global terms occur in the decoupling bounds}\label{sec:boundaries}
\subsection{A thickened cone}
Use wavelength coordinates with $R=4^N$, $Q(\xi)=|\xi'|^2/(2\xi_n)$
and caps of width $R^{-1/2}$. For one time per occupied unit interval
of a tree $\cT\subset[0,R)$ let
$\mathcal N_p(F)=(\sum_{t\in\cT}\int|F(x,t)|^p\dd x)^{1/p}$.
For Schwartz functions $F_\theta$ with space-time Fourier supports
in the corresponding caps and $|\tau-Q(\xi)|\le C/R$, let $D_p$
be the best constant in
$$
 \mathcal N_p\left(\sum_\theta F_\theta\right)
        \le D_p\left(\sum_\theta\|F_\theta\|_{L^p(\R^{n+1})}^2\right)^{1/2}.
$$
Proposition~\ref{prop:cone} gives, for $2\le p<\infty$,
\begin{equation}\label{eq:thick}
 D_p\epsloss R^{\max\{-(1-\alpha)/p,\,d/4-(d+2)/(2p)\}+\ve}.
\end{equation}
Conversely this bound at $p_0=2+4\alpha/d$ gives \eqref{eq:cone}.

Indeed choose a Schwartz function $\chi$ with small compact Fourier
support and modulus bounded below on $[0,1]$. Invert in the variable
$\omega=\tau-Q(\xi)$ to write
$$
\begin{aligned}
 \chi(t/R)F_\theta(x,t)&=(2\pi)^{-1}\int_{|\omega|\lesssim1/R}
              e^{it\omega}e^{itQ(D)}g_{\theta,\omega}(x)\dd\omega,\\
 g_{\theta,\omega}&=\int e^{-it\omega}\chi(t/R)e^{-itQ(D)}
                                      F_\theta(\cdot,t)\dd t .
\end{aligned}
$$
On a single cap after translation the kernel mass is
$O((1+|t|/R)^{C_n})$ by differentiation in the window coordinates.
H\"older gives $\|g_{\theta,\omega}\|_p\lesssim
R^{1-1/p}\|F_\theta\|_{L^p_{x,t}}$. Apply \eqref{eq:cone} at common
$\omega$ and Minkowski to gain $R^{-1}R^{\alpha/p+\ve}$ for
$p\le p_0$. Above $p_0$ interpolate with the $O(R^{d/4})$ summation
bound at infinity. Smooth projections to enlarged tangent rectangles
of widths $R^{-1/2},R^{-1},1$ in angular, normal and radial directions
have uniform kernel mass and preserve the support conditions up to
constants, justifying interpolation. For the converse take
$F_\theta=\chi(t/R)e^{itQ(D)}f_\theta$. Its global norm is at most
$C R^{1/p}\|f_\theta\|_p$ by the same kernel bound.

For $\#\cT\sim R^\alpha$ one cap gives the first power in
\eqref{eq:thick} by inverse propagation. For the second choose
$t_0\in\cT$ and smooth nonnegative frequency bumps of integral one
and fixed shape in the cap coordinates. Their inverse transforms
$f_\theta$ have norm comparable to $R^{d/(2p)}$ and real part bounded
below on a common small ball. Use $R^{d/2}$ up to constants such caps
and $F_\theta=\chi((t-t_0)/R)e^{i(t-t_0)Q(D)}f_\theta$.
The sample at $t_0$ gives a numerator $\gtrsim R^{d/2}$ and the
global square sum is $O(R^{d/4+(d+2)/(2p)})$.

If the right side also uses $\mathcal N_p$, the constant must be
at least of order $R^{d/4-d/(2p)}$. Multiply every focusing summand by
$(1-(t-t_0)^2/(4R^2))^M$. At fixed $R$ this preserves Schwartz
regularity and Fourier support by differentiation. Sending $M$ to
infinity leaves just $t_0$. For a finite nonzero measure on $[0,R]$
one can instead take $t_0$ in its support and normalize the measure
weighted by the $p$th power of this polynomial. The normalized measures
converge weakly to the point mass, by comparison of the weights on
two nested neighborhoods. At $p_0$ the necessary power is
$\alpha/p_0>0$. The polynomial multiplication does not preserve the
exact evolution used in \eqref{eq:cone}.

\subsection{A local estimate without a remainder}
Even for the exact quadratic phase of either signature in
\eqref{eq:mixed}, dropping the last term of \eqref{eq:local-dec}
would allow the norm ratio to grow like $(\# I)^{1/2}$. Assume that
each cap has nonempty interior, $B_0$ is centered at a support time
and $\mu=dx\,d\nu$. For $e_\eta(z)=e^{iD\phi(z,\eta)}$ and a target
$\eta_*$, the closure in $L^p(B_0^+,\mu)$ of the waves with smooth
data in any open cap contains $e_{\eta_*}$. Indeed a continuous
linear functional annihilating all those waves vanishes on $e_\eta$
throughout the cap by integration against arbitrary test functions.
Its value on $e_\eta$ is real analytic on $\eta_n>0$ by local complex
extension on the compact box. It vanishes at $\eta_*$ by uniqueness.
Hahn--Banach proves the assertion. Approximating this same target
from every cap gives the ratio
$(\#I)^{1/2}(\mu(B_0)/\mu(B_0^+))^{1/p}$ in the limit. The mass
ratio is bounded below by \eqref{eq:AD}, and the reverse bound follows
from Cauchy--Schwarz. When $\# I\sim u^{-d}$ and $u\sim D^{-\ell}$,
the growth $u^{-d/2}$ exceeds $D^{\ve/p}u^{-ba/p}$ in the norm
inequality for sufficiently small $\ve$, since $ba/p<d/2$.

There is a quantitative cost for this approximation. Let $r$ be the
side of $B_0$, and suppose the cap stays distance $c_0>0$ from
$\eta_*$. If $\|F_g-e_{\eta_*}\|_{L^p(B_0,\mu)}\le c_1\mu(B_0)^{1/p}$
with $c_1$ small, then $\|g\|_2\gtrsim e^{cDr}$. Take a nonnegative
smooth probability density $\psi$ supported in the unit ball, set
$\psi_v(x)=v^{-n}\psi(x/v)$ and, for $N=\lfloor Dr\rfloor\ge1$,
center the density $w=\psi_{r/8}*(\psi_{r/(8N)})^{*N}$ in the spatial
box. It is supported there and $\|w\|_{p'}\lesssim r^{-n/p}$.
For $|\eta-\eta_*|\ge c_0$,
$$
 |\wh w(D(\eta-\eta_*))|\le
       \left(\sup_{|\xi|\ge c_0/8}|\wh\psi(\xi)|\right)^N\le e^{-cN}.
$$
The strict bound follows from positivity on an open set and decay
at infinity. Average $F_g\overline{e_{\eta_*}}$ against $w$ and
the normalized time restriction. Its distance to one is $O(c_1)$
by H\"older. Integrating first in space bounds its modulus by
$e^{-cN}\|g\|_1$. Cauchy--Schwarz on the fixed band gives the result.
Thus for $Dr=D^{3\ell}$ these approximations at unit size have
exponential cost, a distinction retained by the global error in
\eqref{eq:local-dec}.

\subsection{Failure with a growing time tree constant}\label{sec:weak-tree}
In Proposition~\ref{prop:cone} the tree constant must be fixed before
taking the frequency limit. We show in dimension $d=1$ that allowing
a constant of size $D^{o(1)}$ in the tree hypothesis can result in a
fixed power loss. Fix $0<\alpha<1$ and $0<\beta<(1-\alpha)/2$.
For an integer $k\to\infty$ choose
$$
 B=2^{\lceil C\log_2 k\rceil},\quad D=B^{2k},\quad
 C>\max\{2/(1-\alpha-2\beta),1/(2\alpha\beta)\}.
$$
Here $B$ is a digit base. Use the sets
$$
\begin{aligned}
 \cT&=\left\{4\pi\sum_{j=1}^{2k}t_jB^{-j}:
                 0\le t_j<\lfloor B^\alpha\rfloor\right\},\\
 \mathcal M&=\left\{\sum_{i=0}^{k-1}m_iB^i:
                 0\le m_i<\lfloor B^\beta\rfloor\right\},
\end{aligned}
$$
with integer digits. The times are in $[0,1)$ for large $k$ and are
separated by at least $4\pi/D$. Their number is $D^{\alpha+o(1)}$.
For any interval of length $R$ and finer length $r$, the occupied
$r$-intervals meeting it number at most $C_1 B^{2\alpha}(R/r)^\alpha$
for $D^{-1}\le r\le R\le1$. Indeed after the fixed dilation round
$R$ up and $r$ down to powers of $B$ and use the exact descendant
counts, stopping at the terminal digits. Thus the tree constant is
subpower. It cannot be bounded independently of $k$, since already
the first digits are consecutive inside an interval of length
$O(B^{\alpha-1})$.

For $m\in\mathcal M$ use semiclassical frequency
$\eta_m=((m+1/2)/\sqrt D,1)$ in the interior of a distinct cap.
Take inputs $e^{iD\eta_m\cdot x}\psi(x/A)$ with a fixed nonzero
Schwartz function of compact Fourier support and let $A\to\infty$
at fixed $D$. After dividing the output $p$th power by
$\|\psi(\cdot/A)\|_p^p$, the limit at each time is
$$
       \int_0^1\left|\sum_{m\in\mathcal M}
                   e^{2\pi i m x+it m^2/2}\right|^p\dd x .
$$
Indeed in the rescaled envelope the multiplier tends with all
derivatives on its compact support to the value at $\eta_m$. The
constant phase disappears and the term linear in $m$ translates
the periodic variable. Period averaging follows by approximation by
trigonometric polynomials.

For $t=4\pi y\in\cT$ the distance of $B^s y$ from the integers is
at most $2B^{\alpha-1}$ for every integer $s\ge0$. Expanding $m^2$ gives
$\dist(m^2y,\Z)\le2k^2B^{2\beta+\alpha-1}=o(1)$.
Restrict the first $k$ base $B$ digits of $x$ to the integers in
$[0,cB^{1-\beta}/k]$, with $c>0$ small. For $0\le i<k$ the
fractional part of $B^ix$ is bounded by $2c/(kB^\beta)+1/B$.
Thus $\dist(mx,\Z)\le 2c+kB^{\beta-1}$, and the sum has modulus
at least $|\mathcal M|/2$ on a set of measure at least
$(c/(kB^\beta))^k$ for large $k$. At $p=2+4\alpha$, the ratio of
the left side of \eqref{eq:cone} to
$D^\alpha(\sum_m\|f_m\|_p^2)^{p/2}$ therefore has lower bound
$$
        D^{\alpha\beta-1/(2C)+o(1)} .
$$
The exponent is positive. In particular a general polynomial
dependence on the tree constant in \eqref{eq:cone} would be insufficient.
This example concerns an estimate with varying tree constants.

\subsection{A one-sided time measure in the plane}\label{sec:weak-measure}
\begin{proof}[Proof of Theorem~\ref{thm:frostman}]
We give a separate test for \eqref{eq:main}. For each $0<\alpha<1$
there is a single probability measure $\mu$ with
$\mu(I)\lesssim |I|^\alpha$ and a fixed phase in dimension two for
which the power in \eqref{eq:main} fails at $p=2+2\alpha$.
Here $\mu$ need not have a lower mass bound. Take the phase
$$
           \phi(x,t,\eta)=x\cdot\eta-t\eta_1^2/(2\eta_2).
$$
We work near the vertical direction, where the fixed-time mixed
matrix is the identity and the cone has one nonzero curvature.

Let $N=n_0^2$, $Q=\lfloor N^{\alpha/2}\rfloor$ and take all reduced
fractions $u=b/q\in[1/4,1/2]$ with $Q/2\le q\le Q$.
There are $\sim Q^2$ of these. Indeed the count by inclusion and
exclusion over the common divisors equals the area of the dilated
sector times $\sum_{k\ge1}\mu_{\rm ar}(k)/k^2$ up to $O(Q\log Q)$,
where $\mu_{\rm ar}$ is the M\"obius function and the sum is
$1/\zeta(2)>0$. Their separation is at least $Q^{-2}$.
Set $s(u)=u/(1-u/n_0)$. Let $\mu_N$ give equal mass to intervals
of radius $c/N$ about $1+s(u)$, uniformly distributed within each.
The centers are still $Q^{-2}$-separated. For an interval of length
$r\le1/N$ its mass is at most $C r N^{1-\alpha}\lesssim r^\alpha$,
and for $1/N<r\le1$ the bound is $C(N^{-\alpha}+r)\lesssim r^\alpha$.
Take $N_j=2^{2j}$ starting at a sufficiently large $j$ and let
$\mu$ be the probability proportional to $\sum_j j^{-2}\mu_{N_j}$.
It satisfies the required upper bound. Its support contains an interval
since each $\mu_{N_j}$ has nonzero density on an interval of positive
length. A lower $\alpha$-regularity bound would contradict the packing
of disjoint small balls in that interval.

Use physical frequency $L=N^2$, fix a small $c_0>0$, and for
$0\le j_1,k<n_0$ define
$$
 \theta_{j_1k}=c_0(j_1/n_0+k/N),\quad
 a_{j_1k}=c_0 k/n_0-\theta_{j_1k}.
$$
The intercepts are $c_0/N$-separated, since
$Na_{j_1k}/c_0=(k-j_1)n_0-k$ are distinct integers.
Choose nonzero Schwartz functions $\psi,\chi$ with small compact
Fourier supports. Use the input packets
$$
 f_{j_1k}(y)=e^{iL(\theta_{j_1k}y_1+y_2)}
                 \psi(N(y_1-a_{j_1k}))\chi(y_2).
$$
The frequency centers have horizontal separation $c_0N$, so the
frequency supports are disjoint for sufficiently small supports
of the Fourier cutoffs, and a single fixed normalized frequency cutoff
equals one there. Write $f=\sum_{j_1,k}\epsilon_{j_1k}f_{j_1k}$ for signs
$\epsilon_{j_1k}\in\{-1,1\}$. This sum has uniformly bounded
$L^p$ norm, by separation of the intercepts, rapid decay and the
bound on its $L^2$ norm. Its squared $L^2$ norm is comparable to one.

At time $t=1+s$, each propagated packet has all but an arbitrarily
small fixed fraction of its squared mass within
$$
 |x_1-c_0 k/n_0-s\theta_{j_1k}|\le C_2/N,\quad |x_2|\le C_2 .
$$
Indeed the translation is $t(\theta_{j_1k},-\theta_{j_1k}^2/2)$.
After this translation the residual phase has bounded derivatives
in $((\xi_1-L\theta_{j_1k})/N,\xi_2-L)$ for bounded $t$, by
Taylor expansion of the homogeneous quadratic quotient. Integration
by parts gives uniform decay there in the dual spatial coordinates.
Fix $C_2$ large and a compact output cutoff equal to one on all
these regions and times.

If $|s-s(u)|\le c/N$, the transverse centers up to $O(1/N)$ are
$$
    \frac{c_0(1+s(u)/n_0)}{n_0}(k+u j_1).
$$
They take at most $O(n_0Q)$ values since $qk+bj_1$ has this range.
Thus the union of the regions has area $O(N^{-(1-\alpha)/2})$.
Choose independent random signs for the packets. On this union the
expected squared mass of the sum is bounded below by a fixed positive
constant, by cancellation of the cross terms. H\"older on the union
and Jensen in the signs then give, with $\Delta_p=1/2-1/p$,
$$
 \E_{\rm signs}\|T_{N^2} f\|_{L^p(dx\,d\mu_N)}^p
                    \gtrsim N^{(1-\alpha)p\Delta_p/2}.
$$
At $N=N_j$ some choice of signs therefore gives
$\|T_L f\|_{L^p(dx\,d\mu)}\gtrsim j^{-2/p}L^{(1-\alpha)\Delta_p/4}$.
The power predicted at $p=2+2\alpha$ in dimension two is zero.
This contradicts the extension to the one-sided hypothesis for
sufficiently small $\ve$.

For comparison, a fixed measure satisfying \eqref{eq:AD} can meet
only $O(Q^{2\alpha})$ of the separated intervals at this scale.
Their total mass is at most $O(N^{-\alpha(1-\alpha)})$.
Consequently the mass lower bound used in this construction is
unavailable under \eqref{eq:AD}.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small\raggedright

\bibitem{BHS} D. Beltran, J. Hickman and C.~D. Sogge,
Sharp local smoothing estimates for Fourier integral operators, in
{\it Geometric Aspects of Harmonic Analysis} (P. Ciatti and A. Martini, eds.),
Springer INdAM Series, 45, Springer, Cham, 2021, 29--105.

\vspace{-0.3cm}
\bibitem{Wolff} D. Beltran, J. Hickman and C.~D. Sogge,
Variable coefficient Wolff-type inequalities and sharp local smoothing estimates
for wave equations on manifolds, Anal. PDE \textbf{13} (2020), 403--433.

\vspace{-0.3cm}
\bibitem{BRRS} D. Beltran, J. Roos, A. Rutar and A. Seeger,
A fractal local smoothing problem for the wave equation,
Bull. Lond. Math. Soc. \textbf{57} (2025), 3667--3690.

\vspace{-0.3cm}
\bibitem{BDmixed} J. Bourgain and C. Demeter,
Decouplings for curves and hypersurfaces with nonzero Gaussian curvature,
J. Anal. Math. \textbf{133} (2017), 279--311.

\vspace{-0.3cm}
\bibitem{BD} J. Bourgain and C. Demeter,
The proof of the $\ell^2$ decoupling conjecture,
Ann. of Math. (2) \textbf{182} (2015), 351--389.

\vspace{-0.3cm}
\bibitem{CSWZ} A. Cohen, P. Shmerkin, H. Wang and D. Zakharov,
Spread-out Furstenberg sets II: general configurations and fractal restricted
projections, arXiv: 2610.13682v1.

\vspace{-0.3cm}
\bibitem{GHLW} S. Gan, D. He, X. Li and S. Wu,
On local smoothing estimates for wave equations, arXiv: 2502.05973v2.

\vspace{-0.3cm}
\bibitem{GLMX} C. Gao, B. Liu, C. Miao and Y. Xi,
Square function estimates and local smoothing for Fourier integral operators,
Proc. Lond. Math. Soc. (3) \textbf{126} (2023), 1923--1960.

\vspace{-0.3cm}
\bibitem{GWZ} L. Guth, H. Wang and R. Zhang,
A sharp square function estimate for the cone in $\R^3$,
Ann. of Math. (2) \textbf{192} (2020), 551--581.

\vspace{-0.3cm}
\bibitem{HI} J. Hickman and M. Iliopoulou,
Sharp $L^p$ estimates for oscillatory integral operators of arbitrary signature,
Math. Z. \textbf{301} (2022), 1143--1189.

\vspace{-0.3cm}
\bibitem{LLR} J.~B. Lee, S. Lee and L. Roncal,
Strichartz and local smoothing estimates for the fractional Schr\"odinger
equations over fractal time, Trans. Amer. Math. Soc., published electronically
September 11, 2026.

\vspace{-0.3cm}
\bibitem{LRZZ} S. Lee, L. Roncal, F. Zhang and S. Zhao,
Endpoint estimates for the fractal circular maximal function and related
local smoothing, arXiv: 2506.20390v1.

\vspace{-0.3cm}
\bibitem{MSS} G. Mockenhaupt, A. Seeger and C.~D. Sogge,
Local smoothing of Fourier integral operators and Carleson--Sj\"olin estimates,
J. Amer. Math. Soc. \textbf{6} (1993), 65--130.

\vspace{-0.3cm}
\bibitem{Eucl} OpenAI, Local smoothing for the Euclidean wave equation,
OpenAI math preprint 079, October 25, 2026.

\vspace{-0.3cm}
\bibitem{OS} T. Orponen and P. Shmerkin,
Spread-out Furstenberg sets I: the sticky case, arXiv: 2610.13677v1.

\vspace{-0.3cm}
\bibitem{RS} J. Roos and A. Seeger, Problems on spherical maximal functions,
to appear in Bull. Amer. Math. Soc. (N.S.).

\vspace{-0.3cm}
\bibitem{Schippa} R. Schippa, Weighted decoupling inequalities via fractal
bilinear Kakeya estimates, arXiv: 2610.32655v1.

\vspace{-0.3cm}
\bibitem{SSS} A. Seeger, C.~D. Sogge and E.~M. Stein,
Regularity properties of Fourier integral operators,
Ann. of Math. (2) \textbf{134} (1991), 231--251.

\vspace{-0.3cm}
\bibitem{Shm} P. Shmerkin,
Inverse theorems for discretized sums and $L^q$ norms of convolutions in $\R^d$,
Orbita Math. \textbf{2} (2025), 65--82.

\vspace{-0.3cm}
\bibitem{XW} X. Wang, Wave packet density in local smoothing: refinements and
limitations, arXiv: 2609.34675v8.

\vspace{-0.3cm}
\bibitem{W4} Z. Wang, Endpoint local smoothing for half-waves on closed
four-dimensional Riemannian manifolds, Hexagon preprint 2612.09128v2 (2026).

\vspace{-0.3cm}
\bibitem{Wang} Z. Wang, Local smoothing for Fourier integral operators of
arbitrary signature, Hexagon preprint 2612.12698v2 (2026).

\vspace{-0.3cm}
\bibitem{W6} Z. Wang, Local smoothing for half-waves on closed Riemannian
manifolds in dimensions at least six, Hexagon preprint 2612.08286v1 (2026).

\vspace{-0.3cm}
\bibitem{Wheeler} R. Wheeler, Variation bounds for spherical averages over
restricted dilates, arXiv: 2409.05579v1.
\end{thebibliography}
\end{document}